\documentclass[10pt,twocolumn,letterpaper]{article}
\usepackage[top=0.9in,bottom=0.88in,left=0.82in,right=0.82in,columnsep=0.3in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{textcomp}
\usepackage{microtype}
\usepackage{booktabs,array,tabularx,longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{titlesec}
\usepackage{caption}
\usepackage[hyphens]{url}
\definecolor{linkc}{rgb}{0.0,0.36,0.52}
\usepackage[colorlinks=true,linkcolor=linkc,citecolor=linkc,urlcolor=linkc,
  pdftitle={Single-Rank Linear and Loglinear Certificates for Nested Fixpoints},
  pdfauthor={Ember Arlynx},
  pdfsubject={27 December 2026}]{hyperref}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,patterns,plotmarks}
\tikzset{
  >={Stealth[length=1.7mm,width=1.3mm]},
  every picture/.style={line width=0.5pt,font=\footnotesize},
  lbl/.style={font=\scriptsize,inner sep=1pt},
  even/.style={draw,circle,inner sep=0pt,minimum size=5mm,fill=white},
  odd/.style={draw,rectangle,inner sep=0pt,minimum size=4.6mm,fill=white},
  shaded/.style={fill=black!15},
  solve/.style={mark=square*,mark size=1.3pt,densely dashed},
  check/.style={mark=*,mark size=1.4pt},
}

\newcommand{\TabCheckRows}{%
guarded chain & 64 & 257 & 33 & 128 & 342 & 11.0 & 31.1 \\
 & 1,024 & 4,097 & 513 & 2,048 & 57,844 & 169 & 342 \\
 & 4,096 & 16,385 & 2,049 & 8,192 & 888,085 & 691 & 1,285 \\
\addlinespace[2pt]
threshold network & 64 & 319 & 10 & 128 & 207 & 54.2 & 3.82 \\
 & 1,024 & 5,119 & 130 & 2,048 & 34,941 & 909 & 38.4 \\
 & 4,096 & 20,479 & 514 & 8,192 & 676,007 & 3,662 & 185 \\
\addlinespace[2pt]
quorum & 65 & 97 & 2 & 130 & 38.1 & 18.5 & 2.06 \\
 & 1,025 & 1,537 & 2 & 2,050 & 1,084 & 279 & 3.88 \\
 & 4,097 & 6,145 & 2 & 8,194 & 11,514 & 1,091 & 10.6 \\
\addlinespace[2pt]
ladder, one player & 64 & 64 & 64 & 128 & 154 & 16.6 & 9.29 \\
 & 1,024 & 1,024 & 1,024 & 2,048 & 4,156 & 265 & 15.7 \\
 & 4,096 & 4,096 & 4,096 & 8,192 & 37,727 & 1,050 & 35.9 \\
\addlinespace[2pt]
ladder, two players & 64 & 141 & 64 & 128 & 111 & 22.8 & 4.86 \\
 & 1,024 & 2,301 & 1,024 & 2,048 & 6,807 & 365 & 18.6 \\
 & 4,096 & 9,213 & 4,096 & 8,192 & 96,886 & 1,501 & 64.6 \\
\addlinespace[2pt]
fairness formula & 576 & 768 & 3 & 1,152 & 742 & 181 & 4.10 \\
 & 2,304 & 3,072 & 3 & 4,608 & 3,341 & 643 & 5.20 \\
 & 4,608 & 6,144 & 3 & 9,216 & 8,995 & 1,308 & 6.87 \\}
\newcommand{\TabJoinRows}{%
win & 64 & 126 & 2,721 & 589 & 158 \\
 & 256 & 510 & 13,021 & 3,531 & 1,196 \\
 & 1,024 & 2,046 & 60,377 & 11,578 & 7,360 \\
\addlinespace[2pt]
access & 64 & 320 & 10,028 & 1,945 & 670 \\
 & 256 & 1,280 & 47,176 & 8,900 & 4,434 \\
 & 1,024 & 5,120 & 217,244 & 43,443 & 22,749 \\}
\newcommand{\TabSparseRows}{%
64 & 255 & 4,287 & 114 & 11,858 \\
128 & 511 & 16,767 & 258 & 58,485 \\
256 & 1,023 & 66,303 & 566 & 270,294 \\
512 & 2,047 & 263,679 & 1,125 & -- \\
1,024 & 4,095 & 1,051,647 & 2,475 & -- \\}
\newcommand{\TabPasteRows}{%
2 & 128 & 318 & 2.76 & 43.5 \\
8 & 512 & 1,852 & 14.8 & 206 \\
32 & 2,048 & 14,032 & 44.7 & 740 \\
64 & 4,096 & 51,859 & 113 & 1,594 \\}
\newcommand{\TabAllRows}{%
guarded chain & 64 & \tl{solve\_whole} & 345 & 295 & 469 \\
guarded chain & 64 & \tl{solve\_scc} & 331 & 296 & 482 \\
guarded chain & 64 & \tl{solve\_certify} & 342 & 313 & 517 \\
guarded chain & 64 & \tl{check\_single} & 11.0 & 10.2 & 17.9 \\
guarded chain & 256 & \tl{solve\_whole} & 3,415 & 3,228 & 5,826 \\
guarded chain & 256 & \tl{solve\_scc} & 3,725 & 3,346 & 5,975 \\
guarded chain & 256 & \tl{solve\_certify} & 3,781 & 3,400 & 6,077 \\
guarded chain & 256 & \tl{check\_single} & 66.2 & 37.1 & 70.9 \\
guarded chain & 1,024 & \tl{solve\_whole} & 53,609 & 49,499 & 87,412 \\
guarded chain & 1,024 & \tl{solve\_scc} & 58,020 & 50,076 & 89,539 \\
guarded chain & 1,024 & \tl{solve\_certify} & 57,844 & 50,299 & 90,294 \\
guarded chain & 1,024 & \tl{check\_single} & 169 & 151 & 282 \\
guarded chain & 4,096 & \tl{solve\_whole} & 898,236 & 798,401 & 1,270,045 \\
guarded chain & 4,096 & \tl{solve\_scc} & 869,122 & 795,900 & 1,058,921 \\
guarded chain & 4,096 & \tl{solve\_certify} & 888,085 & 808,185 & 1,317,205 \\
guarded chain & 4,096 & \tl{check\_single} & 691 & 615 & 1,148 \\
quorum & 65 & \tl{solve\_agg\_fast} & 38.1 & 36.5 & 42.8 \\
quorum & 65 & \tl{check\_agg\_flat} & 18.5 & 17.8 & 21.3 \\
quorum & 257 & \tl{solve\_agg\_fast} & 170 & 167 & 182 \\
quorum & 257 & \tl{check\_agg\_flat} & 68.7 & 66.4 & 71.9 \\
quorum & 1,025 & \tl{solve\_agg\_fast} & 1,084 & 1,068 & 1,359 \\
quorum & 1,025 & \tl{check\_agg\_flat} & 279 & 270 & 425 \\
quorum & 4,097 & \tl{solve\_agg\_fast} & 11,514 & 11,407 & 12,402 \\
quorum & 4,097 & \tl{check\_agg\_flat} & 1,091 & 1,077 & 1,329 \\
threshold network & 64 & \tl{solve\_agg\_fast} & 207 & 197 & 254 \\
threshold network & 64 & \tl{check\_agg\_flat} & 54.2 & 51.9 & 63.9 \\
threshold network & 256 & \tl{solve\_agg\_fast} & 2,210 & 2,186 & 2,416 \\
threshold network & 256 & \tl{check\_agg\_flat} & 208 & 204 & 216 \\
threshold network & 1,024 & \tl{solve\_agg\_fast} & 34,941 & 34,048 & 35,957 \\
threshold network & 1,024 & \tl{check\_agg\_flat} & 909 & 861 & 1,016 \\
threshold network & 4,096 & \tl{solve\_agg\_fast} & 676,007 & 587,257 & 943,214 \\
threshold network & 4,096 & \tl{check\_agg\_flat} & 3,662 & 3,477 & 3,919 \\
ladder, one player & 64 & \tl{solve\_parity\_fast} & 154 & 149 & 159 \\
ladder, one player & 64 & \tl{check\_single\_perm} & 16.6 & 15.9 & 20.3 \\
ladder, one player & 256 & \tl{solve\_parity\_fast} & 694 & 668 & 726 \\
ladder, one player & 256 & \tl{check\_single\_perm} & 62.4 & 61.2 & 66.5 \\
ladder, one player & 1,024 & \tl{solve\_parity\_fast} & 4,156 & 3,844 & 4,443 \\
ladder, one player & 1,024 & \tl{check\_single\_perm} & 265 & 252 & 283 \\
ladder, one player & 2,048 & \tl{solve\_parity\_fast} & 11,686 & 11,192 & 12,306 \\
ladder, one player & 2,048 & \tl{check\_single\_perm} & 513 & 501 & 530 \\
ladder, one player & 4,096 & \tl{solve\_parity\_fast} & 37,727 & 36,579 & 39,497 \\
ladder, one player & 4,096 & \tl{check\_single\_perm} & 1,050 & 1,034 & 1,074 \\
ladder, two players & 64 & \tl{solve\_parity\_fast} & 111 & 109 & 113 \\
ladder, two players & 64 & \tl{check\_single\_perm} & 22.8 & 22.0 & 23.8 \\
ladder, two players & 256 & \tl{solve\_parity\_fast} & 684 & 674 & 687 \\
ladder, two players & 256 & \tl{check\_single\_perm} & 87.6 & 86.8 & 89.1 \\
ladder, two players & 1,024 & \tl{solve\_parity\_fast} & 6,807 & 6,648 & 7,107 \\
ladder, two players & 1,024 & \tl{check\_single\_perm} & 365 & 357 & 376 \\
ladder, two players & 2,048 & \tl{solve\_parity\_fast} & 25,667 & 25,070 & 26,835 \\
ladder, two players & 2,048 & \tl{check\_single\_perm} & 734 & 708 & 776 \\
ladder, two players & 4,096 & \tl{solve\_parity\_fast} & 96,886 & 93,642 & 146,612 \\
ladder, two players & 4,096 & \tl{check\_single\_perm} & 1,501 & 1,430 & 2,302 \\
fairness formula & 576 & \tl{solve\_parity\_fast} & 742 & 648 & 954 \\
fairness formula & 576 & \tl{check\_single\_perm} & 181 & 159 & 252 \\
fairness formula & 2,304 & \tl{solve\_parity\_fast} & 3,341 & 3,301 & 5,024 \\
fairness formula & 2,304 & \tl{check\_single\_perm} & 643 & 629 & 1,008 \\
fairness formula & 4,608 & \tl{solve\_parity\_fast} & 8,995 & 8,507 & 14,591 \\
fairness formula & 4,608 & \tl{check\_single\_perm} & 1,308 & 1,292 & 2,066 \\
chained modules & 128 & \tl{monolithic\_solve} & 318 & 274 & 429 \\
chained modules & 128 & \tl{openfix\_paste\_k} & 2.76 & 2.62 & 3.85 \\
chained modules & 128 & \tl{openfix\_paste\_2way} & 0.98 & 0.96 & 1.56 \\
chained modules & 128 & \tl{check\_pasted} & 43.5 & 41.6 & 66.8 \\
chained modules & 256 & \tl{monolithic\_solve} & 975 & 630 & 1,001 \\
chained modules & 256 & \tl{openfix\_paste\_k} & 9.23 & 5.04 & 9.35 \\
chained modules & 256 & \tl{openfix\_paste\_2way} & 3.08 & 1.82 & 3.12 \\
chained modules & 256 & \tl{check\_pasted} & 135 & 83.5 & 136 \\
chained modules & 512 & \tl{monolithic\_solve} & 1,852 & 1,508 & 2,445 \\
chained modules & 512 & \tl{openfix\_paste\_k} & 14.8 & 9.92 & 18.3 \\
chained modules & 512 & \tl{openfix\_paste\_2way} & 4.23 & 3.49 & 5.98 \\
chained modules & 512 & \tl{check\_pasted} & 206 & 168 & 275 \\
chained modules & 1,024 & \tl{monolithic\_solve} & 4,623 & 4,180 & 6,066 \\
chained modules & 1,024 & \tl{openfix\_paste\_k} & 23.9 & 22.0 & 28.4 \\
chained modules & 1,024 & \tl{openfix\_paste\_2way} & 7.95 & 7.19 & 9.87 \\
chained modules & 1,024 & \tl{check\_pasted} & 379 & 342 & 488 \\
chained modules & 2,048 & \tl{monolithic\_solve} & 14,032 & 12,115 & 20,077 \\
chained modules & 2,048 & \tl{openfix\_paste\_k} & 44.7 & 39.2 & 73.8 \\
chained modules & 2,048 & \tl{openfix\_paste\_2way} & 15.2 & 14.3 & 23.8 \\
chained modules & 2,048 & \tl{check\_pasted} & 740 & 703 & 1,123 \\
chained modules & 4,096 & \tl{monolithic\_solve} & 51,859 & 46,090 & 63,544 \\
chained modules & 4,096 & \tl{openfix\_paste\_k} & 113 & 82.7 & 145 \\
chained modules & 4,096 & \tl{openfix\_paste\_2way} & 45.4 & 27.7 & 46.1 \\
chained modules & 4,096 & \tl{check\_pasted} & 1,594 & 1,343 & 2,239 \\
decompilation & 64 & \tl{shunting\_yard\_2n} & 9.37 & 9.23 & 16.5 \\
decompilation & 64 & \tl{argmax\_tree\_quad} & 25.1 & 24.1 & 35.1 \\
decompilation & 256 & \tl{shunting\_yard\_2n} & 42.3 & 39.5 & 49.6 \\
decompilation & 256 & \tl{argmax\_tree\_quad} & 334 & 313 & 354 \\
decompilation & 1,024 & \tl{shunting\_yard\_2n} & 166 & 162 & 198 \\
decompilation & 1,024 & \tl{argmax\_tree\_quad} & 5,714 & 4,675 & 6,616 \\
decompilation & 2,048 & \tl{shunting\_yard\_2n} & 513 & 424 & 533 \\
decompilation & 2,048 & \tl{argmax\_tree\_quad} & 27,908 & 19,953 & 36,845 \\
win & 64 & \tl{solve\_nonground} & 589 & 517 & 720 \\
win & 64 & \tl{check\_loglinear} & 158 & 142 & 198 \\
win & 128 & \tl{solve\_nonground} & 1,608 & 1,290 & 1,769 \\
win & 128 & \tl{check\_loglinear} & 503 & 449 & 535 \\
win & 256 & \tl{solve\_nonground} & 3,531 & 3,189 & 4,225 \\
win & 256 & \tl{check\_loglinear} & 1,196 & 1,134 & 1,362 \\
win & 512 & \tl{solve\_nonground} & 6,840 & 5,562 & 7,907 \\
win & 512 & \tl{check\_loglinear} & 2,855 & 2,307 & 2,979 \\
win & 1,024 & \tl{solve\_nonground} & 11,578 & 9,980 & 14,073 \\
win & 1,024 & \tl{check\_loglinear} & 7,360 & 6,732 & 8,392 \\
access & 64 & \tl{solve\_nonground} & 1,945 & 1,856 & 2,041 \\
access & 64 & \tl{check\_loglinear} & 670 & 631 & 688 \\
access & 128 & \tl{solve\_nonground} & 4,340 & 3,973 & 5,641 \\
access & 128 & \tl{check\_loglinear} & 1,549 & 1,421 & 2,312 \\
access & 256 & \tl{solve\_nonground} & 8,900 & 7,984 & 12,313 \\
access & 256 & \tl{check\_loglinear} & 4,434 & 3,071 & 5,095 \\
access & 512 & \tl{solve\_nonground} & 16,726 & 16,069 & 17,614 \\
access & 512 & \tl{check\_loglinear} & 7,170 & 6,891 & 11,573 \\
access & 1,024 & \tl{solve\_nonground} & 43,443 & 38,414 & 48,473 \\
access & 1,024 & \tl{check\_loglinear} & 22,749 & 19,952 & 33,005 \\
sparse access & 64 & \tl{check\_sparse\_guarded} & 114 & 105 & 142 \\
sparse access & 64 & \tl{check\_full\_envelope} & 11,858 & 11,422 & 13,038 \\
sparse access & 128 & \tl{check\_sparse\_guarded} & 258 & 246 & 327 \\
sparse access & 128 & \tl{check\_full\_envelope} & 58,485 & 53,320 & 61,406 \\
sparse access & 256 & \tl{check\_sparse\_guarded} & 566 & 518 & 665 \\
sparse access & 256 & \tl{check\_full\_envelope} & 270,294 & 258,255 & 275,347 \\
sparse access & 512 & \tl{check\_sparse\_guarded} & 1,125 & 1,111 & 1,141 \\
sparse access & 1,024 & \tl{check\_sparse\_guarded} & 2,475 & 2,415 & 2,719 \\}
\newcommand{\GrowASolve}{\draw[solve] plot coordinates {(6.0000,2.5338) (8.0000,3.5776) (10.0000,4.7623) (12.0000,5.9485)};}
\newcommand{\GrowACheck}{\draw[check] plot coordinates {(6.0000,1.0408) (8.0000,1.8210) (10.0000,2.2281) (12.0000,2.8394)};}
\newcommand{\GrowBSolve}{\draw[solve] plot coordinates {(6.0000,2.3163) (8.0000,3.3443) (10.0000,4.5433) (12.0000,5.8300)};}
\newcommand{\GrowBCheck}{\draw[check] plot coordinates {(6.0000,1.7341) (8.0000,2.3180) (10.0000,2.9586) (12.0000,3.5637)};}
\newcommand{\GrowCSolve}{\draw[solve] plot coordinates {(6.0000,2.0451) (8.0000,2.8353) (10.0000,3.8330) (11.0000,4.4094) (12.0000,4.9863)};}
\newcommand{\GrowCCheck}{\draw[check] plot coordinates {(6.0000,1.3581) (8.0000,1.9424) (10.0000,2.5625) (11.0000,2.8658) (12.0000,3.1763)};}
\newcommand{\NChainSolve}{888}
\newcommand{\NChainCheck}{0.69}
\newcommand{\NChainRatio}{1{,}285}

\newcommand{\NFairRatio}{6.87}
\newcommand{\NLadderCheck}{1.50}
\newcommand{\NJoinLow}{1.57}
\newcommand{\NJoinHigh}{3.73}
\newcommand{\NSparseTime}{2.48}
\newcommand{\NSparseMid}{0.57}
\newcommand{\NFullMid}{270}
\newcommand{\NSparseRatio}{477}
\newcommand{\NPasteRatio}{459}
\newcommand{\NPasteTime}{113}
\newcommand{\NPasteSolve}{51.9}
\newcommand{\NPasteCheck}{1.59}
\newcommand{\NTermTime}{0.51}
\newcommand{\NTermSlow}{27.9}
\newcommand{\NOpLow}{36}
\newcommand{\NOpHigh}{43}

\newcommand{\NLoadLow}{32}
\newcommand{\NLoadHigh}{35}
\newcommand{\NThreads}{48}
\newcommand{\NProcessor}{AMD EPYC ``Milan''}
\newcommand{\NRunId}{FIXCERT-20261227T100134Z}
\newcommand{\NBinaryDigest}{d380e46f19d3a18b70bb589ae7de7d89514216625d39cdf1868623d04cfe52e6}

\newcommand{\NTheorems}{121}
\newcommand{\NModules}{42}
\newcommand{\NSources}{403984ff7968a36dbe4cce968c663c7a5c57fd4e94c865b7216da1a45bd11d7e}
\newcommand{\NRevision}{951cdd7e154ac36b095706a9d2c3e0858f1edf86}
\newcommand{\TabStatusRows}{%
\ref{res:interval} & interval maxima & \tl{SimplicialNerveCocycle} & 7 \\
\ref{res:parity} & parity games & \tl{ParitySinglePerm} & 7 \\
\ref{res:linear} & cost of the check & \tl{ParitySinglePerm} & 3 \\
\ref{res:modal} & modal $\mu$-calculus & \tl{ModalMuParityBridge} & 2 \\
\ref{res:coherence} & orders and terms & \tl{CartesianOpenFixDecompile} & 8 \\
\ref{res:category} & laws of composition & \tl{OpenFixCoherence}, \tl{OpenFixDoubleCat} & 15 \\
\ref{res:compose} & composition of certificates & \tl{CartesianOpenFixDecompile}, \tl{OpenFixDoubleCat} & 7 \\
\ref{res:unify} & well-founded model at depth two & \tl{FixpointUnification} & 5 \\
\ref{res:threshold} & threshold rules & \tl{AggregateSingleRank} & 8 \\
\ref{res:aft} & approximation & \tl{BilatticeAft} & 3 \\
\ref{res:quorum} & quorums & \tl{AggregateSingleRank} & 2 \\
\ref{res:normal} & normal programs & \tl{WfsAlternating}, \tl{WfsSccChain}, \tl{WfsSingleExamples}, \tl{WfsSingleProof}, \tl{WfsSolver} & 10 \\
\ref{res:paths} & shortest paths & \tl{AggregateSingleRank} & 3 \\
\ref{res:table} & table certificates & \tl{WfsLoglinearJoin}, \tl{WfsNonGround} & 6 \\
\ref{res:guarded} & guarded tables & \tl{WfsLoglinearJoin} & 3 \\
\ref{res:circuit} & constraint systems & \tl{ModalMuParityBridge}, \tl{ParityCartesianCircuit}, \tl{WfsSingleRank}, \tl{WfsSingleSize} & 10 \\
\ref{res:necessary} & necessity of the conditions & \tl{AggregateSingleRank}, \tl{CartesianOpenFixDecompile}, \tl{ModalMuParityBridge}, \tl{OpenFixDoubleCat}, \tl{ParitySinglePerm}, \tl{WfsLoglinearJoin} & 13 \\
\ref{res:example} & the example & \tl{FixpointWorked} & 9 \\}

\titleformat{\section}{\Large\bfseries\raggedright}{\thesection}{0.8em}{}
\titleformat{\subsection}{\large\bfseries\raggedright}{\thesubsection}{0.7em}{}
\titlespacing*{\section}{0pt}{2.2ex plus .6ex minus .2ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .5ex minus .2ex}{0.8ex}
\setlist{nosep,leftmargin=1.6em}
\newtheoremstyle{result}{0.9ex}{0.6ex}{}{}{\bfseries}{.}{0.5em}{}
\theoremstyle{result}
\newtheorem{res}{Result}
\newtheorem{thm}{Theorem}
\newtheorem{dfn}{Definition}

\newcommand{\At}{\mathit{At}}
\newcommand{\G}{\Gamma}
\newcommand{\Ts}{T^{*}}
\newcommand{\Fs}{F^{*}}
\newcommand{\rel}[1]{\mathit{#1}}
\newcommand{\us}{\,\textmu s}
\newcommand{\dia}[1]{\langle #1\rangle}
\newcommand{\bx}[1]{[#1]}
\newcommand{\lean}[1]{{\small\ttfamily\begingroup\def\_{\char`\_\allowbreak}#1\endgroup}}
\newcommand{\tl}[1]{{\ttfamily\begingroup\def\_{\char`\_\allowbreak}#1\endgroup}}
\newcommand{\para}[1]{\smallskip\noindent\textbf{#1}\quad}
\newcommand{\RR}{\raggedright\arraybackslash}
\newcommand{\rpart}[1]{\par\smallskip\noindent\emph{#1}\ }
\newcommand{\leanpart}[1]{\par\smallskip{\raggedright\noindent\emph{Lean.}\ #1\par}}

\begin{document}

\twocolumn[{%
\begin{center}
{\LARGE\bfseries Single-Rank Linear and Loglinear Certificates\\[0.25ex] for Nested Fixpoints\par}
\vspace{1.6ex}
{\large Ember Arlynx\par}
\vspace{0.3ex}
{\small \texttt{ember@ember.software} \quad$\cdot$\quad ORCID 0009-0002-3750-9516\par}
\vspace{0.2ex}
{\small 27 December 2026 \quad$\cdot$\quad \emph{Predominantly AI-generated work}\par}
\end{center}
\vspace{0.6ex}
{\small\noindent\textbf{Abstract.}\quad
Nested least and greatest fixpoints define the semantics of the modal $\mu$-calculus, parity games and logic programs with
negation, and a client that receives a solver's answer needs evidence that is cheaper to check than to find. Progress measures
for such fixpoints carry one counter per nested least fixpoint. We present certificates with one integer below $n$ and
one selected successor for each of $n$ states, at every nesting depth. For parity games with $m$ edges they exist
exactly for the winning regions and are checked in at most $5n+2m$ operations, independently of the number of priorities,
and the result extends to modal $\mu$-calculus model checking. On each winning region an accepted order is equivalent to a decomposition into
sequential composition and guarded feedback, along which certificates compose in linear time. We show that the well-founded
semantics is a fixpoint of alternation depth two, for which a simpler test on three truth values suffices, also for
weighted threshold rules. For safe Datalog with negation, certificates are tables checked by sorted
joins with a loglinear bound. The tests for games and ground normal programs compile to linear-size constraint systems. All results are machine-checked in
Lean~4. On a program of 4,096 atoms, solving takes \NChainSolve\,ms and checking \NChainCheck\,ms (medians).
\par}
\vspace{2.5ex}
}]

\section{Introduction}\label{sec:intro}

Many questions about finite systems ask for a fixpoint inside a fixpoint. Whether a scheduler can serve some request
infinitely often is a greatest fixpoint around a least one, and formulas of the modal $\mu$-calculus~\cite{kozen1983results}
nest the two kinds to any depth. Model checking such a formula amounts to solving a parity game~\cite{emerson1991tree}. A recursive
rule with negation, such as an access policy that grants what no other rule denies, hides the same alternation in its
semantics~\cite{vangelder1991wfs,vangelder1993alternating}.

Solvers for these problems are intricate, and their answers are used by parties who did not run them. A \emph{certificate} in the sense of certifying
algorithms~\cite{mcconnell2011certifying} lets such a party check the answer by a simpler computation. The difficulty is circular support. In a least fixpoint a state may not be justified
by an argument that returns to it, while in a greatest fixpoint it may. For a single least fixpoint the standard remedy is a
\emph{rank}, a number that decreases from a state to the states that support it, because a decreasing number cannot return.
With nesting, one number seems too few: an inner least fixpoint may start again whenever an outer
greatest fixpoint has been unfolded. The progress measures that certify parity games~\cite{jurdzinski2000small} therefore
attach to each state a tuple with one counter for each odd priority, and deductive certificates for
the $\mu$-calculus use rank functions as well~\cite{namjoshi2001certifying}. A plain table of such tuples has $n \cdot d/2$ entries for $n$ states and the
priorities $0, \dots, d-1$ with $d$ even.

This paper shows that one number per state is enough at every depth.

\begin{figure*}[t]
\centering
\begin{tikzpicture}[x=1.45cm,y=1.2cm]
\node[even] (a) at (0,0) {$a$}; \node[odd] (b) at (1.15,0) {$b$}; \node[even] (c) at (2.3,0) {$c$};
\node[odd] (d) at (1.15,1.15) {$d$}; \node[odd,shaded] (e) at (0,-1.15) {$e$}; \node[even,shaded] (f) at (2.3,-1.15) {$f$};
\foreach \v/\p/\w in {a/1/left,b/2/below,c/1/right,d/4/above,e/3/left,f/0/right} \node[lbl,\w=0.5mm of \v,text=black!60] {\p};
\draw[->] (a) to[bend left=18] (b); \draw[->] (b) to[bend left=18] (a); \draw[->] (b) -- (c); \draw[->] (c) to[bend right=20] (d);
\draw[->] (d) to[bend right=20] (a); \draw[->] (c) -- (f); \draw[->] (e) -- (a); \draw[->] (e) -- (f);
\begin{scope}[shift={(3.75,0)}]
\foreach \i/\v/\p in {0/a/1,1/b/2,2/c/1,3/d/4,4/e/3,5/f/0} {
  \draw (\i*0.78-0.39,-0.25) rectangle (\i*0.78+0.39,0.25); \node at (\i*0.78,0) {$\v$};
  \node[lbl] at (\i*0.78,-0.42) {\i}; \node[lbl,text=black!60] at (\i*0.78,-0.72) {\p};}
\fill[black!15] (3.5*0.78+0.02,-0.23) rectangle (4.5*0.78-0.02,0.23); \fill[black!15] (4.5*0.78+0.02,-0.23) rectangle (5.5*0.78-0.02,0.23);
\node at (4*0.78,0) {$e$}; \node at (5*0.78,0) {$f$};
\draw[->] (0.05,0.27) to[bend left=45] (0.70,0.27); \draw[->] (0.86,0.27) to[bend left=45] (1.48,0.27);
\draw[->] (1.64,0.27) to[bend left=45] (2.26,0.27); \draw[->] (3.16,0.27) to[bend left=45] (3.86,0.27);
\draw[->,densely dashed] (2.34,0.27) .. controls (2.0,1.35) and (0.35,1.35) .. (-0.06,0.27);
\draw[->,densely dashed] (0.78,-0.86) .. controls (0.66,-1.25) and (0.12,-1.25) .. (0,-0.86);
\node[lbl,anchor=west] at (4.35,-0.42) {rank}; \node[lbl,anchor=west,text=black!60] at (4.35,-0.72) {priority};
\end{scope}
\end{tikzpicture}
\caption{The running example. Left: a parity game with Even's vertices round, Odd's vertices square, and priorities beside
them. Even wins the white vertices, Odd the grey ones. Right: the vertices in the order of their ranks, with the edges that remain once each winner has selected a move.
Solid edges go to a larger rank. The two dashed edges go back, from $b$ of priority 2 over the
ranks $0$ to $1$, and from $d$ of priority 4 over the ranks $0$ to $3$. Each source has an even priority that no vertex in its interval exceeds.}\label{fig:game}
\end{figure*}

\para{The idea.} Figure~\ref{fig:game} shows a game in which the player Even wants the largest priority that is seen infinitely
often to be even. Write the vertices in a line. An edge that goes to the right can never by itself close a cycle. An edge that
goes back to the left does close cycles, and it is harmless if its source has an even priority that dominates every
priority in the interval it jumps over: each cycle through that edge stays, at its worst, below this even priority. The nested
fixpoints then need no counters of their own, because the priorities, read in this order, already say how the
intervals nest. The order is a permutation of the states, one integer in $\{0,\dots,n-1\}$ for each.

To check an order one has to know for each position how far to the left its priority dominates. Interval maxima satisfy
$M(a,c) = \max(M(a,b), M(b,c))$ for $a \leq b \leq c$, so that known intervals merge and are never opened again, and a stack finds all left ends with at most $2n$
insertions and removals. The checker is one pass over the vertices, one over the stack and one over the edges.

\para{Contributions.}
\begin{itemize}
\item \emph{Certificates at every depth.} For a parity game with $n$ vertices and $m$ edges, one rank below $n$ and one
  selected successor per vertex certify the winning regions of both players. A certificate exists exactly for these regions, and its
  check takes at most $5n+2m$ operations for any number of priorities. The same holds for model checking the modal $\mu$-calculus (Section~\ref{sec:parity}).
\item \emph{Structure and composition.} The order is a decomposition: the stack that checks it also returns a term that builds
  the game from single vertices by sequential composition and by feedback through an even vertex, and such a term exists
  exactly for the graphs without a cycle of odd maximum. Certificates of open systems compose along the same two operations, by a shift of ranks (Section~\ref{sec:compose}).
\item \emph{Three truth values at depth two.} The well-founded model of a ground program is a pair of $\mu$-calculus formulas of
  alternation depth two over a graph of its rules. At this depth ties can replace intervals, which removes the stack and
  decides true, false and undefined atoms by one certificate. This simpler test covers rules with weighted
  thresholds, which can be exponentially smaller than rules without them (Section~\ref{sec:wfs}).
\item \emph{Rules with variables.} For safe Datalog with negation the certificate is a sorted table of facts. The check
  finds rule instances by binary search, with a proved bound that is loglinear in the table, the rows it inspects and the instances it finds, and tables can
  leave out facts that a negated premise already excludes (Section~\ref{sec:datalog}).
\item \emph{Constraint systems.} The checks for games and for ground normal programs compile to systems of word constraints of linear size (Section~\ref{sec:circuit}).
\end{itemize}
All results are proved in Lean~4~\cite{demoura2021lean4}. Section~\ref{sec:proved} states them with their assumptions, and
Section~\ref{sec:cost} measures solvers and checkers.

\section{Parity Games}\label{sec:games}

\para{Games and plays.} A \emph{parity game} is a finite directed graph with $n$ vertices and $m$ edges in which every vertex $v$ has an owner, Even or
Odd, and a \emph{priority} $p(v) \in \mathbb{N}$. A token moves along the edges, and the owner of its vertex chooses the
next edge. A player who has to move at a vertex without successors loses. An infinite play is won by Even if the largest
priority that occurs infinitely often is even, and by Odd if it is odd. These games are positionally
determined~\cite{emerson1991tree,zielonka1998infinite}: the vertices split into two \emph{winning regions}, and each player has a \emph{positional
strategy}, one selected successor per vertex, that wins every play from the own region.

In the game of Figure~\ref{fig:game} Even selects $a \to b$ and $c \to d$. Odd may alternate between $a$ and $b$, where the maximum is 2, or
walk through $c$ and $d$, where it is 4. Even would lose by $c \to f$, since Even is stuck at $f$. Odd wins $e$ by moving to $f$. The
game has $n = 6$, $m = 8$ and five different priorities.

\para{What a certificate has to exclude.} Given both regions and both strategies, delete the moves that a winner did not select.
What remains to be shown for Even's region is that it is closed under the remaining edges, that Even is never stuck, and that every cycle in it
has an even maximum. The first two conditions are local. The third speaks of all cycles, of which there can be exponentially many. It can be decided by
computing strongly connected components for the odd priorities~\cite{king2001complexity,hofmann2016certification}. We look for a test that a client can make on
each edge alone, given a suitable labeling, because such a test needs no graph search, can be proved correct by an induction over plays, and translates into constraints one edge at a time.

\section{Single-Rank Certificates for Parity Games}\label{sec:parity}

\subsection{Certificates}

Let $r$ be a bijection from the vertices to $\{0, \dots, n-1\}$. For a position $i$ let $A[i]$ be the priority of the vertex of rank $i$, and
let $L[i]$ be the least $a \leq i$ with $A[k] \leq A[i]$ for all $a \leq k \leq i$. So $[L[i], i]$ is the longest interval that ends in $i$ and in which no priority
exceeds the last one. In Figure~\ref{fig:game}, $A = (1,2,1,4,3,0)$ and $L = (0,0,2,0,4,5)$.

\begin{dfn}[single-rank certificate of a game]\label{def:parity}
A \emph{single-rank certificate} consists of a winner $w(v)$, a selected vertex $\sigma(v)$ and a rank $r(v) < n$ for each vertex such that
\begin{enumerate}[label=(\arabic*),leftmargin=2.1em]
\item $r$ is a bijection, and the vertices won by Even have the smallest ranks;
\item if $w(v)$ owns $v$, then $v \to \sigma(v)$ is an edge and it is legal; if not, every edge $v \to u$ is legal.
\end{enumerate}
An edge $v \to u$ is \emph{legal} if $w(u) = w(v)$ and
\begin{itemize}
\item $r(v) < r(u)$, or
\item $p(v)$ has the parity of $w(v)$ and $L[r(v)] \leq r(u)$.
\end{itemize}
\end{dfn}

Ranks increase along a play here, except where a good priority permits a jump back. The case distinction on the owner also treats dead
ends: a winner must have a move, and a loser without moves satisfies condition~(2) because there is nothing to test.

In the example the jump $b \to a$ is legal since $p(b) = 2$ is even and $L[1] = 0 \leq 0$, and $d \to a$ is legal since
$L[3] = 0 \leq 0$. The certificate has twelve numbers and six bits. Exchanging the ranks of $a$ and $b$ makes $a \to b$ a jump from
priority 1, and the certificate is refused.

\begin{thm}[exactness]\label{thm:parity}
Every finite parity game has a single-rank certificate, and in every single-rank certificate $w(v)$ is the winner from $v$ and $\sigma$, on
the vertices that the winner owns, is a winning strategy.
\end{thm}

\emph{A certificate implies the winner.} Take a play from Even's region that follows $\sigma$ where Even moves. By condition~(2)
it stays in the region, and Even has a move at each of the own vertices. A finite play therefore ends at a vertex of Odd, who loses. Let the play be infinite. Let $q$ be the largest priority that it visits infinitely often and suppose that $q$ is odd. From some
moment on no priority exceeds $q$. Let the play visit a vertex $x$ of priority $q$ after that moment. We claim that all later vertices have a
larger rank than $x$. The next edge goes to a larger rank since $q$ is odd. Later, consider the first edge $v \to u$ with $r(v) > r(x) \geq r(u)$. It is
a jump back, so $p(v)$ is even and dominates $[r(u), r(v)]$, an interval that contains $r(x)$. Hence $p(v) \geq q$, and $p(v) \neq q$ because one is even
and the other odd, so $p(v) > q$, which is excluded. This proves the claim. But then the infinitely many visits to priority $q$ have strictly
increasing ranks, and there are only $n$ of them. The argument for Odd is the same with parities exchanged.

\emph{Every game has a certificate.} The order comes out of Zielonka's recursive algorithm~\cite{zielonka1998infinite}. Take a vertex $x$ of largest
priority. Let $P$ be the player who profits from it: the player of its parity or, if $x$ is a dead end, the opponent of its owner. Collect the vertices from which $P$ can force the play to $x$, and write each new one in front
of those found before. In this list every selected edge goes to the right, and $x$, which is last, may jump back over everything because its
priority is the largest, or, if it is a dead end, has no edge to test. Solve the rest of the game recursively. If the opponent wins nothing there, put the list of the rest in front: its edges
into the collected part go to the right, and $x$ still dominates all. Otherwise start again from the whole game and collect in the same way, in front of the opponent's list from the rest, all vertices from which the opponent can force the play into it. Remove the collected vertices and solve what remains. The list of $P$ is the one obtained there, since $P$ wins none of the removed vertices. The list of the opponent is the one obtained there followed by the collected one.
Finally all of Even's vertices are written before all of Odd's, which is possible because no legal edge connects the two regions. \qed

\smallskip
The interval condition cannot be dropped. For two vertices of priorities 3 and 2 on a cycle, with ranks 0 and 1, the edge back from priority 2 passes if only the parity of
its source is tested, yet the maximum of the cycle is 3 (Result~\ref{res:necessary}).

\subsection{Checking in One Pass}

\para{Interval maxima merge.} Let $M(a,b)$ be the largest entry of $A$ on $[a,b]$. For $a \leq b \leq c$,
\begin{equation}\label{eq:cocycle}
M(a,c) = \max\bigl(M(a,b),\, M(b,c)\bigr).
\end{equation}
In categorical terms the triples $a \leq b \leq c$ are the 2-simplices of the nerve of the ordinal $[n]$, the three pairs are the faces of
such a triple, and~\eqref{eq:cocycle} is the cocycle condition for $M$ with values in the monoid $(\mathbb{N}, \max)$. Its use is that an
interval, once known to be dominated, can be treated as a block. If a new position $i$ dominates a block that ends in
$i-1$, it dominates or fails to dominate the block before that one as a whole.

This gives the classical stack algorithm for the nearest larger value to the left~\cite{gabow1984scaling,berkman1993recursive}. The stack holds positions with strictly decreasing
priorities, each standing for the block that it dominates. To insert $i$, remove from the top all positions with priority at most $A[i]$, set $L[i]$ to one more than the position that is now on top, or to
$0$ if the stack is empty, and push $i$. Every position is inserted once and removed at most once. For the example the stack holds $0$, then $1$, then $1,2$, then $3$, then $3,4$ and $3,4,5$.

\para{The checker.} It validates the graph and the lengths of the arrays, scatters the ranks into an inverse permutation, gathers $A$, runs the stack, and tests condition~(2) on the successors of each vertex. That $r$ is a bijection
follows from reading each vertex back through the inverse.

\begin{thm}[linear check]\label{thm:linear}
The checker accepts exactly the single-rank certificates. It takes at most $5n + 2m$ operations: one per vertex or edge in each pass over them, and one per insertion into or
removal from the stack.
\end{thm}

For the example it counts 43 operations. The bound does not mention priorities. A plain table of progress measures has one tuple of $d/2$ counters per vertex. On the descending
ladder with $n = d$ even, Even owns all vertices, vertex $i$ has priority $i$ and moves to $i-1$ for $i > 0$, and vertex $0$ moves to itself. This is $n^2/2$ entries against $2n$ numbers and $n$ bits
here. Encodings of progress measures with fewer bits exist~\cite{jurdzinski2017succinct}, and Section~\ref{sec:related} compares them.

\subsection{Modal \texorpdfstring{$\mu$}{mu}-Calculus}

Formulas are built from atomic propositions, variables, Boolean connectives, the modalities $\dia{i}$ and $\bx{i}$ for the relations of a Kripke frame,
and the binders $\mu X$ and $\nu X$ for least and greatest fixpoints. In the evaluation game~\cite{emerson1991tree} a vertex is a pair of
a subformula occurrence and a world. Even moves at disjunctions and $\dia{i}$, Odd at conjunctions and $\bx{i}$, a variable leads back to its binder, and a binder has a larger priority than
every binder in its scope, odd for $\mu$ and even for $\nu$. Negation exchanges the players.

Read Figure~\ref{fig:game} as a frame with one proposition $s$, true at $d$. The formula
\[ \nu X.\, \mu Y.\, (s \wedge \dia{} X) \vee \dia{} Y \]
says that some path visits $s$ infinitely often. It holds at $a$, $b$, $c$, $d$ and $e$ and fails at $f$.

\begin{thm}[model checking]\label{thm:modal}
Let $K$ be a finite frame whose relations hold between its worlds, and let $\varphi$ be a formula over the propositions and relations of $K$ whose negated subformulas are closed. The evaluation game has a single-rank certificate, every
certificate assigns Even to the vertex of $\varphi$ and a world $w$ of $K$ exactly if $\varphi$ holds at $w$ in the fixpoint semantics, and the check takes at most
$15 \cdot |\varphi| \cdot |K|$ operations.
\end{thm}

Here $|\varphi|$ is the number of occurrences of subformulas, and $|K|$ that of worlds and edges. The proof relates each binder to the iteration that computes its
fixpoint: a player who has to leave the binder's loop within finitely many rounds wins exactly on the least fixpoint, and one who may stay forever wins on
the greatest.

\section{Orders as Decompositions}\label{sec:compose}

An accepted order says more than who wins. In this section we read it as a construction plan, and use the plan to compose certificates.

\begin{figure*}[t]
\centering
\begin{tikzpicture}[x=1.4cm,y=1.1cm]
\tikzset{nd/.style={draw,circle,inner sep=0pt,minimum size=5mm}}
\node[nd] (d) at (1.5,1.7) {$d$}; \node[nd] (b) at (0.75,0.85) {$b$}; \node[nd] (a) at (0,0) {$a$}; \node[nd] (c) at (1.5,0) {$c$};
\draw (d) -- (b); \draw (b) -- (a); \draw (b) -- (c);
\node[lbl,right=0.4mm of d] {4, interval $[0,3]$}; \node[lbl,left=0.4mm of b] {2, $[0,2]$}; \node[lbl,below=0.4mm of a] {1, $[0,0]$}; \node[lbl,below=0.4mm of c] {1, $[2,2]$};
\begin{scope}[shift={(3.55,0)}]
\draw[rounded corners=2pt] (0,-0.35) rectangle (4.55,1.45);
\draw[rounded corners=2pt] (0.2,-0.1) rectangle (2.15,0.95);
\node[nd] (a2) at (0.6,0.32) {$a$}; \node[nd] (b2) at (1.7,0.32) {$b$}; \node[nd] (c2) at (2.75,0.32) {$c$}; \node[nd] (d2) at (4.05,0.32) {$d$};
\draw[->] (a2) -- (b2); \draw[->] (b2) -- (c2); \draw[->] (c2) -- (d2);
\draw[->,densely dashed] (b2) to[bend right=55] (a2);
\draw[->,densely dashed] (d2) .. controls (3.7,1.5) and (0.6,1.5) .. (a2);
\end{scope}
\end{tikzpicture}
\caption{Even's region of the example. Left: the Cartesian tree of the priorities $(1,2,1,4)$ in rank order, with the interval that each root dominates. Right: the
term that the stack returns, a feedback at $d$ around the sequence of a feedback at $b$ around $a$, and $c$. Solid
edges go forward through the sequence, dashed edges are the returns of the two feedbacks.}\label{fig:term}
\end{figure*}

\subsection{From an Order to a Term}

\para{Cartesian trees.} The maximum of an array of priorities splits the array into the part before it and the part after it. Doing the same in both
parts gives the Cartesian tree of the array~\cite{vuillemin1980unifying}. Equal maxima are split at the rightmost one. In a graph with an accepted order no edge returns from the part after the split to
the maximum or to the part before it: such an edge would be a jump over a larger or an equal and later priority. The two parts therefore form a sequence. Edges
from the maximum back into the part before it are allowed exactly if its priority is even. They form a feedback.

\para{Terms.} We write these two operations as terms. Each vertex of a term is listed with its priority and its outgoing edges, which we leave out where they are clear. An edge is \emph{forward} if it leads to a later vertex. A term is empty, a single vertex with forward edges only, a sequence $s \odot t$, or a feedback $\nu_q(t)$, which adds a last vertex of priority $q$ to $t$, with
forward edges to vertices after the feedback and with any number of back edges, each into $t$ or to the new vertex itself. A feedback is
\emph{guarded} if no priority of $t$ exceeds $q$ and, whenever it has a back edge, $q$ is even. A term is \emph{well typed} if all its feedbacks are guarded, no edge leaves a subterm to the left, and every edge ends in the
whole term. In particular the edges between the parts of $s \odot t$ lead from $s$ to $t$. Even's region of the example is
\[ \nu_4\bigl( \nu_2(a) \odot c \bigr), \]
with $b$ and $d$ as the added vertices (Figure~\ref{fig:term}). The edge $b \to c$ is a forward edge of the inner feedback.

The stack of the checker computes this term. It writes a single vertex as a feedback around the empty term without back edges, which may have an odd priority. When a position is removed from the stack, its block is complete, and the block's subterm is attached to the position
that removes it. This is a shift-reduce parser for operator precedence~\cite{floyd1963}, with priorities as precedences.

\begin{thm}[coherence]\label{thm:coherence}
For a finite graph with priorities, the following are equivalent:
\begin{enumerate}[label=(\alph*),leftmargin=2.1em]
\item every cycle has an even maximal priority;
\item some order of the vertices is accepted by the checker, where Odd owns all vertices;
\item the graph is isomorphic to the graph of a well-typed term;
\item on no infinite path is the largest priority that occurs infinitely often odd.
\end{enumerate}
From an accepted order of $n$ vertices the term is computed with $2n$ shifts and reductions, those that empty the stack at the end included, and the serialization of any well-typed term is an accepted order.
\end{thm}

The step from (b) to (c) is the splitting just described, and (c) implies (a) because a cycle that uses the return of a feedback contains its
guard, which dominates it. Condition~(a) gives an order by Theorem~\ref{thm:parity}. For a game with two players the theorem applies to each winning region after the
winner's unselected moves are deleted, with priorities raised by one on Odd's side so that Odd's good priorities become even.

\subsection{Open Systems}

Large systems are built from parts, and one would like to certify the parts and not solve the whole again. An \emph{open system} $M : I \to O$ is a
parity game with two lists of boundary vertices, inputs $I$ and outputs $O$, each with owner and priority. Systems $M_1 : I \to K$ and $M_2 : K \to O$ compose to
$M_1 \odot M_2$ by gluing the outputs of the first to the inputs of the second. A system $M : I + F \to O + F$ has a \emph{trace} $\mathrm{Tr}_F(M) : I \to O$, in which each output in $F$ is glued to the input of the same name, as in traced
monoidal categories~\cite{joyal1996traced} and cyclic sharing~\cite{hasegawa1997recursion}. This is the feedback of terms, with the guard in $F$.

\begin{figure*}[t]
\centering
\begin{tikzpicture}[x=1.4cm,y=1.1cm]
\tikzset{sys/.style={draw,rounded corners=2pt,minimum height=9mm,minimum width=13mm,align=center},port/.style={draw,circle,fill=white,inner sep=0pt,minimum size=2mm}}
\node[sys] (M) at (0,0) {$M_1$}; \node[sys] (N) at (2.35,0) {$M_2$};
\draw (-1.05,0) -- (M.west); \draw (N.east) -- (3.4,0);
\foreach \y in {-0.22,0.22} {\draw[->] ($(M.east)+(0,\y)$) -- ($(N.west)+(0,\y)$); \node[port] at (1.175,\y) {};}
\node[lbl] at (1.175,0.62) {$K$}; \node[lbl] at (-1.15,0.2) {$I$}; \node[lbl] at (3.5,0.2) {$O$};
\node[lbl] at (0,-0.75) {ranks $r_1 + R$}; \node[lbl] at (2.35,-0.75) {ranks $r_2 < R$};
\begin{scope}[shift={(5.6,0)}]
\node[sys] (B) at (0,-0.1) {$M$}; \draw (-1.05,-0.32) -- ($(B.west)+(0,-0.22)$); \draw ($(B.east)+(0,-0.22)$) -- (1.05,-0.32);
\draw[->] ($(B.east)+(0,0.18)$) .. controls (1.35,0.08) and (1.3,0.95) .. (0.1,0.95) -- (-0.1,0.95) .. controls (-1.3,0.95) and (-1.35,0.08) .. ($(B.west)+(0,0.18)$);
\node[port,label={[lbl]above:{port $F$, even, priority $\geq$ all}}] at (0,0.95) {};
\node[lbl] at (0,-0.85) {rank of $F$ above all others};
\end{scope}
\end{tikzpicture}
\caption{The two operations on certificates. Left: composition along an interface $K$ adds a bound $R$ of the ranks of $M_2$ to the ranks of
$M_1$, so that edges across the interface descend. Right: feedback through ports of an even priority that dominates the system places these ports above all other ranks.}\label{fig:compose}
\end{figure*}

\para{Two directions of composition.} Systems can also be compared. A map of interfaces preserves owners and priorities, and a \emph{square} from $M_1$ to $M_2$ along two such maps sends
vertices to vertices, preserves owners and priorities, and sends each edge to an edge or to a single vertex. Squares compose vertically as functions and horizontally by gluing, and the two compositions
satisfy the interchange law
\[ (\alpha \odot \beta) \cdot (\gamma \odot \delta) = (\alpha \cdot \gamma) \odot (\beta \cdot \delta). \]
Composition of systems is associative up to an invertible square that is natural and satisfies the pentagon equation. This is the structure of a double
category~\cite{grandis1999limits} with one difference. Composing with the identity system, which has an edge from each input to its output, adds one relay vertex for each
wire. The square that removes the relays is natural and satisfies the triangle equation, but it has no inverse unless the interface is empty. The laws matter for certificates in this way: a client may
bracket a long composition as it likes, since certificates transfer along invertible squares.

\para{Composing certificates.} For open systems we use a second convention, in which ranks decrease along edges and a jump is tested at its target. A return through a dominating vertex uses one edge into this vertex and one edge out of it.
Definition~\ref{def:parity} tests the edge out of it, and here it is the edge into it. A certificate for
Even on a set $W$ of vertices of $M$ has a strategy that stays in $W$ and a rank such that each remaining edge $u \to v$ satisfies $r(v) < r(u)$, or $p(v)$ is even and dominates the vertices of $W$ whose
ranks lie in $[r(u), r(v)]$. Outputs are exempt, since what follows them is unknown. For closed systems both conventions certify the same graphs: every well-typed term has a certificate of this kind, obtained by the two operations of the next theorem, and a certificate of this kind excludes cycles of odd maximum.

\begin{thm}[composition of certificates]\label{thm:compose}
(a) Let $M_1$ have no edges out of its outputs, let the certified outputs of $M_1$ be certified inputs of $M_2$, and let $R$ exceed all ranks of $M_2$. The ranks $r_1 + R$ on $M_1$ without its
outputs and $r_2$ on $M_2$ certify $M_1 \odot M_2$. Computing them takes $n_1 + 2n_2$ steps for rank arrays of lengths $n_1$ and $n_2$.
(b) Let the outputs in $F$ have no edges out of them, let certified outputs in $F$ be certified inputs, and let the ports in $F$ have even priorities that dominate the certified vertices. Then
the ranks of $M$, with the ports of $F$ above them, certify $\mathrm{Tr}_F(M)$.
\end{thm}

Both parts can be read off Figure~\ref{fig:compose}. Edges across the interface descend, and jumps inside a part keep their intervals, because the shift moves
all ranks of a part together. A return through $F$ ascends to a port that dominates everything. The guard is necessary. A single wire of
priority 1 from an input to an output has a certificate, but its trace is a cycle of maximum 1 and has none.

\section{Well-Founded Models at Depth Two}\label{sec:wfs}

\subsection{Rules with Negation as a Nested Fixpoint}

A \emph{ground normal program} is a finite list of rules $h \leftarrow b_1, \dots, b_k, \neg c_1, \dots, \neg c_l$ over a set $\At$ of $n$ atoms. For a set $J$ of atoms, delete every rule that negates an
atom of $J$ and drop the other negated premises. The remaining positive program has a least model $\G(J)$~\cite{gelfond1988stable}. Assuming more
atoms true leaves fewer rules, so $\G$ reverses inclusion and $\G^2$ is monotone. The \emph{well-founded model} has the
true atoms $\Ts$, the least fixpoint of $\G^2$, and the false atoms $\Fs = \At \setminus \G(\Ts)$. The others are undefined~\cite{vangelder1993alternating}.

Read the graph of Figure~\ref{fig:game} once more, now as a game in which the two players alternate and a player without a move loses. A position is won if
some successor is lost, or
\[ v \leftarrow \neg u \quad \text{for every edge } v \to u. \]
There is no rule for $f$, so $f$ is false, and $c$ and $e$ are true. The other rules say that $a$ holds if $b$ does not, $b$ if $a$ does not, and $d$ if $a$ does not. So $a$, $b$ and $d$ are undefined:
the players can move among them forever.

\para{Two nested fixpoints.} That $a$ is false means that every attempt to derive it meets an obstacle, forever if need be, which is a greatest
fixpoint. That $a$ is true means that a finite derivation exists whose negated atoms are false in this sense, a least fixpoint around the greatest one. To
write this as a formula, let the worlds of a frame be the atoms and the rules, and let the relation $\mathsf{r}$ lead from an atom to its rules,
$\mathsf{p}$ from a rule to its positive premises, and $\mathsf{n}$ from a rule to its negated atoms.

\begin{thm}[depth two]\label{thm:unify}
An atom is true in the well-founded model exactly if it satisfies
\[ \tau = \mu X.\, \dia{\mathsf{r}}\bigl( \bx{\mathsf{p}} X \wedge \bx{\mathsf{n}}\, \nu Y.\, \bx{\mathsf{r}} (\dia{\mathsf{p}} Y \vee \dia{\mathsf{n}} X) \bigr) \]
and false exactly if it satisfies $\nu Y.\, \bx{\mathsf{r}} (\dia{\mathsf{p}} Y \vee \dia{\mathsf{n}} \tau)$.
\end{thm}

The inner fixpoint at a value $X$ is the set of atoms outside $\G(X)$, the greatest unfounded set of~\cite{vangelder1991wfs}, and one unfolding of the outer one derives the heads whose premises are true or, under negation, in
that set. The variable $X$ of the least fixpoint occurs inside the greatest one, so the alternation is real. The frame has at most $n + 2m + L$ worlds and edges for $m$ rules
with $L$ premises.

By Theorem~\ref{thm:modal} the well-founded model therefore has a single-rank certificate already. It is not yet a good one. It needs two games, with 13 and 19 occurrences of subformulas
for each world, and a stack for each. We now ask what the special form of these formulas makes unnecessary.

\subsection{Ties in Place of Intervals}

An infinite play in these games does one of two things. It may cross negation infinitely often, as between $a$ and $b$, and then neither ``true'' nor ``false'' has been
established. Or it eventually runs through positive premises only. An atom that wants to be true loses such a play, and an atom that claims to be false wins it. Hence
only one kind of cycle may support a claim: a cycle of positive premises among \emph{false} atoms. In the terms of
Section~\ref{sec:parity}, only such cycles need jumps, and all their atoms may share one rank (Figure~\ref{fig:collapse}). With ties allowed there, all other support can strictly descend. No interval is
left to test, and the ranks need not be different.

\begin{figure*}[t]
\centering
\begin{tikzpicture}[x=1.45cm,y=1.1cm]
\fill[black!15] (0.8,0) rectangle (3.2,0.55); \draw (0,0) rectangle (4.0,0.55); \draw (0.8,0) -- (0.8,0.55); \draw (3.2,0) -- (3.2,0.55);
\draw[->,densely dashed] (3.05,0.57) .. controls (2.7,1.15) and (1.3,1.15) .. (0.95,0.57);
\node[lbl] at (2.0,0.27) {all priorities $\leq p(u)$}; \node[lbl,anchor=west] at (3.12,0.78) {$u$, even priority}; \node[lbl,anchor=east] at (0.88,0.78) {$v$};
\node[lbl] at (2.0,-0.3) {any depth: $L[r(u)] \leq r(v)$};
\begin{scope}[shift={(5.4,0)}]
\fill[pattern=north east lines,pattern color=black!45] (1.6,0) rectangle (2.4,0.55); \draw (0,0) rectangle (4.0,0.55); \draw (1.6,0) rectangle (2.4,0.55);
\draw[->,densely dashed] (2.2,0.57) .. controls (2.45,1.2) and (1.55,1.2) .. (1.8,0.57);
\node[lbl,anchor=west] at (2.5,0.8) {false atoms of one rank};
\node[lbl] at (2.0,-0.3) {depth two: $r(b) \leq r(a)$ among false atoms, $<$ otherwise};
\end{scope}
\end{tikzpicture}
\caption{Circular support in the two tests. Left: at arbitrary depth an edge may return over an interval that its source dominates, and the left end $L$ comes from the
stack. Right: at depth two only false atoms may support each other in a cycle, and a comparison with ties suffices.}\label{fig:collapse}
\end{figure*}

\para{Threshold rules.} The argument does not depend on rules being conjunctions, only on a rule becoming easier to satisfy when more premises hold. We therefore state it for \emph{threshold rules}. A threshold rule $\rho$ has a
head, a list of weighted positive premises, a list of weighted negated premises and a threshold $\theta$, all weights and thresholds being natural numbers. For sets $X$ and $Y$ of atoms its \emph{score} $s_\rho(X, Y)$ is the total weight
of the positive premises in $X$ and of the negated premises in $Y$, and $\rho$ \emph{fires} at $(X,Y)$ if $s_\rho(X,Y) \geq \theta$. A normal rule is the case of unit weights with $\theta$ the
number of premises. Negative weights reduce to this form by moving them to the complementary literal. With ``fires at $(X, \At\setminus J)$'' in place of the reduct, $\G$ and the well-founded model are defined as before~\cite{pelov2007wellfounded}.

We extend the example by two atoms,
\begin{equation}\label{eq:rules}
\begin{aligned}
g &\leftarrow 2\,c + e + a \geq 3, \\
h &\leftarrow h + d \geq 2.
\end{aligned}
\end{equation}
The premises $c$ and $e$ alone reach the threshold of $g$, so $g$ is true although $a$ is undefined. The rule for $h$ cannot fire without $h$, so $h$ is false.

An \emph{interpretation} is a pair of disjoint sets $T$ and $F$ of atoms. We write $U$ for the atoms in neither, and for a set $X$ and an atom $a$ we write $X_{<a}$ and $X_{\leq a}$ for the members of $X$ with rank below $r(a)$ and
at most $r(a)$.

\begin{dfn}[single-rank certificate of an interpretation]\label{def:wfs}
An interpretation $(T,F)$ with a rank $r : \At \to \{0,\dots,n-1\}$ is a \emph{single-rank certificate} for a program of threshold rules if
\begin{enumerate}[label=(\arabic*),leftmargin=2.1em]
\item every rule that fires at $(T,F)$ has its head in $T$, and every $a \in T$ has a rule that fires at $(T_{<a}, F_{<a})$;
\item no rule for an atom $a \in F$ fires at $(\At \setminus F_{\leq a},\, \At \setminus T_{<a})$;
\item every $a \in U$ has a rule that fires at $\bigl((T \cup U)_{<a},\, \At \setminus T\bigr)$.
\end{enumerate}
\end{dfn}

Test~(2) grants a rule every premise that has not been ruled out earlier, or at the same rank for positive ones, and asks that the rule still fail. For a normal rule this
means that some positive premise is in $F$ with $r(b) \leq r(a)$, or some negated atom is in $T$ with $r(c) < r(a)$. For the example,
\[ r(a,\dots,h) = (5,5,2,5,2,0,4,0) \]
is a certificate for $T = \{c, e, g\}$ and $F = \{f, h\}$. The atom $h$ is ruled out at its own rank by the tie that test~(2) admits: without $h$ its rule scores at most $1$. The support of $g$ has rank $2 < 4$. The undefined
atoms $a$, $b$ and $d$ have rules with only negated premises that are not true.

\begin{thm}[exactness at depth two]\label{thm:wfs}
An interpretation of a program of threshold rules has a single-rank certificate if and only if it is the well-founded model.
\end{thm}

\emph{A certificate implies the model.} By induction on $k$ we show that true atoms of rank $k$ are in $\Ts$ and false atoms of rank at most $k$ are in $\Fs$. Let $X$ be the set of these false atoms. True atoms of
smaller rank are in $\Ts$ by induction, so by test~(2) no rule for an atom of $X$ fires when all atoms outside $X$ are granted and only $\Ts$ is refused under negation. No atom of $X$ can then be the first to be derived in $\G(\Ts)$, and
$X \subseteq \Fs$. The rule of test~(1) for a true atom of rank $k$ has its support in $\Ts$ and $X$, so its head is in $\Ts$. For the converse inclusions, $\At \setminus F$ is closed under the rules at $T$ by test~(2), and each of its atoms
is derivable there in the order of ranks, by test~(1) or~(3). So $\G(T) = \At \setminus F$. With closure in test~(1) it follows that no stage of the computation of the model leaves $(T,F)$.

\emph{The model has a certificate.} Compute the model in stages, where each stage adds the heads of rules that fire at the current pair, and all atoms that are not in $\G$ of the current true set. Rank the
decided atoms by their stage, then the undefined ones by the step at which $\G(\Ts)$ derives them, and let the rank be the number of atoms that come strictly before. Atoms that become false in one stage tie, which is what test~(2) admits. \qed

\smallskip
The tests need no reduct, no order among the rules and no stack. A checker adds up, for each rule, the weights that each test admits.

\begin{thm}[one scan]\label{thm:scan}
For a program of $n$ atoms and $m$ threshold rules with $L$ premises in all, stored in arrays, a checker accepts exactly the single-rank certificates with $2n + m + L$ visits to atoms, rules and premises.
\end{thm}

For the example these are 39 visits. The accumulators switch from machine words to unbounded integers on overflow, so the answer is exact for all weights. By Theorem~\ref{thm:unify} the two kinds of certificates agree on every normal program:
the single rank decides an atom as the two parity certificates do.

\subsection{Approximation Operators}

The step from normal rules to thresholds is an instance of a general fact. Approximation fixpoint theory~\cite{denecker2000approximations,fitting2002fixpoint} replaces a lattice of truth assignments by the square of
pairs $(x,y)$, where $x$ collects what is certain and $y$ what is possible. The square has two orders, by truth and by precision~\cite{ginsberg1988multivalued}. A consequence operator $f(x,y)$ that increases in $x$ and decreases in $y$ determines the
reduct operator $\G(y) = \mathrm{lfp}\, f(\cdot, y)$, the stable revision $(x,y) \mapsto (\G(y), \G(x))$ and the stage operator $(x,y) \mapsto (f(x,y), \G(x))$, all three without mentioning rules.

\begin{thm}[coincidence]\label{thm:aft}
On subsets of a finite set, the stable revision and the stage operator have the same least fixpoint in the precision order, namely $(t, \G(t))$ with $t = \mathrm{lfp}\, \G^2$, and it is consistent. Let $f$ and $g$ be two such consequence operators and $k$ a monotone map
between their sets with $k(\emptyset) = \emptyset$ and $k(f(x,y)) = g(k(x), k(y))$ for all $x$ and $y$. Then $k$ maps the least fixpoint for $f$ to that for $g$.
\end{thm}

The well-founded model is thus a property of $f$ alone, and a syntax that presents the same $f$ inherits its certificates. A threshold rule presents the same operator as the normal rules of all its sets of premises
whose weight reaches $\theta$, and the proof of Theorem~\ref{thm:wfs} in Lean transfers the tests along this presentation, rank by rank. The checker never builds it, because it can be exponentially large.

\para{Quorums.} Let $t$ of $2t$ votes decide an atom, one threshold rule with $2t$ premises. A normal program that defines the same function of the votes needs a separate rule for
each set of $t$ votes, since a rule that fires for two different such sets fires already for their intersection. It therefore has at least $\binom{2t}{t} \geq 2^t$ rules, while the certificate check for the threshold rule takes $6t + 3$ visits.

\subsection{Games, Arguments and Distances}\label{sec:instances}

\para{Tight ranges and rounds.} For normal programs the range of ranks cannot be reduced: in the chain of $n \geq 1$ atoms with the fact $a_0$ and the rules $a_{i+1} \leftarrow a_i$ every certificate has $r(a_i) = i$. Nor does the check become as expensive as the solution. The
\emph{guarded chain} of $n \geq 1$ atoms has the rules $a_i \leftarrow \neg a_{i-1}$ and $a_i \leftarrow a_0$ for $0 < i < n$, and $a_0 \leftarrow a_0$ and $a_0 \leftarrow a_{n-1}, a_0$. All its atoms depend on each other, and iterating $\G^2$ takes $\lfloor n/2 \rfloor + 1$ rounds. Its certificate is
still checked in one scan.

\para{Win--move games and argumentation.} For the rules $v \leftarrow \neg u$ of a game no positive premises occur, and the tests become conditions on edges. A won position has a lost successor of smaller rank. All successors of a lost position are won and
have smaller rank. No successor of a drawn position is lost, and at least one is drawn. The checker reads the graph and builds no rules. If the edges lead from an argument to its attackers, the same conditions describe the grounded semantics
of argumentation frameworks~\cite{dung1995acceptability}, with accepted arguments in place of lost positions.

\para{Shortest paths.} The same tie-breaking helps when values are distances. Let every vertex have a distance to a set of targets, along edges with natural numbers as costs. The equations $d(u) = \min_v (c_{uv} + d(v))$ can have false solutions if there
are cycles of cost zero, whose members confirm each other. A rank excludes them. A certificate gives $d$ and $r$ such that $d(u) \leq c_{uv} + d(v)$ for every edge, targets have distance $0$, and each other vertex $u$ of finite distance has an edge with $c_{uv} + d(v) = d(u)$ and $r(v) < r(u)$, where all ranks are below the number of vertices. Such ranks exist exactly for the true distances, and the check visits each vertex and each edge once.

\section{Rules with Variables}\label{sec:datalog}

\subsection{Certificates as Tables}

Programs are seldom written ground. The rules of the example, without $g$ and $h$, are the instances of the one clause
\begin{equation}\label{eq:win}
\rel{win}(X) \leftarrow \rel{move}(X,Y),\ \neg \rel{win}(Y)
\end{equation}
over the eight moves. A \emph{Datalog program} is a finite list of such clauses over relations of fixed arity, with constants from $\mathbb{N}$. It is \emph{safe} if every variable of a clause occurs in a
positive premise. With a database $D$ of facts and a domain $\{0,\dots,N-1\}$ it stands for the ground program of all instances. Over six positions, there are 42 possible facts and 36 instances of~\eqref{eq:win}. A certificate should have the size of the facts that matter.

The tie in test~(2) makes this possible. Grant every negated premise and close $D$ under the remaining positive clauses. A fact that is not derived even then has in each instance a positive premise that is not derived either. All these facts are false together, at rank $0$, and need not be listed.

Number the relations, and order facts lexicographically, first by relation and then by their arguments from left to right. A \emph{table certificate} for $(P,D)$ is a list $A$ of facts, strictly sorted in this order, with a truth value and a rank for each such that
\begin{enumerate}[label=(\alph*),leftmargin=2.1em]
\item $A$ contains $D$ and is closed: if a substitution maps all positive premises of a clause into $A$, the head is in $A$;
\item the values and ranks are a single-rank certificate for the program that consists of the facts of $D$, as rules without premises, and of the clause instances of (a), without their negated premises outside $A$.
\end{enumerate}
In the example the table has 13 rows, the eight moves and $\rel{win}(a)$ to $\rel{win}(e)$. There is no row for $\rel{win}(f)$, which is false. The rank is $0$ for the moves, $1$ for $\rel{win}(c)$ and $\rel{win}(e)$, and
$2$ for the undefined $\rel{win}(a)$, $\rel{win}(b)$ and $\rel{win}(d)$.

\begin{thm}[tables]\label{thm:table}
For a table $A$ with truth values, some ranks form a table certificate if and only if the program is safe and well formed, $A$ is sorted, typed and closed, and the values, with all facts outside $A$ false, are the
well-founded model over every domain that contains the constants of $P$, $D$ and $A$.
\end{thm}

Nothing in the certificate mentions $N$, so one table serves all sufficiently large domains.

\subsection{Search in Place of Indexing}

For ground programs every premise is a number, and the checker reads its rank in one step. Here premises are facts that have to be found, and the instances of condition~(a) are
the results of joins. A hash table finds a fact in constant expected time but gives no such bound in the worst case. The table is sorted, so binary search does. In the lexicographic order, moreover, the facts of one relation that agree in their first arguments are adjacent.

To join the positive premises of a clause with $A$, take the first one, find by two binary searches the contiguous range of rows that match its relation and those leading arguments that are already known. Test the other arguments on each row of the range, and continue from each match with the next positive premise. This handles any number of them, cyclic
joins included. Each resulting instance is translated to row numbers by one search for its head and one for each premise. A negated premise that is not found is then left out, as condition~(b) says, and the ground scan of Section~\ref{sec:wfs} finishes the check.

\begin{thm}[loglinear bound]\label{thm:loglinear}
Let $c$ be the number of clauses, $J$ the number of rows that the joins inspect, matching or not, and $\ell = \lfloor \log_2 \max(1,|A|) \rfloor$. Let $m$ be the number of facts of $D$ and clause instances of condition~(a) together, and $L$ the number of premises of these instances, positive and
negated, where every occurrence counts, also of a negated premise outside $A$. Not counting the tests that clauses are safe and that clauses, $D$ and $A$ respect the arities, the checker takes at most
\[ 2\,(c + |D| + |A| + J + m + L)\,(\ell + 3) \]
comparisons and visits, for every input, accepted or not.
\end{thm}

A negated premise outside $A$ counts because only a search shows that it is absent. In the example $c = 1$, $J = 8$ and $m = L = 16$, and two of the 16 premises are the absent $\neg\rel{win}(f)$. An input that fails those tests, or whose table is not sorted, is refused before any join, and the bound then holds with $J = m = L = 0$.

Variables thus add a logarithmic factor to the linear check of ground rules, and the inspected rows to its size. The number $J$ depends on the order of the premises, and it can exceed the number of results when a partial match has no continuation.

\subsection{Leaving out Blocked Facts}

Closure can still force many false facts into the table. In
\begin{equation}\label{eq:allow}
\rel{allow}(X,Y) \leftarrow \rel{user}(X),\ \rel{item}(Y),\ \neg \rel{locked}(Y)
\end{equation}
with $N$ users, $N$ items and all items but one locked, only $N$ facts $\rel{allow}(x,y)$ are true, but a closed table lists all $N^2$. The absent facts are false for a reason that is in the table, the true fact $\rel{locked}(y)$.

A \emph{guarded} table certificate uses this. It names a cut $g$ in the ranks. An instance with its positive premises in $A$ may now have its head outside $A$, if one of its negated premises is a true fact of rank below $g$. The omitted facts are inserted at rank $g$, and all ranks of the table from $g$ on are raised by one, so that the omitted facts come after their guards and before all atoms
that rely on their falsity. Two conditions keep this sound: in the table, a true fact that relies on the falsity of an omitted one has rank at least $g$, and no fact that is false below $g$ has an instance with a positive premise outside the table.

\begin{thm}[guarded tables]\label{thm:guarded}
Every guarded table certificate determines the well-founded model over every domain that contains the constants of $P$, $D$ and $A$, with all facts outside the table false, and every model has one. For clause~\eqref{eq:allow} and every $N \geq 1$ there is a guarded certificate with $4N-1$ rows, while every closed table has at
least $N^2 + 3N - 1$.
\end{thm}

The condition on the guard is necessary. For $p \leftarrow \neg q$ and $q \leftarrow \neg p$ the table with $p$ alone, omitting $q$ without a guard, would certify $p$ as true, although both are undefined.

\section{Linear-Size Constraint Systems}\label{sec:circuit}

All tests above are local: each compares a bounded number of ranks and truth values. An existential statement, that ranks and strategies exist which pass them, therefore becomes a system of constraints whose size is linear in the game or program and independent of
the nesting depth and of the number of rounds. Such systems are the input of proof systems for verifiable computation, where the prover supplies the certificate as a private assignment.

\para{Constraints.} An assignment gives 64-bit values to a number of words. A linear form is an exclusive-or of shifted words and a constant. An \emph{AND constraint} states $A \wedge B = C$ bitwise for linear forms, and a \emph{lookup} states that a word is the entry of
a table, a range of the assignment, at a given address. Some words are designated as public. A comparison $x < y$ takes one AND constraint and a word of borrows $c$,
\[ (x \oplus y) \wedge \bigl(y \oplus (c \ll 1)\bigr) = c \oplus (c \ll 1), \]
after which the highest bit of $c$ is $1$ exactly if $x < y$.

\para{Games.} The stack of the checker is sequential and does not fit a system of independent constraints. The Cartesian tree of Section~\ref{sec:compose} takes its place. The assignment contains both children and both interval ends for each position, and the constraints
state that the intervals of the children fit around their parent and that priorities do not increase downwards, strictly on the right. These local conditions have the Cartesian tree as their only solution, so the left ends are the numbers $L[i]$ of Definition~\ref{def:parity}. The winners are the public words.

\para{Programs.} For normal programs no tree is needed. The assignment gives each atom its rank and the indices of the rules that support it, each premise takes a constant number of comparisons, and one lookup per index fetches what has been established about that rule.

\begin{thm}[constraint systems]\label{thm:circuit}
(a) For a well-formed game with fewer than $2^{64}$ vertices and all priorities below $2^{64}$, an assignment with given public words satisfies the system exactly if these words are the winners. The system has at most $68 + 235n + 89m$ words. With the evaluation game of a formula as in Theorem~\ref{thm:modal} it decides the formula at every world.
(b) For a well-formed normal program with at least one atom and fewer than $2^{32}$ atoms and rules, an assignment with given public words satisfies the system exactly if these are the truth values of the well-founded model. With $L^{+}$ positive and $L^{-}$ negated premises it has
\[ 10n + 2m + 7L^{+} + 5L^{-} + Q \]
words, where $Q$ is the least power of two that is at least $\max(m,2)$.
\end{thm}

The proofs give both directions, and with them a function that computes a satisfying assignment from an accepted certificate.

\begin{table*}[t]
\centering\small
\caption{The formal results. All are machine-checked. The modules have the prefix \tl{Dsig.Logic.}, and the last column counts the declarations that Appendix~\ref{app:statements} prints for each result.}\label{tab:status}
\begin{tabularx}{\textwidth}{@{}r>{\RR}p{0.36\textwidth}>{\RR\footnotesize}Xr@{}}
\toprule
& Result & Lean modules & decl. \\
\midrule
\TabStatusRows
\bottomrule
\end{tabularx}
\end{table*}

\section{Formal Results}\label{sec:proved}
Table~\ref{tab:status} lists the results. All are machine-checked in Lean~4 against the libraries of the Lean distribution, and every declaration
depends only on its three standard axioms, \tl{propext}, \tl{Classical.choice} and \tl{Quot.sound}. Each result is given as a statement, its principal declarations, and its scope.
Appendix~\ref{app:statements} prints all \NTheorems{} declarations. A game is \emph{well formed} if its arrays have matching lengths, its row offsets start at zero, do not decrease and end at the number of edges, and every edge
ends at a vertex.

\begin{res}[interval maxima]\label{res:interval}
The maximum on intervals of a finite array satisfies~\eqref{eq:cocycle}. For every array $A$ the stack returns for each position $i$ the least left end of an interval that ends in $i$ and has no entry above $A[i]$. Insertions, removals and the final size of the stack add up to $2n$.
An array has exactly one Cartesian tree that passes the local test on children and interval ends, and it has the same left ends.
\leanpart{\lean{tropical\_2\_cocycle}, \lean{stack\_spec}, \lean{stack\_operations}, \lean{CartesianSpine.unique}.}
\rpart{Scope.} Arrays of natural numbers of any length, with the rightmost of equal maxima as root.
\end{res}

\begin{res}[parity games]\label{res:parity}
Let the checker accept a certificate for a game. For each vertex $v$, the certificate names the player $P$ as winner if and only if $P$ has a positional strategy on a closed set around $v$ that wins every play from $v$. In particular all accepted certificates
name the same winners. At every vertex that its winner owns, the selected successor is the end of an edge, and the maximum of every cycle and the largest priority seen infinitely often on every infinite play that follows them have the winner's parity. For every well-formed game the certifying solver returns an accepted certificate.
\leanpart{\lean{winner\_iff}, \lean{solveParityCertifying\_complete}, \lean{cycle\_max}, \lean{limsup\_winner}, \lean{positional\_determinacy}.}
\rpart{Scope.} Finite games, the empty game, dead ends, parallel edges and equal priorities included. No statement on the running time of the solver.
\end{res}

\begin{res}[cost of the check]\label{res:linear}
The counted checker returns the answer of the checker and at most $5n + 2m$ operations. On the ladder with $2k$ vertices and priorities $0, \dots, 2k-1$, the rank and successor arrays have $4k$ entries, while any table that assigns a tuple of $k$ counters to exactly the vertices won by Even has $2k^2$.
\leanpart{\lean{linear\_cost}, \lean{ladder\_separation}, \lean{ladder\_dense}.}
\rpart{Scope.} Operations are visits to vertices and edges and stack operations, not machine instructions. The second statement concerns tables that store all counters, not compressed progress measures.
\end{res}

\begin{res}[modal $\mu$-calculus]\label{res:modal}
Let $K$ be a finite frame whose edges are distinct and end at worlds, and let $\varphi$ use only its propositions and relations and have closed negated subformulas. For every world $w$ of $K$, $\varphi$ holds at $w$ in the fixpoint semantics if and only if Even wins from $\varphi$ and $w$ in the evaluation game. That game has an accepted certificate, every
accepted certificate decides $\varphi$ at $w$, and its check takes at most $15 \cdot |\varphi| \cdot |K|$ operations.
\leanpart{\lean{evalModal\_iff\_gameModels}, \lean{modal\_evalModal\_certification}.}
\rpart{Scope.} Several relations, Boolean connectives, box and diamond, least and greatest fixpoints with shadowed variables, and the group modalities for everyone's and common knowledge. Free variables denote the empty set. In $|\varphi|$ a group modality counts also the members of its group.
\end{res}

\begin{res}[orders and terms]\label{res:coherence}
For a finite graph with priorities the four conditions of Theorem~\ref{thm:coherence} are equivalent. From an accepted order the stack returns a well-typed term whose graph is isomorphic to the given one by the ranks, and whose
interpretation by composition and trace of open systems has the same edges. The term is the Cartesian tree of the priorities, and the parser takes $2n$ shifts and reductions, one of each for every vertex. The serialization of every well-typed term is accepted. For an accepted certificate of a game this holds for the region of each player.
\leanpart{\lean{coherence\_tfae}, \lean{decompile\_roundTrip}, \lean{shuntingYard\_eq\_argMaxTree}, \lean{flatten\_checked}, \lean{winning\_regions}.}
\rpart{Scope.} Finite graphs. The count is of stack operations and leaves out the renaming of edges by ranks.
\end{res}

\begin{res}[laws of composition]\label{res:category}
Maps of interfaces and vertical composition of squares are associative with identities. Horizontal composition of squares preserves identities and satisfies the interchange law. Composition of open systems is associative up to a square with a two-sided inverse, which is natural and satisfies the pentagon equation.
The unit squares are natural and satisfy the triangle equation. The composite of the identity on $I$ with $M$ has $|I|$ more internal vertices than $M$, and if $I$ is not empty its unit square has no inverse. The disjoint sum of squares is compatible with vertical composition.
\leanpart{\lean{middle\_four\_interchange}, \lean{assoc\_natural}, \lean{pentagon}, \lean{triangle}, \lean{unit\_not\_invertible}.}
\rpart{Scope.} Finite interfaces and systems. The structure is a pseudo double category except for the inverses of the unit squares.
\end{res}

\begin{res}[composition of certificates]\label{res:compose}
Both parts of Theorem~\ref{thm:compose} hold. In a certified system every cycle that follows the strategy has an even maximum, and in a certified system without outputs no infinite play has an odd largest recurring priority. Certificates transfer along invertible squares that preserve and reflect edges. The system of every well-typed term has a certificate of this kind.
\leanpart{\lean{cert\_hcomp\_linear}, \lean{pasteRanksCounted\_steps\_eq}, \lean{cert\_trace\_guarded}, \lean{cert\_no\_odd\_limsup}, \lean{cert\_pullback\_iso}, \lean{diagram\_cert}.}
\rpart{Scope.} Certificates for Even, under the conditions on outputs and ports stated in the theorem. The step count is for two rank arrays.
\end{res}

\begin{res}[well-founded model at depth two]\label{res:unify}
For every ground normal program and every atom, truth and falsity in the well-founded model are the two formulas of Theorem~\ref{thm:unify}, evaluated on the frame of its rules, which has at most $n + 2m + L$ worlds and edges. The two evaluation games have accepted certificates, checked in at most $195\,(n+2m+L)$ and $285\,(n+2m+L)$ operations. For every single-rank certificate $(T,F,r)$ and all accepted certificates of the two games, an atom is in $T$ exactly if the first names Even as its winner, and in $F$ exactly if the second does.
\leanpart{\lean{wfs\_modal}, \lean{wfs\_parity\_certification}, \lean{certificates\_agree}.}
\rpart{Scope.} Finite programs whose rules use only their $n$ atoms. Undefined atoms are those that satisfy neither formula.
\end{res}

\begin{res}[threshold rules]\label{res:threshold}
For a program of threshold rules over its $n$ atoms, $(T,F)$ has a single-rank certificate if and only if it is the well-founded model. The checker on arrays accepts truth values and a rank if and only if the arrays are well formed and Definition~\ref{def:wfs} holds, and it makes $2n+m+L$ visits. It accepts the answer of a certifying solver on every well-formed input. A normal
program and its translation to unit weights have the same single-rank certificates and the same model.
\leanpart{\lean{aggSingleRank\_iff}, \lean{checkAggSingleFlat\_iff}, \lean{checkAggSingleFlat\_visits}, \lean{solver\_flat}, \lean{normalToAgg\_cert\_iff}.}
\rpart{Scope.} Weights and thresholds are arbitrary natural numbers, and zero, repeated atoms and empty rules are allowed. A visit may add unbounded integers, so visits are not a bound on bit operations.
\end{res}

\begin{res}[approximation]\label{res:aft}
The statements of Theorem~\ref{thm:aft} hold. For the change of base it is enough that $k$, applied to both coordinates, satisfies one inequality in the precision order at all pairs, since exchanging the coordinates gives the other.
\leanpart{\lean{fundamental}, \lean{lax\_change\_of\_base}, \lean{finite\_bilattice}.}
\rpart{Scope.} Subsets of finite sets, with consequence operators that increase in the first and decrease in the second argument.
\end{res}

\begin{res}[quorums]\label{res:quorum}
Every normal program over the $2t$ votes and the head that defines the same one-step function as the quorum rule has at least $\binom{2t}{t} \geq 2^t$ rules, and such programs exist. The threshold program has one rule with $2t$ premises, and its check makes $6t+3$ visits.
\leanpart{\lean{Quorum.exponential\_separation}, \lean{Quorum.exists\_equivalent}.}
\rpart{Scope.} One layer of rules without auxiliary atoms, for all $t \geq 0$.
\end{res}

\begin{res}[normal programs]\label{res:normal}
Definition~\ref{def:wfs} for normal rules characterizes the well-founded model. Let $n \geq 1$. In the chain of $n$ atoms with the fact $a_0$ and the rules $a_{i+1} \leftarrow a_i$, every certificate has $r(a_i) = i$. The guarded chain is strongly connected, iterating $\G^2$ on its $n$ atoms takes exactly $\lfloor n/2 \rfloor + 1$ rounds, counting the
one that confirms the fixpoint, and its only rank is $r(a_i) = i$. The checkers on graphs accept labels with some rank if and only if they are the won, lost and drawn positions, or the grounded labeling of the argumentation framework. A certifying solver returns the model with a rank, and the checker on arrays accepts them, for every well-formed program.
\leanpart{\lean{wfsSingleRank\_iff}, \lean{singleSccChain\_rounds}, \lean{solveAndCertify\_complete}, \lean{CSR.checkGame\_exact}, \lean{CSR.checkArg\_exact}.}
\rpart{Scope.} Win--move games are defined by their alternating fixpoint. The lower bound on ranks is for these tests.
\end{res}

\begin{res}[shortest paths]\label{res:paths}
For a finite graph with natural numbers as costs, ranks that pass the test of Section~\ref{sec:instances} exist if and only if $d$ gives the length of a shortest path to a target for each vertex, or no value if there is no path. These are also the least solutions of the distance equations, where smaller means less information. The check visits each vertex and each edge once.
\leanpart{\lean{Tropical.quantitative\_tie\_breaking}, \lean{Tropical.checkTropical\_spec}.}
\rpart{Scope.} Costs may be zero. The certificate contains the distances.
\end{res}

\begin{res}[table certificates]\label{res:table}
Theorem~\ref{thm:table} and the bound of Theorem~\ref{thm:loglinear} hold. On a strictly sorted table, a join that starts from a partial substitution returns partial substitutions whose total extensions are exactly the total extensions of the given one that map every positive premise into the table. On every table it takes at most $2(\ell + 1) + J'\,(2\ell + 3)$ comparisons for $J'$ inspected rows and $\ell$ as in Theorem~\ref{thm:loglinear}. A certifying solver answers for every well-formed program and database, with the least closed table, and every answer is the well-founded model.
\leanpart{\lean{checkTableLoglinear\_iff}, \lean{checkTableLoglinear\_steps\_le}, \lean{mem\_joinSortedCounted\_iff}, \lean{solver\_sound}.}
\rpart{Scope.} Safe clauses without function symbols. Comparisons are of facts and prefixes of facts, and the tests of safety and arities are not counted. The bound is in the rows inspected, not in the size of the result.
\end{res}

\begin{res}[guarded tables]\label{res:guarded}
Theorem~\ref{thm:guarded} holds. The database of clause~\eqref{eq:allow} has $3N-1$ facts.
\leanpart{\lean{guardedTableCert\_exact}, \lean{guardedTableCert\_sound}, \lean{sparse\_complement\_separation}.}
\rpart{Scope.} The certificate as a set of conditions. No checker for guarded tables of arbitrary programs is part of the result.
\end{res}

\begin{res}[constraint systems]\label{res:circuit}
Theorem~\ref{thm:circuit} holds. For games the system has exactly $11Q' + 46 + 213n + 89m$ words, $43 + 199n + 87m$ AND constraints and $4 + 14n + 2m$ lookups, where $Q'$ is the least power of two that is at least $2$ and strictly above $n$. For normal programs it has $2n$ lookups, and an assignment with a given rank exists exactly if the checker accepts it.
\leanpart{\lean{circuit\_exact}, \lean{circuit\_counts}, \lean{modal\_circuit\_evalModal\_exact}, \lean{emitWfsSingleRankCircuit\_sat\_iff}, \lean{emitWfsSingleRankCircuit\_size}.}
\rpart{Scope.} Satisfiability by 64-bit words. Threshold rules and tables have no constraint system here.
\end{res}

\begin{res}[necessity of the conditions]\label{res:necessary}
Each of these changes accepts a wrong answer on a concrete input or refuses a right one: testing jumps without intervals or without their parity; feedback through an odd port; refusing ties of false atoms; admitting ties for true or undefined atoms, or for negated premises in both directions; omitting closure; distances without ranks; and omitting facts without a guard.
Splitting at the left of two equal maxima cuts an edge that the interval test accepts. The semantics and the game of a formula differ on a frame with edges out of range, and on $\mu X.\neg X$.
\leanpart{\lean{missing\_interval}, \lean{weak\_right\_crossing}, \lean{odd\_trace\_refutation}, \lean{Boundaries.positive\_block\_needs\_ties}, \lean{unguarded\_omission\_unsound}.}
\rpart{Scope.} One input for each condition.
\end{res}

\begin{res}[the example]\label{res:example}
The checker accepts the certificate of Figure~\ref{fig:game} in 43 operations with $L = (0,0,2,0,4,5)$ and refuses it with the ranks of $a$ and $b$ exchanged. The stack returns the term of Figure~\ref{fig:term} from Even's region. The formula of Section~\ref{sec:parity} holds at $a$, $b$, $c$, $d$ and $e$ only. The solver returns the truth values and ranks of
Section~\ref{sec:wfs}, accepted in 39 visits, and the 13-row table of Section~\ref{sec:datalog} is accepted.
\leanpart{\lean{game\_accepted}, \lean{game\_term}, \lean{frame\_value}, \lean{rules\_solved}, \lean{table\_accepted}.}
\rpart{Scope.} The example, by evaluation in Lean's kernel.
\end{res}

\section{Evaluation}\label{sec:cost}

\begin{table*}[t]
\centering\small
\caption{Solving and checking, medians in microseconds. The size $m$ counts edges, or rules and premises. The depth is the number of rounds of $\G^2$ for the first three programs and the number of distinct priorities for the games. The certificate has $2n$ integers in each case, a rank and a truth value or selected successor, and for games also $n$ bits for the winners.}\label{tab:check}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Input & $n$ & $m$ & depth & integers & solve & check & ratio \\
\midrule
\TabCheckRows
\bottomrule
\end{tabular}
\end{table*}

\para{Setting.} The measured programs are the Lean definitions of the checkers, compiled to native code by Lean~4.37.1. They ran on one core of an \NProcessor{} processor to which the process was pinned. The machine has \NThreads{} hardware threads and was shared: its one-minute load was between \NLoadLow{} and
\NLoadHigh{} during the run. Each entry is the median of nine batches, taken in turn over the methods. The number of repetitions in a batch, from 1 to 5,000, is calibrated by a single call to a target of 8\,ms, so a batch can be shorter or longer than 8\,ms. Appendix~\ref{app:measure} gives all medians with their ranges. Solving times are those of solvers written for this comparison, and
only those for normal programs and for Datalog are verified (Results~\ref{res:normal} and~\ref{res:table}). The ratios describe these solvers and not the best known ones.

\begin{figure*}[t]
\centering
\begin{tikzpicture}[x=0.52cm,y=0.5cm]
\foreach \s/\title/\sol/\chk in {0/{guarded chain}/\GrowASolve/\GrowACheck,8.1/{threshold network}/\GrowBSolve/\GrowBCheck,16.2/{ladder, two players}/\GrowCSolve/\GrowCCheck} {
\begin{scope}[shift={(\s,0)}]
\draw (5.5,0.7) rectangle (12.5,6.3);
\foreach \e in {1,2,3,4,5,6} \draw[black!20] (5.5,\e) -- (12.5,\e);
\foreach \x/\n in {6/64,8/256,10/1k,12/4k} {\draw (\x,0.7) -- (\x,0.85); \node[lbl] at (\x,0.25) {\n};}
\node[lbl] at (9,6.75) {\title};
\sol \chk
\end{scope}}
\foreach \e/\t in {1/{10\,\textmu s},2/{100\,\textmu s},3/{1\,ms},4/{10\,ms},5/{100\,ms},6/{1\,s}} \node[lbl,anchor=east] at (5.4,\e) {\t};
\end{tikzpicture}
\caption{Time to solve (squares, dashed) and to check (circles) against the number of atoms or vertices, on logarithmic axes.}\label{fig:growth}
\end{figure*}

\para{Depth does not enter the check.} The first two programs of Table~\ref{tab:check} need a number of rounds linear in $n$, the guarded chain although it is one strongly connected component, and their solving time grows about quadratically (Figure~\ref{fig:growth}). The checks grow linearly. On the guarded
chain with 4,096 atoms, solving takes \NChainSolve\,ms and checking \NChainCheck\,ms, a factor of \NChainRatio. The ladders have as many priorities as vertices, and the check of the ladder with two players at 4,096 priorities takes \NLadderCheck\,ms. On both ladders the
check takes between \NOpLow{} and \NOpHigh\,ns per counted operation, whether there are 64 or 4,096 priorities. For the fairness formula the evaluation game is easy to solve, and the ratio is only \NFairRatio.

\begin{table}[t]
\centering\small
\caption{Sorted tables, times in microseconds. Above: solving and checking for two programs. Below: clause~\eqref{eq:allow} with the guarded and with the closed table.}\label{tab:join}
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Program & $N$ & rows & counted steps & solve & check \\
\midrule
\TabJoinRows
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}rrrrr@{}}
\toprule
$N$ & guarded rows & closed rows & guarded & closed \\
\midrule
\TabSparseRows
\bottomrule
\end{tabular}
\end{table}

\para{Tables.} The programs of Table~\ref{tab:join} are clause~\eqref{eq:win} and an access policy with two clauses, each with a join of two relations. A user is active in a role by membership in a group unless blocked, and is blocked from the roles that conflict with an active one. Here solving is itself a sequence of joins, and checking is faster only by factors between \NJoinLow{} and \NJoinHigh. The gain is that the
check comes with a worst-case bound and does not trust the solver. For clause~\eqref{eq:allow} the size of the table decides. At $N = 256$ the closed table takes \NFullMid\,ms and the guarded one \NSparseMid\,ms, a factor of \NSparseRatio, and at $N = 1{,}024$ a guarded table of 4,095 rows replaces a closed one
of 1,051,647 rows and takes \NSparseTime\,ms. The routine for guarded tables was written for this clause. It tests the guard once for each item and calls the verified ground scan for the rest, but it is not itself verified. The verified checker for closed tables builds lists of matches by appending, which adds to its time.

\begin{table}[t]
\centering\small
\caption{A chain of $k$ modules with 64 vertices each, times in microseconds.}\label{tab:paste}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$k$ & $n$ & solve whole & compose ranks & check whole \\
\midrule
\TabPasteRows
\bottomrule
\end{tabular}
\end{table}

\para{Composition.} In a chain of 64 equal modules, solving the whole game takes \NPasteSolve\,ms. Given certificates of the modules, their ranks are shifted into place in \NPasteTime\us, less by a factor of \NPasteRatio, and a client who checks the composed certificate spends \NPasteCheck\,ms (Table~\ref{tab:paste}). The timed
routine shifts all modules in one pass, where Theorem~\ref{thm:compose} is about two at a time. It is not verified, and the verified checker accepted each of its results. Computing the term of an order of 2,048 vertices takes \NTermTime\,ms with the stack and \NTermSlow\,ms by repeated search for the maximum.

\section{Related Work}\label{sec:related}

\para{Certificates for parity games.} Progress measures~\cite{jurdzinski2000small} are the standard labeling with local tests. Each vertex has a tuple of counters. Succinct progress
measures~\cite{jurdzinski2017succinct} encode them in $O(\log n \cdot \log d)$ bits per vertex and led to an algorithm in quasipolynomial time, as first found by Calude et al.~\cite{calude2017deciding}. They bound the space of a search over measures. Our labeling is not a measure into a fixed ordered set, since the test of a
jump refers to the priorities of other vertices through $L$, and it is computed after the game is solved. In exchange it has one number below $n$, and one pass checks it. A positional strategy without any ranks is also a certificate. It is checked by a search for strongly connected
components with odd maximum~\cite{hofmann2016certification}, in time $O((n+m)\log d)$ with the algorithm of King, Kupferman and Vardi~\cite{king2001complexity}. The rank removes the search and the logarithm and makes the test local. Orders of vertices of this kind are implicit in Zielonka's recursion~\cite{zielonka1998infinite}. That one
permutation with interval maxima characterizes both winning regions, and its linear check, are new to our knowledge. Namjoshi's certifying model checker produces deductive proofs with rank functions~\cite{namjoshi2001certifying}, and Lapauw, Bruynooghe and Denecker describe solvers by operations on justifications~\cite{lapauw2021justifications}.

\para{Verified theory of games.} Dittmann proves positional determinacy, also for infinite games, in Isabelle/HOL~\cite{dittmann2015parity}. Our proof is for finite games and yields an executable solver and checker.

\para{Composition.} Traced monoidal categories model feedback~\cite{joyal1996traced,hasegawa1997recursion}. Watanabe et al. give a compositional semantics of open parity games in which a component is summarized by the results of its plays, and solve games
from these summaries~\cite{watanabe2021compositional}. We compose certificates and not solutions, and characterize the closed graphs that have certificates as the terms with guarded feedback. The Cartesian tree~\cite{vuillemin1980unifying} and the stack for nearest larger values~\cite{gabow1984scaling,berkman1993recursive} are classical.

\para{Well-founded semantics.} The model is due to Van Gelder, Ross and Schlipf~\cite{vangelder1991wfs}, and its alternating fixpoint to Van Gelder~\cite{vangelder1993alternating}. Hitzler and Wendt characterize it as the greatest model with a level mapping that satisfies test~(2) and the support part of
test~(1) for normal rules~\cite{hitzler2005uniform}, and Lifschitz et al. as the least one with a mapping on the atoms that are not false~\cite{lifschitz1995loop}. Our certificate joins both on one bounded rank, which replaces the extremal clauses by tests. The correspondence with a $\mu$-calculus formula makes precise that the semantics alternates once. Thapa certifies single positions of win--move games~\cite{thapa2026causal}.

\para{Aggregates and approximation.} Approximation fixpoint theory~\cite{denecker2000approximations,fitting2002fixpoint} covers aggregates~\cite{pelov2007wellfounded}. For monotone thresholds our operator is the one obtained by treating each threshold as the disjunction of its sets of premises. The theory defines the semantics and does not address certificates.

\para{Verified Datalog.} Benzaken et al. verify engines for stratified Datalog in Coq~\cite{benzaken2017certifying}, and Tantow et al. a checker of proof trees for positive Datalog in Lean~4, with negation as future work~\cite{tantow2025datalog}. A concurrent preprint maintains well-founded models under updates with a mechanized verifier~\cite{xsi2026proofcarrying}. Worst-case
optimal joins~\cite{ngo2018worst} bound the rows inspected by the largest possible result. Our join does not, and Theorem~\ref{thm:loglinear} counts the rows.

\section{Conclusion}\label{sec:conclusion}

A nested fixpoint needs one rank per state to be checked. At arbitrary depth the priorities, read in rank order, supply the nesting, and a stack recovers it together with a term that builds the system. At depth two, the case of programs with negation, a tie of false atoms is the only circular support, and one scan
decides all three truth values.

The certificates cover whole models and not single queries. The verified solvers are references for completeness and not fast programs. The guarded tables of Section~\ref{sec:datalog} have a verified definition but no verified general checker. Whether ties can replace the stack at some depth above two, for a third truth value beside the two winners, is open.

{\footnotesize\tolerance=9999\setlength{\emergencystretch}{4em}\hfuzz=1pt\let\sloppy\relax
\bibliographystyle{abbrvunsrt}
\fontsize{7.6}{8.8}\selectfont
\let\oldbibitem\bibitem
\def\bibitem{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}\oldbibitem}
\bibliography{refs}
}

\appendix
\onecolumn
\section{Lean Declarations}\label{app:statements}

This appendix prints the \NTheorems{} Lean~4 declarations of Table~\ref{tab:status}. A Lean program imports the compiled modules, finds each theorem together with the module that defines it, checks that its axioms are among
\tl{propext}, \tl{Classical.choice} and \tl{Quot.sound}, and prints its signature with Lean's own printer. The text below is that output, without proofs. The declarations and the benchmark depend on \NModules{} modules, which are compiled with Lean~4.37.1 and import no library beyond the Lean distribution.
They are those of revision \tl{\NRevision}. The digest of the module sources, the extractor and the benchmark is\\ \tl{\NSources}.

\para{Names.} The development uses its own names, which the body replaces by standard terms.
\begin{itemize}
\item \lean{ParityGame} is a game in compressed rows: \lean{own}, \lean{pr} and \lean{adj} give owner, priority and successors, and Even is \lean{false}. \lean{SinglePermCert} has the fields \lean{w}, \lean{move} and \lean{r} for $w$, $\sigma$ and $r$. \lean{side x} is the parity of \lean{x}. \lean{Wins G p v} states a positional winning strategy of \lean{p} from \lean{v} and mentions no ranks.
\lean{Limsup G $\pi$ x} says that \lean{x} is the largest priority seen infinitely often on \lean{$\pi$}.
\item \lean{Simplex n q} is a $q$-simplex of the nerve of $[n]$, \lean{face} a face map, and \lean{spanMax} is $M$. \lean{monotoneLeftBound A} is $L$. \lean{CartesianSpine} is a tree with children and interval ends as arrays. The theorem \lean{tropical\_2\_cocycle} is equation~\eqref{eq:cocycle}.
\item \lean{evalModal} is the fixpoint semantics, \lean{evalParityGame K $\varphi$} the evaluation game, and \lean{GameModels} says that Even wins it.
\item \lean{TracedFixTerm} is a term, \lean{WellTyped} its typing, \lean{flattenRanks} its serialization and \lean{denoteGraph} its graph. \lean{Traced H} is condition~(c) of Theorem~\ref{thm:coherence}, \lean{HasPerm H} condition~(b), \lean{EvenCycles H} condition~(a) and \lean{NoOddLimsup H} condition~(d). \lean{shuntingYardParse} is the parser.
\item \lean{PortSig} is an interface, \lean{PortHom} a map of interfaces, \lean{OpenParitySys} an open system, \lean{SimSquare} a square. \lean{hcomp}, \lean{traceSys} and \lean{tensorSys} are composition, trace and disjoint sum, \lean{hcomp2} and \lean{vcomp2} the compositions of squares, and \lean{OpenParityCert M W $\sigma$ rank} is a certificate on $W$.
\item \lean{GroundProgram} is a normal program and \lean{AggProgram} a program of threshold rules. \lean{gamma} and \lean{$\Gamma$} are $\G$. \lean{wfsT}, \lean{wfsF}, \lean{aggWfsT} and \lean{aggWfsF} are the sets $\Ts$ and $\Fs$. \lean{SingleRankCert} and \lean{AggSingleRankCert} are Definition~\ref{def:wfs}. \lean{Flat} is a program in arrays.
\item \lean{Mixed n f} is a consequence operator on subsets of $n$ elements, \lean{D} its stable revision, \lean{W} its stage operator, \lean{Prec} the precision order and \lean{LeastPair} its least prefixed pairs.
\item \lean{Schema} is a Datalog program, \lean{Fact} a relation number with arguments, \lean{Closed} condition~(a) of a table, \lean{model P db N} the well-founded model over $\{0,\dots,N-1\}$, and \lean{Covers} says that a bound exceeds all constants. \lean{GuardedTableCert} is a guarded table with its cut as last argument.
\item \lean{Sat} is satisfaction of a constraint system, \lean{allAndRows} are its AND constraints and \lean{allShoutReads} its lookups. \lean{ruleArenaLen} is defined as a power of two and is $Q$ of Theorem~\ref{thm:circuit}.
\end{itemize}

\begingroup\raggedright\setlength{\parindent}{0pt}
\par\medskip\noindent{\bfseries Result~\ref{res:interval}: interval maxima}\par\nobreak\vskip 2pt\hrule height .4pt\nobreak\vskip 3pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.SimplicialNerveCocycle.tropical\_2\_cocycle\ \{n\ :\ Nat\}\ (f\ :\ Fin\ n\ \ensuremath{\to}\ Nat)\\
\ \ (t\ :\ Simplex\ n\ 2)\ :\ spanMax\ f\ (face\ 1\ t)\ =\ (spanMax\ f\ (face\ 2\ t)).max\ (spanMax\ f\ (face\ 0\ t))}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.SimplicialNerveCocycle. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.SimplicialNerveCocycle.argMax\_spec\ \{a\ b\ :\ Nat\}\ (A\ :\ Array\ Nat)\ (h\ :\ a\ \ensuremath{\leq}\ b)\ :\\
\ \ Dominates\ A\ a\ b\ (argMax\ A\ a\ b)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.SimplicialNerveCocycle. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.SimplicialNerveCocycle.stack\_spec\ (A\ :\ Array\ Nat)\ :\\
\ \ (monotoneLeftBound\ A).size\ =\ A.size\ \ensuremath{\land}\\
\ \ \ \ \ensuremath{\forall}\ (i\ :\ Nat),{}\ i\ \textless{}\ A.size\ \ensuremath{\to}\ LeftBound\ A\ i\ (val\ (monotoneLeftBound\ A)\ i)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.SimplicialNerveCocycle. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.SimplicialNerveCocycle.stack\_operations\ (A\ :\ Array\ Nat)\ :\\
\ \ (sweep\ A\ A.size).ops\ +\ (sweep\ A\ A.size).stack.length\ =\ 2\ *\ A.size\ \ensuremath{\land}\\
\ \ \ \ (sweep\ A\ A.size).ops\ \ensuremath{\leq}\ 2\ *\ A.size}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.SimplicialNerveCocycle. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.SimplicialNerveCocycle.CartesianSpine.interval\_dominance\ \{A\ :\ Array\ Nat\}\ \{i\ j\ :\ Nat\}\\
\ \ \{T\ :\ CartesianSpine\ A\}\ (h\ :\ T.check\ =\ true)\ (e\ :\ i\ \textless{}\ A.size)\ (hj\ :\ j\ \ensuremath{\leq}\ i)\ :\\
\ \ T.lo\ i\ \ensuremath{\leq}\ j\ \ensuremath{\leftrightarrow}\ \ensuremath{\forall}\ (k\ :\ Nat),{}\ j\ \ensuremath{\leq}\ k\ \ensuremath{\to}\ k\ \ensuremath{\leq}\ i\ \ensuremath{\to}\ val\ A\ k\ \ensuremath{\leq}\ val\ A\ i}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.SimplicialNerveCocycle. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.SimplicialNerveCocycle.CartesianSpine.unique\ \{A\ :\ Array\ Nat\}\ \{T\ U\ :\ CartesianSpine\ A\}\\
\ \ (h\ :\ T.check\ =\ true)\ (g\ :\ U.check\ =\ true)\ :\ T\ =\ U}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.SimplicialNerveCocycle. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.SimplicialNerveCocycle.CartesianSpine.build\_checked\ (A\ :\ Array\ Nat)\ :\\
\ \ (CartesianSpine.build\ A).check\ =\ true}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.SimplicialNerveCocycle. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\medskip\noindent{\bfseries Result~\ref{res:parity}: parity games}\par\nobreak\vskip 2pt\hrule height .4pt\nobreak\vskip 3pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ParitySinglePerm.winner\_iff\ \{G\ :\ ParityGame\}\ \{p\ :\ Bool\}\ \{v\ :\ Nat\}\\
\ \ \{C\ :\ SinglePermCert\}\ (h\ :\ checkParitySinglePerm\ G\ C\ =\ true)\ (e\ :\ v\ \textless{}\ G.numVerts)\ :\\
\ \ C.w\ v\ =\ p\ \ensuremath{\leftrightarrow}\ Wins\ G\ p\ v}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ParitySinglePerm. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ParitySinglePerm.solveParityCertifying\_complete\ \{G\ :\ ParityGame\}\ (wf\ :\ G.WF)\ :\\
\ \ checkParitySinglePerm\ G\ (solveParityCertifying\ G)\ =\ true}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ParitySinglePerm. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ParitySinglePerm.winners\_unique\ \{G\ :\ ParityGame\}\ \{v\ :\ Nat\}\ \{C\ D\ :\ SinglePermCert\}\\
\ \ (h\ :\ checkParitySinglePerm\ G\ C\ =\ true)\ (g\ :\ checkParitySinglePerm\ G\ D\ =\ true)\\
\ \ (e\ :\ v\ \textless{}\ G.numVerts)\ :\ C.w\ v\ =\ D.w\ v}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ParitySinglePerm. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ParitySinglePerm.rank\_injective\ \{G\ :\ ParityGame\}\ \{v\ w\ :\ Nat\}\ \{C\ :\ SinglePermCert\}\\
\ \ (h\ :\ checkParitySinglePerm\ G\ C\ =\ true)\ (a\ :\ v\ \textless{}\ G.numVerts)\ (b\ :\ w\ \textless{}\ G.numVerts)\\
\ \ (e\ :\ C.r\ v\ =\ C.r\ w)\ :\ v\ =\ w}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ParitySinglePerm. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ParitySinglePerm.limsup\_winner\ \{G\ :\ ParityGame\}\ \{p\ :\ Bool\}\ \{C\ :\ SinglePermCert\}\\
\ \ (h\ :\ checkParitySinglePerm\ G\ C\ =\ true)\ \{\ensuremath{\pi}\ :\ Nat\ \ensuremath{\to}\ Nat\}\ (e\ :\ Region\ G\ C\ p\ (\ensuremath{\pi}\ 0))\\
\ \ (s\ :\ \ensuremath{\forall}\ (i\ :\ Nat),{}\ ParitySinglePerm.Step\ G\ C\ p\ (\ensuremath{\pi}\ i)\ (\ensuremath{\pi}\ (i\ +\ 1)))\ \{x\ :\ Nat\}\\
\ \ (l\ :\ Limsup\ G\ \ensuremath{\pi}\ x)\ :\ side\ x\ =\ p}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ParitySinglePerm. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ParitySinglePerm.cycle\_max\ \{G\ :\ ParityGame\}\ \{p\ :\ Bool\}\ \{C\ :\ SinglePermCert\}\\
\ \ (h\ :\ checkParitySinglePerm\ G\ C\ =\ true)\ (c\ :\ List\ Nat)\ (pos\ :\ 0\ \textless{}\ c.length)\\
\ \ (e\ :\ Region\ G\ C\ p\ c[0])\\
\ \ (s\ :\ \ensuremath{\forall}\ (i\ :\ Nat)\ (hi\ :\ i\ \textless{}\ c.length),{}\ ParitySinglePerm.Step\ G\ C\ p\ c[i]\ c[(i\ +\ 1)\ \%\ c.length])\\
\ \ (j\ :\ Nat)\ (hj\ :\ j\ \textless{}\ c.length)\ (mx\ :\ \ensuremath{\forall}\ (v\ :\ Nat),{}\ v\ \ensuremath{\in}\ c\ \ensuremath{\to}\ G.pr\ v\ \ensuremath{\leq}\ G.pr\ c[j])\ :\\
\ \ side\ (G.pr\ c[j])\ =\ p}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ParitySinglePerm. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ParitySinglePerm.positional\_determinacy\ \{G\ :\ ParityGame\}\ (wf\ :\ G.WF)\ :\\
\ \ \ensuremath{\exists}\ C,{}\\
\ \ \ \ checkParitySinglePerm\ G\ C\ =\ true\ \ensuremath{\land}\\
\ \ \ \ \ \ \ensuremath{\forall}\ (p\ :\ Bool),{}\\
\ \ \ \ \ \ \ \ (\ensuremath{\forall}\ (v\ :\ Nat),{}\ Region\ G\ C\ p\ v\ \ensuremath{\to}\ G.own\ v\ =\ p\ \ensuremath{\to}\ C.move\ v\ \ensuremath{\in}\ G.adj\ v)\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ (\ensuremath{\forall}\ (v\ w\ :\ Nat),{}\ Region\ G\ C\ p\ v\ \ensuremath{\to}\ ParitySinglePerm.Step\ G\ C\ p\ v\ w\ \ensuremath{\to}\ Region\ G\ C\ p\ w)\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ensuremath{\forall}\ (\ensuremath{\pi}\ :\ Nat\ \ensuremath{\to}\ Nat),{}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ Region\ G\ C\ p\ (\ensuremath{\pi}\ 0)\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ (\ensuremath{\forall}\ (i\ :\ Nat),{}\ ParitySinglePerm.Step\ G\ C\ p\ (\ensuremath{\pi}\ i)\ (\ensuremath{\pi}\ (i\ +\ 1)))\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ensuremath{\forall}\ (x\ :\ Nat),{}\ Limsup\ G\ \ensuremath{\pi}\ x\ \ensuremath{\to}\ side\ x\ =\ p}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ParitySinglePerm. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\medskip\noindent{\bfseries Result~\ref{res:linear}: cost of the check}\par\nobreak\vskip 2pt\hrule height .4pt\nobreak\vskip 3pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ParitySinglePerm.linear\_cost\ (G\ :\ ParityGame)\ (C\ :\ SinglePermCert)\ :\\
\ \ (checkParitySinglePermCounted\ G\ C).fst\ =\ checkParitySinglePerm\ G\ C\ \ensuremath{\land}\\
\ \ \ \ (checkParitySinglePermCounted\ G\ C).snd\ \ensuremath{\leq}\ 5\ *\ G.numVerts\ +\ 2\ *\ G.dst.size}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ParitySinglePerm. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ParitySinglePerm.ladder\_separation\ (k\ :\ Nat)\ :\\
\ \ have\ G\ :=\ deepLadder\ k;\\
\ \ have\ C\ :=\ solveParityCertifying\ G;\\
\ \ (\ensuremath{\forall}\ (j\ :\ Nat),{}\ j\ \textless{}\ 2\ *\ k\ \ensuremath{\to}\ G.pr\ j\ =\ j)\ \ensuremath{\land}\\
\ \ \ \ 2\ *\ k\ /\ 2\ =\ k\ \ensuremath{\land}\\
\ \ \ \ \ \ 2\ *\ tupleEntries\ G\ (2\ *\ k)\ =\ G.numVerts\ *\ G.numVerts\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ C.rank.size\ +\ C.choice.size\ =\ 2\ *\ G.numVerts\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ C.win.size\ =\ G.numVerts\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ (checkParitySinglePermCounted\ G\ C).fst\ =\ true\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ (checkParitySinglePermCounted\ G\ C).snd\ \ensuremath{\leq}\ 14\ *\ G.numVerts}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ParitySinglePerm. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ParitySinglePerm.ladder\_dense\ (k\ :\ Nat)\ (n\ :\ Nat\ \ensuremath{\to}\ Nat)\\
\ \ (\ensuremath{\rho}\ :\ Nat\ \ensuremath{\to}\ ParityProgress.ProgressVal\ (2\ *\ k\ /\ 2)\ n)\\
\ \ (exactRegion\ :\ \ensuremath{\forall}\ (v\ :\ Nat),{}\ v\ \textless{}\ 2\ *\ k\ \ensuremath{\to}\ (\ensuremath{\rho}\ v\ \ensuremath{\neq}\ none\ \ensuremath{\leftrightarrow}\ Wins\ (deepLadder\ k)\ false\ v))\ :\\
\ \ (List.filter\ (fun\ v\ =\textgreater{}\ Option.isSome\ (\ensuremath{\rho}\ v))\ (List.range\ (2\ *\ k))).length\ *\ (2\ *\ k\ /\ 2)\ =\\
\ \ \ \ 2\ *\ k\ *\ k}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ParitySinglePerm. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\medskip\noindent{\bfseries Result~\ref{res:modal}: modal $\mu$-calculus}\par\nobreak\vskip 2pt\hrule height .4pt\nobreak\vskip 3pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ModalMuParityBridge.evalModal\_iff\_gameModels\ \{K\ :\ KripkeFrame\}\ (hK\ :\ K.WF)\\
\ \ \{\ensuremath{\varphi}\ :\ ModalFormula\}\ (h\ensuremath{\varphi}\ :\ ModalFormula.WF\ K\ \ensuremath{\varphi}\ =\ true)\ \{w\ :\ Nat\}\ (hw\ :\ w\ \textless{}\ K.numWorlds)\ :\\
\ \ evalModal\ K\ emptyVarEnv\ \ensuremath{\varphi}\ w\ =\ true\ \ensuremath{\leftrightarrow}\ GameModels\ K\ \ensuremath{\varphi}\ w}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ModalMuParityBridge. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ModalMuParityBridge.modal\_evalModal\_certification\ \{K\ :\ KripkeFrame\}\ (hK\ :\ K.WF)\\
\ \ \{\ensuremath{\varphi}\ :\ ModalFormula\}\ (h\ensuremath{\varphi}\ :\ ModalFormula.WF\ K\ \ensuremath{\varphi}\ =\ true)\ \{w\ :\ Nat\}\ (hw\ :\ w\ \textless{}\ K.numWorlds)\ :\\
\ \ have\ G\ :=\ evalParityGame\ K\ \ensuremath{\varphi};\\
\ \ (\ensuremath{\exists}\ C,{}\ checkParitySinglePerm\ G\ C\ =\ true)\ \ensuremath{\land}\\
\ \ \ \ \ensuremath{\forall}\ (C\ :\ SinglePermCert),{}\\
\ \ \ \ \ \ checkParitySinglePerm\ G\ C\ =\ true\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ (C.w\ w\ =\ false\ \ensuremath{\leftrightarrow}\ evalModal\ K\ emptyVarEnv\ \ensuremath{\varphi}\ w\ =\ true)\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ (checkParitySinglePermCounted\ G\ C).snd\ \ensuremath{\leq}\\
\ \ \ \ \ \ \ \ \ \ \ \ 15\ *\ Evaluation.formulaSize\ \ensuremath{\varphi}\ *\ Evaluation.frameSize\ K}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ModalMuParityBridge. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\medskip\noindent{\bfseries Result~\ref{res:coherence}: orders and terms}\par\nobreak\vskip 2pt\hrule height .4pt\nobreak\vskip 3pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.CartesianOpenFixDecompile.coherence\_tfae\ (H\ :\ Graph)\ :\\
\ \ (EvenCycles\ H\ \ensuremath{\leftrightarrow}\ HasPerm\ H)\ \ensuremath{\land}\\
\ \ \ \ (HasPerm\ H\ \ensuremath{\leftrightarrow}\ Traced\ H)\ \ensuremath{\land}\ (Traced\ H\ \ensuremath{\leftrightarrow}\ EvenCycles\ H)\ \ensuremath{\land}\ (EvenCycles\ H\ \ensuremath{\leftrightarrow}\ NoOddLimsup\ H)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.CartesianOpenFixDecompile. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.CartesianOpenFixDecompile.decompile\_roundTrip\ \{H\ :\ Graph\}\ \{rank\ :\ Array\ Nat\}\\
\ \ (h\ :\ checkRank\ H\ rank\ =\ true)\ :\\
\ \ have\ u\ :=\ decompileCartesian\ H\ rank;\\
\ \ u.WellTyped\ \ensuremath{\land}\\
\ \ \ \ u.flattenRanks\ =\ List.range\ H.n\ \ensuremath{\land}\\
\ \ \ \ \ \ Iso\ H\ u.denoteGraph\ (val\ rank)\ (unrank\ H\ rank)\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ DiagramIso\ H\ (CartesianOpenFixDecompile.realize\ u\ 0)\ (val\ rank)\ (unrank\ H\ rank)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.CartesianOpenFixDecompile. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.CartesianOpenFixDecompile.flatten\_checked\ \{t\ :\ TracedFixTerm\}\ (h\ :\ t.WellTyped)\ :\\
\ \ checkRank\ t.denoteGraph\ t.flattenRanks.toArray\ =\ true}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.CartesianOpenFixDecompile. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.CartesianOpenFixDecompile.parser\_operations\ (A\ :\ Array\ Nat)\ (E\ :\ Edges)\ :\\
\ \ (parse\ A\ E\ A.size).snd\ +\ List.length\ (parse\ A\ E\ A.size).fst\ =\ 2\ *\ A.size}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.CartesianOpenFixDecompile. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.CartesianOpenFixDecompile.shuntingYard\_eq\_argMaxTree\ (A\ :\ Array\ Nat)\ (E\ :\ Edges)\ :\\
\ \ shuntingYardParse\ A\ E\ =\ argMaxTree\ A\ E\ 0\ A.size}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.CartesianOpenFixDecompile. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.CartesianOpenFixDecompile.shuntingYard\_eq\_checkedSpine\ \{A\ :\ Array\ Nat\}\\
\ \ \{T\ :\ CartesianSpine\ A\}\ (ok\ :\ T.check\ =\ true)\ (E\ :\ Edges)\ :\\
\ \ shuntingYardParse\ A\ E\ =\ readSpine\ T\ E\ A.size\ T.root\ \ensuremath{\land}\ monotoneLeftBound\ A\ =\ T.L}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.CartesianOpenFixDecompile. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.CartesianOpenFixDecompile.checkRank\_linear\ (H\ :\ Graph)\ (r\ :\ Array\ Nat)\ :\\
\ \ (checkRankCounted\ H\ r).fst\ =\ checkRank\ H\ r\ \ensuremath{\land}\\
\ \ \ \ (checkRankCounted\ H\ r).snd\ \ensuremath{\leq}\ 7\ *\ H.n\ +\ 2\ *\ H.game.dst.size}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.CartesianOpenFixDecompile. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.CartesianOpenFixDecompile.winning\_regions\ \{G\ :\ ParityGame\}\ \{C\ :\ SinglePermCert\}\\
\ \ (h\ :\ checkParitySinglePerm\ G\ C\ =\ true)\ (q\ :\ Bool)\ :\\
\ \ have\ D\ :=\ regionGraph\ G\ C\ q;\\
\ \ have\ T\ :=\ decompileRegion\ G\ C\ q;\\
\ \ checkRank\ D\ (List.range\ D.n).toArray\ =\ true\ \ensuremath{\land}\\
\ \ \ \ T.WellTyped\ \ensuremath{\land}\\
\ \ \ \ \ \ T.flattenRanks\ =\ List.range\ D.n\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ Iso\ D\ T.denoteGraph\ id\ id\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ DiagramIso\ D\ (CartesianOpenFixDecompile.realize\ T\ 0)\ id\ id\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ EvenCycles\ D\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ NoOddLimsup\ D\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ (\ensuremath{\forall}\ (v\ :\ Nat),{}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ Region\ G\ C\ q\ v\ \ensuremath{\to}\ T.denoteGraph.pr\ (slot\ G\ C\ q\ v)\ =\ G.pr\ v\ +\ q.toNat)\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ensuremath{\forall}\ (v\ w\ :\ Nat),{}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ Region\ G\ C\ q\ v\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ Region\ G\ C\ q\ w\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ (slot\ G\ C\ q\ w\ \ensuremath{\in}\ T.denoteGraph.adj\ (slot\ G\ C\ q\ v)\ \ensuremath{\leftrightarrow}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ ParitySinglePerm.Step\ G\ C\ q\ v\ w)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.CartesianOpenFixDecompile. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\medskip\noindent{\bfseries Result~\ref{res:category}: laws of composition}\par\nobreak\vskip 2pt\hrule height .4pt\nobreak\vskip 3pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixDoubleCat.compV\_assoc\ \{I\ J\ K\ L\ :\ PortSig\}\ (f\ :\ PortHom\ I\ J)\ (g\ :\ PortHom\ J\ K)\\
\ \ (h\ :\ PortHom\ K\ L)\ :\ compV\ (compV\ f\ g)\ h\ =\ compV\ f\ (compV\ g\ h)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixDoubleCat. Axioms: Quot.sound.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixDoubleCat.vcomp2\_assoc\ \{I\ensuremath{{}_1}\ I\ensuremath{{}_2}\ I\ensuremath{{}_3}\ I\ensuremath{{}_4}\ O\ensuremath{{}_1}\ O\ensuremath{{}_2}\ O\ensuremath{{}_3}\ O\ensuremath{{}_4}\ :\ PortSig\}\\
\ \ \{f\ensuremath{{}_1}\ :\ PortHom\ I\ensuremath{{}_1}\ I\ensuremath{{}_2}\}\ \{f\ensuremath{{}_2}\ :\ PortHom\ I\ensuremath{{}_2}\ I\ensuremath{{}_3}\}\ \{f\ensuremath{{}_3}\ :\ PortHom\ I\ensuremath{{}_3}\ I\ensuremath{{}_4}\}\ \{g\ensuremath{{}_1}\ :\ PortHom\ O\ensuremath{{}_1}\ O\ensuremath{{}_2}\}\\
\ \ \{g\ensuremath{{}_2}\ :\ PortHom\ O\ensuremath{{}_2}\ O\ensuremath{{}_3}\}\ \{g\ensuremath{{}_3}\ :\ PortHom\ O\ensuremath{{}_3}\ O\ensuremath{{}_4}\}\ \{M\ensuremath{{}_1}\ :\ OpenParitySys\ I\ensuremath{{}_1}\ O\ensuremath{{}_1}\}\\
\ \ \{M\ensuremath{{}_2}\ :\ OpenParitySys\ I\ensuremath{{}_2}\ O\ensuremath{{}_2}\}\ \{M\ensuremath{{}_3}\ :\ OpenParitySys\ I\ensuremath{{}_3}\ O\ensuremath{{}_3}\}\ \{M\ensuremath{{}_4}\ :\ OpenParitySys\ I\ensuremath{{}_4}\ O\ensuremath{{}_4}\}\\
\ \ (\ensuremath{\alpha}\ :\ SimSquare\ f\ensuremath{{}_1}\ g\ensuremath{{}_1}\ M\ensuremath{{}_1}\ M\ensuremath{{}_2})\ (\ensuremath{\beta}\ :\ SimSquare\ f\ensuremath{{}_2}\ g\ensuremath{{}_2}\ M\ensuremath{{}_2}\ M\ensuremath{{}_3})\ (\ensuremath{\gamma}\ :\ SimSquare\ f\ensuremath{{}_3}\ g\ensuremath{{}_3}\ M\ensuremath{{}_3}\ M\ensuremath{{}_4})\ :\\
\ \ vcomp2\ (vcomp2\ \ensuremath{\alpha}\ \ensuremath{\beta})\ \ensuremath{\gamma}\ =\ vcomp2\ \ensuremath{\alpha}\ (vcomp2\ \ensuremath{\beta}\ \ensuremath{\gamma})}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixDoubleCat. Axioms: Quot.sound.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixDoubleCat.hcomp2\_idV2\ \{I\ K\ O\ :\ PortSig\}\ (M\ensuremath{{}_1}\ :\ OpenParitySys\ I\ K)\\
\ \ (M\ensuremath{{}_2}\ :\ OpenParitySys\ K\ O)\ :\ hcomp2\ (idV2\ M\ensuremath{{}_1})\ (idV2\ M\ensuremath{{}_2})\ =\ idV2\ (hcomp\ M\ensuremath{{}_1}\ M\ensuremath{{}_2})}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixDoubleCat. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixDoubleCat.idH2\_compV\ \{I\ J\ K\ :\ PortSig\}\ (f\ :\ PortHom\ I\ J)\ (g\ :\ PortHom\ J\ K)\ :\\
\ \ vcomp2\ (idH2\ f)\ (idH2\ g)\ =\ idH2\ (compV\ f\ g)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixDoubleCat. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixDoubleCat.middle\_four\_interchange\ \{I\ensuremath{{}_1}\ I\ensuremath{{}_2}\ I\ensuremath{{}_3}\ K\ensuremath{{}_1}\ K\ensuremath{{}_2}\ K\ensuremath{{}_3}\ O\ensuremath{{}_1}\ O\ensuremath{{}_2}\ O\ensuremath{{}_3}\ :\ PortSig\}\\
\ \ \{f\_in\ :\ PortHom\ I\ensuremath{{}_1}\ I\ensuremath{{}_2}\}\ \{g\_in\ :\ PortHom\ I\ensuremath{{}_2}\ I\ensuremath{{}_3}\}\ \{f\_mid\ :\ PortHom\ K\ensuremath{{}_1}\ K\ensuremath{{}_2}\}\ \{g\_mid\ :\ PortHom\ K\ensuremath{{}_2}\ K\ensuremath{{}_3}\}\\
\ \ \{f\_out\ :\ PortHom\ O\ensuremath{{}_1}\ O\ensuremath{{}_2}\}\ \{g\_out\ :\ PortHom\ O\ensuremath{{}_2}\ O\ensuremath{{}_3}\}\ \{M\ensuremath{{}_1}\ :\ OpenParitySys\ I\ensuremath{{}_1}\ K\ensuremath{{}_1}\}\\
\ \ \{N\ensuremath{{}_1}\ :\ OpenParitySys\ I\ensuremath{{}_2}\ K\ensuremath{{}_2}\}\ \{P\ensuremath{{}_1}\ :\ OpenParitySys\ I\ensuremath{{}_3}\ K\ensuremath{{}_3}\}\ \{M\ensuremath{{}_2}\ :\ OpenParitySys\ K\ensuremath{{}_1}\ O\ensuremath{{}_1}\}\\
\ \ \{N\ensuremath{{}_2}\ :\ OpenParitySys\ K\ensuremath{{}_2}\ O\ensuremath{{}_2}\}\ \{P\ensuremath{{}_2}\ :\ OpenParitySys\ K\ensuremath{{}_3}\ O\ensuremath{{}_3}\}\ (\ensuremath{\alpha}\ :\ SimSquare\ f\_in\ f\_mid\ M\ensuremath{{}_1}\ N\ensuremath{{}_1})\\
\ \ (\ensuremath{\beta}\ :\ SimSquare\ f\_mid\ f\_out\ M\ensuremath{{}_2}\ N\ensuremath{{}_2})\ (\ensuremath{\gamma}\ :\ SimSquare\ g\_in\ g\_mid\ N\ensuremath{{}_1}\ P\ensuremath{{}_1})\\
\ \ (\ensuremath{\delta}\ :\ SimSquare\ g\_mid\ g\_out\ N\ensuremath{{}_2}\ P\ensuremath{{}_2})\ :\\
\ \ vcomp2\ (hcomp2\ \ensuremath{\alpha}\ \ensuremath{\beta})\ (hcomp2\ \ensuremath{\gamma}\ \ensuremath{\delta})\ =\ hcomp2\ (vcomp2\ \ensuremath{\alpha}\ \ensuremath{\gamma})\ (vcomp2\ \ensuremath{\beta}\ \ensuremath{\delta})}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixDoubleCat. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixDoubleCat.assocL\_assocR\ \{I\ K\ L\ O\ :\ PortSig\}\ (M\ensuremath{{}_1}\ :\ OpenParitySys\ I\ K)\\
\ \ (M\ensuremath{{}_2}\ :\ OpenParitySys\ K\ L)\ (M\ensuremath{{}_3}\ :\ OpenParitySys\ L\ O)\ :\\
\ \ vcomp2\ (assocL\ M\ensuremath{{}_1}\ M\ensuremath{{}_2}\ M\ensuremath{{}_3})\ (assocR\ M\ensuremath{{}_1}\ M\ensuremath{{}_2}\ M\ensuremath{{}_3})\ =\ idV2\ (hcomp\ (hcomp\ M\ensuremath{{}_1}\ M\ensuremath{{}_2})\ M\ensuremath{{}_3})}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixDoubleCat. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixDoubleCat.assocR\_assocL\ \{I\ K\ L\ O\ :\ PortSig\}\ (M\ensuremath{{}_1}\ :\ OpenParitySys\ I\ K)\\
\ \ (M\ensuremath{{}_2}\ :\ OpenParitySys\ K\ L)\ (M\ensuremath{{}_3}\ :\ OpenParitySys\ L\ O)\ :\\
\ \ vcomp2\ (assocR\ M\ensuremath{{}_1}\ M\ensuremath{{}_2}\ M\ensuremath{{}_3})\ (assocL\ M\ensuremath{{}_1}\ M\ensuremath{{}_2}\ M\ensuremath{{}_3})\ =\ idV2\ (hcomp\ M\ensuremath{{}_1}\ (hcomp\ M\ensuremath{{}_2}\ M\ensuremath{{}_3}))}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixDoubleCat. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixDoubleCat.leftUnitor\_natural\ \{I\ensuremath{{}_1}\ I\ensuremath{{}_2}\ O\ensuremath{{}_1}\ O\ensuremath{{}_2}\ :\ PortSig\}\ \{f\_in\ :\ PortHom\ I\ensuremath{{}_1}\ I\ensuremath{{}_2}\}\\
\ \ \{f\_out\ :\ PortHom\ O\ensuremath{{}_1}\ O\ensuremath{{}_2}\}\ \{M\ensuremath{{}_1}\ :\ OpenParitySys\ I\ensuremath{{}_1}\ O\ensuremath{{}_1}\}\ \{M\ensuremath{{}_2}\ :\ OpenParitySys\ I\ensuremath{{}_2}\ O\ensuremath{{}_2}\}\\
\ \ (\ensuremath{\alpha}\ :\ SimSquare\ f\_in\ f\_out\ M\ensuremath{{}_1}\ M\ensuremath{{}_2})\ :\\
\ \ vcomp2\ (hcomp2\ (idH2\ f\_in)\ \ensuremath{\alpha})\ (leftUnitor\ M\ensuremath{{}_2})\ =\ vcomp2\ (leftUnitor\ M\ensuremath{{}_1})\ \ensuremath{\alpha}}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixDoubleCat. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixDoubleCat.rightUnitor\_natural\ \{I\ensuremath{{}_1}\ I\ensuremath{{}_2}\ O\ensuremath{{}_1}\ O\ensuremath{{}_2}\ :\ PortSig\}\ \{f\_in\ :\ PortHom\ I\ensuremath{{}_1}\ I\ensuremath{{}_2}\}\\
\ \ \{f\_out\ :\ PortHom\ O\ensuremath{{}_1}\ O\ensuremath{{}_2}\}\ \{M\ensuremath{{}_1}\ :\ OpenParitySys\ I\ensuremath{{}_1}\ O\ensuremath{{}_1}\}\ \{M\ensuremath{{}_2}\ :\ OpenParitySys\ I\ensuremath{{}_2}\ O\ensuremath{{}_2}\}\\
\ \ (\ensuremath{\alpha}\ :\ SimSquare\ f\_in\ f\_out\ M\ensuremath{{}_1}\ M\ensuremath{{}_2})\ :\\
\ \ vcomp2\ (hcomp2\ \ensuremath{\alpha}\ (idH2\ f\_out))\ (rightUnitor\ M\ensuremath{{}_2})\ =\ vcomp2\ (rightUnitor\ M\ensuremath{{}_1})\ \ensuremath{\alpha}}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixDoubleCat. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixDoubleCat.tensorSq\_vcomp2\ \{I\ensuremath{{}_1}\ I\ensuremath{{}_2}\ I\ensuremath{{}_3}\ J\ensuremath{{}_1}\ J\ensuremath{{}_2}\ J\ensuremath{{}_3}\ O\ensuremath{{}_1}\ O\ensuremath{{}_2}\ O\ensuremath{{}_3}\ P\ensuremath{{}_1}\ P\ensuremath{{}_2}\ P\ensuremath{{}_3}\ :\ PortSig\}\\
\ \ \{f\ensuremath{{}_1}\ :\ PortHom\ I\ensuremath{{}_1}\ I\ensuremath{{}_2}\}\ \{f\ensuremath{{}_2}\ :\ PortHom\ I\ensuremath{{}_2}\ I\ensuremath{{}_3}\}\ \{g\ensuremath{{}_1}\ :\ PortHom\ J\ensuremath{{}_1}\ J\ensuremath{{}_2}\}\ \{g\ensuremath{{}_2}\ :\ PortHom\ J\ensuremath{{}_2}\ J\ensuremath{{}_3}\}\\
\ \ \{h\ensuremath{{}_1}\ :\ PortHom\ O\ensuremath{{}_1}\ O\ensuremath{{}_2}\}\ \{h\ensuremath{{}_2}\ :\ PortHom\ O\ensuremath{{}_2}\ O\ensuremath{{}_3}\}\ \{l\ensuremath{{}_1}\ :\ PortHom\ P\ensuremath{{}_1}\ P\ensuremath{{}_2}\}\ \{l\ensuremath{{}_2}\ :\ PortHom\ P\ensuremath{{}_2}\ P\ensuremath{{}_3}\}\\
\ \ \{M\ensuremath{{}_1}\ :\ OpenParitySys\ I\ensuremath{{}_1}\ O\ensuremath{{}_1}\}\ \{N\ensuremath{{}_1}\ :\ OpenParitySys\ I\ensuremath{{}_2}\ O\ensuremath{{}_2}\}\ \{Q\ensuremath{{}_1}\ :\ OpenParitySys\ I\ensuremath{{}_3}\ O\ensuremath{{}_3}\}\\
\ \ \{M\ensuremath{{}_2}\ :\ OpenParitySys\ J\ensuremath{{}_1}\ P\ensuremath{{}_1}\}\ \{N\ensuremath{{}_2}\ :\ OpenParitySys\ J\ensuremath{{}_2}\ P\ensuremath{{}_2}\}\ \{Q\ensuremath{{}_2}\ :\ OpenParitySys\ J\ensuremath{{}_3}\ P\ensuremath{{}_3}\}\\
\ \ (\ensuremath{\alpha}\ :\ SimSquare\ f\ensuremath{{}_1}\ h\ensuremath{{}_1}\ M\ensuremath{{}_1}\ N\ensuremath{{}_1})\ (\ensuremath{\beta}\ :\ SimSquare\ g\ensuremath{{}_1}\ l\ensuremath{{}_1}\ M\ensuremath{{}_2}\ N\ensuremath{{}_2})\ (\ensuremath{\gamma}\ :\ SimSquare\ f\ensuremath{{}_2}\ h\ensuremath{{}_2}\ N\ensuremath{{}_1}\ Q\ensuremath{{}_1})\\
\ \ (\ensuremath{\delta}\ :\ SimSquare\ g\ensuremath{{}_2}\ l\ensuremath{{}_2}\ N\ensuremath{{}_2}\ Q\ensuremath{{}_2})\ (u\ :\ Node\ (I\ensuremath{{}_1}\ \ensuremath{\oplus}\ensuremath{{}_p}\ J\ensuremath{{}_1})\ (O\ensuremath{{}_1}\ \ensuremath{\oplus}\ensuremath{{}_p}\ P\ensuremath{{}_1})\ (M\ensuremath{{}_1}\ \ensuremath{\otimes}\ensuremath{{}_s}\ M\ensuremath{{}_2}).k)\ :\\
\ \ (vcomp2\ (tensorSq\ \ensuremath{\alpha}\ \ensuremath{\beta})\ (tensorSq\ \ensuremath{\gamma}\ \ensuremath{\delta})).map\ u\ =\ (tensorSq\ (vcomp2\ \ensuremath{\alpha}\ \ensuremath{\gamma})\ (vcomp2\ \ensuremath{\beta}\ \ensuremath{\delta})).map\ u}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixDoubleCat. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixCoherence.assoc\_natural\ \{I\ I'{}\ K\ K'{}\ L\ L'{}\ O\ O'{}\ :\ PortSig\}\ \{f\ :\ PortHom\ I\ I'{}\}\\
\ \ \{g\ :\ PortHom\ K\ K'{}\}\ \{h\ :\ PortHom\ L\ L'{}\}\ \{l\ :\ PortHom\ O\ O'{}\}\ \{M\ensuremath{{}_1}\ :\ OpenParitySys\ I\ K\}\\
\ \ \{M\ensuremath{{}_2}\ :\ OpenParitySys\ K\ L\}\ \{M\ensuremath{{}_3}\ :\ OpenParitySys\ L\ O\}\ \{N\ensuremath{{}_1}\ :\ OpenParitySys\ I'{}\ K'{}\}\\
\ \ \{N\ensuremath{{}_2}\ :\ OpenParitySys\ K'{}\ L'{}\}\ \{N\ensuremath{{}_3}\ :\ OpenParitySys\ L'{}\ O'{}\}\ (\ensuremath{\alpha}\ :\ SimSquare\ f\ g\ M\ensuremath{{}_1}\ N\ensuremath{{}_1})\\
\ \ (\ensuremath{\beta}\ :\ SimSquare\ g\ h\ M\ensuremath{{}_2}\ N\ensuremath{{}_2})\ (\ensuremath{\gamma}\ :\ SimSquare\ h\ l\ M\ensuremath{{}_3}\ N\ensuremath{{}_3})\ :\\
\ \ vcomp2\ (hcomp2\ (hcomp2\ \ensuremath{\alpha}\ \ensuremath{\beta})\ \ensuremath{\gamma})\ (assocL\ N\ensuremath{{}_1}\ N\ensuremath{{}_2}\ N\ensuremath{{}_3})\ =\\
\ \ \ \ vcomp2\ (assocL\ M\ensuremath{{}_1}\ M\ensuremath{{}_2}\ M\ensuremath{{}_3})\ (hcomp2\ \ensuremath{\alpha}\ (hcomp2\ \ensuremath{\beta}\ \ensuremath{\gamma}))}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixCoherence. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixCoherence.pentagon\ \{A\ B\ C\ D\ E\ :\ PortSig\}\ (M\ensuremath{{}_1}\ :\ OpenParitySys\ A\ B)\\
\ \ (M\ensuremath{{}_2}\ :\ OpenParitySys\ B\ C)\ (M\ensuremath{{}_3}\ :\ OpenParitySys\ C\ D)\ (M\ensuremath{{}_4}\ :\ OpenParitySys\ D\ E)\\
\ \ (u\ :\ Node\ A\ E\ (hcomp\ (hcomp\ (hcomp\ M\ensuremath{{}_1}\ M\ensuremath{{}_2})\ M\ensuremath{{}_3})\ M\ensuremath{{}_4}).k)\ :\\
\ \ (vcomp2\ (assocL\ (hcomp\ M\ensuremath{{}_1}\ M\ensuremath{{}_2})\ M\ensuremath{{}_3}\ M\ensuremath{{}_4})\ (assocL\ M\ensuremath{{}_1}\ M\ensuremath{{}_2}\ (hcomp\ M\ensuremath{{}_3}\ M\ensuremath{{}_4}))).map\ u\ =\\
\ \ \ \ (vcomp2\ (vcomp2\ (hcomp2\ (assocL\ M\ensuremath{{}_1}\ M\ensuremath{{}_2}\ M\ensuremath{{}_3})\ (idV2\ M\ensuremath{{}_4}))\ (assocL\ M\ensuremath{{}_1}\ (hcomp\ M\ensuremath{{}_2}\ M\ensuremath{{}_3})\ M\ensuremath{{}_4}))\\
\ \ \ \ \ \ \ \ \ \ (hcomp2\ (idV2\ M\ensuremath{{}_1})\ (assocL\ M\ensuremath{{}_2}\ M\ensuremath{{}_3}\ M\ensuremath{{}_4}))).map\\
\ \ \ \ \ \ u}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixCoherence. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixCoherence.triangle\ \{I\ K\ O\ :\ PortSig\}\ (M\ :\ OpenParitySys\ I\ K)\\
\ \ (N\ :\ OpenParitySys\ K\ O)\ (u\ :\ Node\ I\ O\ (hcomp\ (hcomp\ M\ (hid\ K))\ N).k)\ :\\
\ \ (vcomp2\ (assocL\ M\ (hid\ K)\ N)\ (hcomp2\ (idV2\ M)\ (leftUnitor\ N))).map\ u\ =\\
\ \ \ \ (hcomp2\ (rightUnitor\ M)\ (idV2\ N)).map\ u}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixCoherence. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixCoherence.unit\_relays\ \{I\ O\ :\ PortSig\}\ (M\ :\ OpenParitySys\ I\ O)\ :\\
\ \ (hcomp\ (hid\ I)\ M).k\ =\ I.n\ +\ M.k\ \ensuremath{\land}\ (hcomp\ M\ (hid\ O)).k\ =\ M.k\ +\ O.n}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixCoherence. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixCoherence.unit\_not\_invertible\ \{I\ O\ :\ PortSig\}\ (M\ :\ OpenParitySys\ I\ O)\\
\ \ (h\ :\ 0\ \textless{}\ I.n)\ :\\
\ \ \ensuremath{\neg}\ensuremath{\exists}\ \ensuremath{\beta},{}\ \ensuremath{\forall}\ (u\ :\ Node\ I\ O\ (hcomp\ (hid\ I)\ M).k),{}\ (vcomp2\ (leftUnitor\ M)\ \ensuremath{\beta}).map\ u\ =\ u}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixCoherence. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\medskip\noindent{\bfseries Result~\ref{res:compose}: composition of certificates}\par\nobreak\vskip 2pt\hrule height .4pt\nobreak\vskip 3pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixDoubleCat.cert\_every\_cycle\_even\_max\ \{I\ O\ :\ PortSig\}\ \{M\ :\ OpenParitySys\ I\ O\}\\
\ \ \{W\ :\ Node\ I\ O\ M.k\ \ensuremath{\to}\ Bool\}\ \{\ensuremath{\sigma}\ :\ Node\ I\ O\ M.k\ \ensuremath{\to}\ Node\ I\ O\ M.k\}\ \{rank\ :\ Node\ I\ O\ M.k\ \ensuremath{\to}\ Nat\}\\
\ \ (cert\ :\ OpenParityCert\ M\ W\ \ensuremath{\sigma}\ rank)\ (m\ :\ Nat)\ (c\ :\ Fin\ (m\ +\ 1)\ \ensuremath{\to}\ Node\ I\ O\ M.k)\\
\ \ (hcyc\ :\ \ensuremath{\forall}\ (i\ :\ Fin\ (m\ +\ 1)),{}\ StratStep\ M\ W\ \ensuremath{\sigma}\ (c\ i)\ (c\ \ensuremath{\langle}(\ensuremath{\uparrow}i\ +\ 1)\ \%\ (m\ +\ 1),{}\ \ensuremath{\cdots}\ensuremath{\rangle}))\ :\\
\ \ \ensuremath{\exists}\ i,{}\ M.prio\ (c\ i)\ \%\ 2\ =\ 0\ \ensuremath{\land}\ \ensuremath{\forall}\ (j\ :\ Fin\ (m\ +\ 1)),{}\ M.prio\ (c\ j)\ \ensuremath{\leq}\ M.prio\ (c\ i)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixDoubleCat. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixDoubleCat.cert\_no\_odd\_limsup\ \{I\ :\ PortSig\}\ \{M\ :\ OpenParitySys\ I\ emptyPort\}\\
\ \ \{W\ :\ Node\ I\ emptyPort\ M.k\ \ensuremath{\to}\ Bool\}\ \{\ensuremath{\sigma}\ :\ Node\ I\ emptyPort\ M.k\ \ensuremath{\to}\ Node\ I\ emptyPort\ M.k\}\\
\ \ \{rank\ :\ Node\ I\ emptyPort\ M.k\ \ensuremath{\to}\ Nat\}\ (cert\ :\ OpenParityCert\ M\ W\ \ensuremath{\sigma}\ rank)\\
\ \ (\ensuremath{\pi}\ :\ Nat\ \ensuremath{\to}\ Node\ I\ emptyPort\ M.k)\ (hplay\ :\ ConsistentPlay\ M\ W\ \ensuremath{\sigma}\ \ensuremath{\pi})\ (p\ :\ Nat)\\
\ \ (hodd\ :\ p\ \%\ 2\ =\ 1)\ :\\
\ \ \ensuremath{\neg}\ensuremath{\exists}\ T\ensuremath{{}_0},{}\ (\ensuremath{\forall}\ (t\ :\ Nat),{}\ T\ensuremath{{}_0}\ \ensuremath{\leq}\ t\ \ensuremath{\to}\ M.prio\ (\ensuremath{\pi}\ t)\ \ensuremath{\leq}\ p)\ \ensuremath{\land}\ \ensuremath{\forall}\ (T\ :\ Nat),{}\ \ensuremath{\exists}\ t,{}\ T\ \ensuremath{\leq}\ t\ \ensuremath{\land}\ M.prio\ (\ensuremath{\pi}\ t)\ =\ p}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixDoubleCat. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixDoubleCat.cert\_hcomp\_linear\ \{I\ K\ O\ :\ PortSig\}\ (M\ensuremath{{}_1}\ :\ OpenParitySys\ I\ K)\\
\ \ (M\ensuremath{{}_2}\ :\ OpenParitySys\ K\ O)\ \{W\ensuremath{{}_1}\ :\ Node\ I\ K\ M\ensuremath{{}_1}.k\ \ensuremath{\to}\ Bool\}\ \{\ensuremath{\sigma}\ensuremath{{}_1}\ :\ Node\ I\ K\ M\ensuremath{{}_1}.k\ \ensuremath{\to}\ Node\ I\ K\ M\ensuremath{{}_1}.k\}\\
\ \ \{rank\ensuremath{{}_1}\ :\ Node\ I\ K\ M\ensuremath{{}_1}.k\ \ensuremath{\to}\ Nat\}\ \{W\ensuremath{{}_2}\ :\ Node\ K\ O\ M\ensuremath{{}_2}.k\ \ensuremath{\to}\ Bool\}\ \{\ensuremath{\sigma}\ensuremath{{}_2}\ :\ Node\ K\ O\ M\ensuremath{{}_2}.k\ \ensuremath{\to}\ Node\ K\ O\ M\ensuremath{{}_2}.k\}\\
\ \ \{rank\ensuremath{{}_2}\ :\ Node\ K\ O\ M\ensuremath{{}_2}.k\ \ensuremath{\to}\ Nat\}\ (R\ensuremath{{}_2}\ :\ Nat)\ (hff\ :\ FeedForward\ M\ensuremath{{}_1})\\
\ \ (hcompat\ :\ InterfaceCompat\ W\ensuremath{{}_1}\ W\ensuremath{{}_2})\ (hbound\ :\ \ensuremath{\forall}\ (v\ :\ Node\ K\ O\ M\ensuremath{{}_2}.k),{}\ W\ensuremath{{}_2}\ v\ =\ true\ \ensuremath{\to}\ rank\ensuremath{{}_2}\ v\ \textless{}\ R\ensuremath{{}_2})\\
\ \ (cert\ensuremath{{}_1}\ :\ OpenParityCert\ M\ensuremath{{}_1}\ W\ensuremath{{}_1}\ \ensuremath{\sigma}\ensuremath{{}_1}\ rank\ensuremath{{}_1})\ (cert\ensuremath{{}_2}\ :\ OpenParityCert\ M\ensuremath{{}_2}\ W\ensuremath{{}_2}\ \ensuremath{\sigma}\ensuremath{{}_2}\ rank\ensuremath{{}_2})\ :\\
\ \ OpenParityCert\ (hcomp\ M\ensuremath{{}_1}\ M\ensuremath{{}_2})\ (pastedRegion\ W\ensuremath{{}_1}\ W\ensuremath{{}_2})\ (pastedStrategy\ \ensuremath{\sigma}\ensuremath{{}_1}\ \ensuremath{\sigma}\ensuremath{{}_2})\\
\ \ \ \ (pastedRank\ rank\ensuremath{{}_1}\ rank\ensuremath{{}_2}\ R\ensuremath{{}_2})}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixDoubleCat. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixDoubleCat.pasteRanksCounted\_steps\_eq\ (ranks\ensuremath{{}_1}\ ranks\ensuremath{{}_2}\ :\ Array\ Nat)\ :\\
\ \ (pasteRanksCounted\ ranks\ensuremath{{}_1}\ ranks\ensuremath{{}_2}).snd\ =\ ranks\ensuremath{{}_1}.size\ +\ 2\ *\ ranks\ensuremath{{}_2}.size\ \ensuremath{\land}\\
\ \ \ \ (pasteRanksCounted\ ranks\ensuremath{{}_1}\ ranks\ensuremath{{}_2}).fst.size\ =\ ranks\ensuremath{{}_1}.size\ +\ ranks\ensuremath{{}_2}.size}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixDoubleCat. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixDoubleCat.cert\_trace\_guarded\ \{F\ I\ O\ :\ PortSig\}\\
\ \ (M\ :\ OpenParitySys\ (I\ \ensuremath{\oplus}\ensuremath{{}_p}\ F)\ (O\ \ensuremath{\oplus}\ensuremath{{}_p}\ F))\ \{W\ :\ Node\ (I\ \ensuremath{\oplus}\ensuremath{{}_p}\ F)\ (O\ \ensuremath{\oplus}\ensuremath{{}_p}\ F)\ M.k\ \ensuremath{\to}\ Bool\}\\
\ \ \{\ensuremath{\sigma}\ :\ Node\ (I\ \ensuremath{\oplus}\ensuremath{{}_p}\ F)\ (O\ \ensuremath{\oplus}\ensuremath{{}_p}\ F)\ M.k\ \ensuremath{\to}\ Node\ (I\ \ensuremath{\oplus}\ensuremath{{}_p}\ F)\ (O\ \ensuremath{\oplus}\ensuremath{{}_p}\ F)\ M.k\}\\
\ \ \{rank\ :\ Node\ (I\ \ensuremath{\oplus}\ensuremath{{}_p}\ F)\ (O\ \ensuremath{\oplus}\ensuremath{{}_p}\ F)\ M.k\ \ensuremath{\to}\ Nat\}\ (R\ :\ Nat)\ (hsink\ :\ FeedbackSink\ M)\\
\ \ (hcompat\ :\ FeedbackCompat\ W)\ (hguard\ :\ EvenApexGuarded\ M\ W)\\
\ \ (hbound\ :\ \ensuremath{\forall}\ (u\ :\ Node\ (I\ \ensuremath{\oplus}\ensuremath{{}_p}\ F)\ (O\ \ensuremath{\oplus}\ensuremath{{}_p}\ F)\ M.k),{}\ W\ u\ =\ true\ \ensuremath{\to}\ rank\ u\ \textless{}\ R)\\
\ \ (cert\ :\ OpenParityCert\ M\ W\ \ensuremath{\sigma}\ rank)\ :\\
\ \ OpenParityCert\ (traceSys\ F\ I\ O\ M)\ (tracedRegion\ W)\ (tracedStrategy\ \ensuremath{\sigma})\ (tracedRank\ rank\ R)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixDoubleCat. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixDoubleCat.cert\_pullback\_iso\ \{I\ensuremath{{}_1}\ I\ensuremath{{}_2}\ O\ensuremath{{}_1}\ O\ensuremath{{}_2}\ :\ PortSig\}\ \{f\_in\ :\ PortHom\ I\ensuremath{{}_1}\ I\ensuremath{{}_2}\}\\
\ \ \{g\_in\ :\ PortHom\ I\ensuremath{{}_2}\ I\ensuremath{{}_1}\}\ \{f\_out\ :\ PortHom\ O\ensuremath{{}_1}\ O\ensuremath{{}_2}\}\ \{g\_out\ :\ PortHom\ O\ensuremath{{}_2}\ O\ensuremath{{}_1}\}\\
\ \ \{M\ensuremath{{}_1}\ :\ OpenParitySys\ I\ensuremath{{}_1}\ O\ensuremath{{}_1}\}\ \{M\ensuremath{{}_2}\ :\ OpenParitySys\ I\ensuremath{{}_2}\ O\ensuremath{{}_2}\}\\
\ \ (iso\ :\ SimIso\ f\_in\ g\_in\ f\_out\ g\_out\ M\ensuremath{{}_1}\ M\ensuremath{{}_2})\ \{W\ensuremath{{}_2}\ :\ Node\ I\ensuremath{{}_2}\ O\ensuremath{{}_2}\ M\ensuremath{{}_2}.k\ \ensuremath{\to}\ Bool\}\\
\ \ \{\ensuremath{\sigma}\ensuremath{{}_2}\ :\ Node\ I\ensuremath{{}_2}\ O\ensuremath{{}_2}\ M\ensuremath{{}_2}.k\ \ensuremath{\to}\ Node\ I\ensuremath{{}_2}\ O\ensuremath{{}_2}\ M\ensuremath{{}_2}.k\}\ \{rank\ensuremath{{}_2}\ :\ Node\ I\ensuremath{{}_2}\ O\ensuremath{{}_2}\ M\ensuremath{{}_2}.k\ \ensuremath{\to}\ Nat\}\\
\ \ (cert\ensuremath{{}_2}\ :\ OpenParityCert\ M\ensuremath{{}_2}\ W\ensuremath{{}_2}\ \ensuremath{\sigma}\ensuremath{{}_2}\ rank\ensuremath{{}_2})\ :\\
\ \ OpenParityCert\ M\ensuremath{{}_1}\ (fun\ u\ =\textgreater{}\ W\ensuremath{{}_2}\ (iso.fwd.map\ u))\ (fun\ u\ =\textgreater{}\ iso.bwd.map\ (\ensuremath{\sigma}\ensuremath{{}_2}\ (iso.fwd.map\ u)))\\
\ \ \ \ fun\ u\ =\textgreater{}\ rank\ensuremath{{}_2}\ (iso.fwd.map\ u)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixDoubleCat. Axioms: Classical.choice, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.CartesianOpenFixDecompile.diagram\_cert\ \{a\ :\ Nat\}\ \{t\ :\ TracedFixTerm\}\\
\ \ (h\ :\ t.Typed\ a)\ :\ Certified\ (CartesianOpenFixDecompile.realize\ t\ a)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.CartesianOpenFixDecompile. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\medskip\noindent{\bfseries Result~\ref{res:unify}: well-founded model at depth two}\par\nobreak\vskip 2pt\hrule height .4pt\nobreak\vskip 3pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.FixpointUnification.wfs\_modal\ \{P\ :\ GroundProgram\}\ (hr\ :\ InRange\ P)\ \{a\ :\ Nat\}\\
\ \ (ha\ :\ a\ \textless{}\ P.numAtoms)\ :\\
\ \ (evalModal\ (ruleFrame\ P)\ emptyVarEnv\ trueFormula\ a\ =\ true\ \ensuremath{\leftrightarrow}\ wfsT\ P\ a\ =\ true)\ \ensuremath{\land}\\
\ \ \ \ (evalModal\ (ruleFrame\ P)\ emptyVarEnv\ falseFormula\ a\ =\ true\ \ensuremath{\leftrightarrow}\ wfsF\ P\ a\ =\ true)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.FixpointUnification. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.FixpointUnification.formula\_alternates\ :\\
\ \ trueFormula\ =\\
\ \ \ \ \ \ ModalFormula.mu\ 0\\
\ \ \ \ \ \ \ \ (ModalFormula.dia\ 0\\
\ \ \ \ \ \ \ \ \ \ ((ModalFormula.box\ 1\ (ModalFormula.var\ 0)).and\\
\ \ \ \ \ \ \ \ \ \ \ \ (ModalFormula.box\ 2\ (ModalFormula.nu\ 1\ (blockedBody\ (ModalFormula.var\ 0))))))\ \ensuremath{\land}\\
\ \ \ \ 0\ \ensuremath{\in}\ (ModalFormula.nu\ 1\ (blockedBody\ (ModalFormula.var\ 0))).freeVars\ \ensuremath{\land}\\
\ \ \ \ \ \ Evaluation.formulaSize\ trueFormula\ =\ 13\ \ensuremath{\land}\ Evaluation.formulaSize\ falseFormula\ =\ 19}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.FixpointUnification. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.FixpointUnification.frame\_size\ (P\ :\ GroundProgram)\ :\\
\ \ Evaluation.frameSize\ (ruleFrame\ P)\ \ensuremath{\leq}\ P.numAtoms\ +\ 2\ *\ P.rules.length\ +\ literals\ P}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.FixpointUnification. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.FixpointUnification.wfs\_parity\_certification\ \{P\ :\ GroundProgram\}\ (hr\ :\ InRange\ P)\\
\ \ \{a\ :\ Nat\}\ (ha\ :\ a\ \textless{}\ P.numAtoms)\ :\\
\ \ have\ G\ :=\ evalParityGame\ (ruleFrame\ P)\ trueFormula;\\
\ \ have\ H\ :=\ evalParityGame\ (ruleFrame\ P)\ falseFormula;\\
\ \ have\ size\ :=\ P.numAtoms\ +\ 2\ *\ P.rules.length\ +\ literals\ P;\\
\ \ (\ensuremath{\exists}\ C,{}\ checkParitySinglePerm\ G\ C\ =\ true)\ \ensuremath{\land}\\
\ \ \ \ (\ensuremath{\exists}\ D,{}\ checkParitySinglePerm\ H\ D\ =\ true)\ \ensuremath{\land}\\
\ \ \ \ \ \ (\ensuremath{\forall}\ (C\ :\ SinglePermCert),{}\\
\ \ \ \ \ \ \ \ \ \ checkParitySinglePerm\ G\ C\ =\ true\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ (C.w\ a\ =\ false\ \ensuremath{\leftrightarrow}\ wfsT\ P\ a\ =\ true)\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ (checkParitySinglePermCounted\ G\ C).snd\ \ensuremath{\leq}\ 195\ *\ size)\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ensuremath{\forall}\ (D\ :\ SinglePermCert),{}\\
\ \ \ \ \ \ \ \ \ \ checkParitySinglePerm\ H\ D\ =\ true\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ (D.w\ a\ =\ false\ \ensuremath{\leftrightarrow}\ wfsF\ P\ a\ =\ true)\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ (checkParitySinglePermCounted\ H\ D).snd\ \ensuremath{\leq}\ 285\ *\ size}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.FixpointUnification. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.FixpointUnification.certificates\_agree\ \{P\ :\ GroundProgram\}\ (hr\ :\ InRange\ P)\\
\ \ \{t\ f\ :\ AtomSet\}\ \{k\ :\ Nat\ \ensuremath{\to}\ Nat\}\ (cert\ :\ SingleRankCert\ P\ t\ f\ k)\ \{C\ D\ :\ SinglePermCert\}\\
\ \ (hC\ :\ checkParitySinglePerm\ (evalParityGame\ (ruleFrame\ P)\ trueFormula)\ C\ =\ true)\\
\ \ (hD\ :\ checkParitySinglePerm\ (evalParityGame\ (ruleFrame\ P)\ falseFormula)\ D\ =\ true)\ \{a\ :\ Nat\}\\
\ \ (ha\ :\ a\ \textless{}\ P.numAtoms)\ :\ (t\ a\ =\ true\ \ensuremath{\leftrightarrow}\ C.w\ a\ =\ false)\ \ensuremath{\land}\ (f\ a\ =\ true\ \ensuremath{\leftrightarrow}\ D.w\ a\ =\ false)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.FixpointUnification. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\medskip\noindent{\bfseries Result~\ref{res:threshold}: threshold rules}\par\nobreak\vskip 2pt\hrule height .4pt\nobreak\vskip 3pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.aggSingleRank\_iff\ \{P\ :\ AggProgram\}\ (wf\ :\ P.WF)\ (t\ f\ :\ AtomSet)\ :\\
\ \ (\ensuremath{\exists}\ k,{}\ AggSingleRankCert\ P\ t\ f\ k)\ \ensuremath{\leftrightarrow}\ t\ =\ aggWfsT\ P\ \ensuremath{\land}\ f\ =\ aggWfsF\ P}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.checkAggSingleFlat\_iff\ (p\ :\ Flat)\ (s\ :\ Array\ WfsVal)\\
\ \ (rank\ :\ Array\ Nat)\ :\\
\ \ checkAggSingleFlat\ p\ s\ rank\ =\ true\ \ensuremath{\leftrightarrow}\\
\ \ \ \ p.Layout\ \ensuremath{\land}\\
\ \ \ \ \ \ p.decode.WF\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ s.size\ =\ p.n\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ rank.size\ =\ p.n\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ AggSingleRankCert\ p.decode\ (trueSet\ s)\ (falseSet\ s)\ fun\ a\ =\textgreater{}\ rank.getD\ a\ 0}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.checkAggSingleFlat\_exact\ (p\ :\ Flat)\ (s\ :\ Array\ WfsVal)\ :\\
\ \ (\ensuremath{\exists}\ rank,{}\ checkAggSingleFlat\ p\ s\ rank\ =\ true)\ \ensuremath{\leftrightarrow}\\
\ \ \ \ p.Layout\ \ensuremath{\land}\\
\ \ \ \ \ \ p.decode.WF\ \ensuremath{\land}\ s.size\ =\ p.n\ \ensuremath{\land}\ trueSet\ s\ =\ aggWfsT\ p.decode\ \ensuremath{\land}\ falseSet\ s\ =\ aggWfsF\ p.decode}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.checkAggSingleFlat\_visits\ (p\ :\ Flat)\ (h\ :\ p.Layout)\\
\ \ (s\ :\ Array\ WfsVal)\ (rank\ :\ Array\ Nat)\ (hs\ :\ s.size\ =\ p.n)\ (hk\ :\ rank.size\ =\ p.n)\ :\\
\ \ (checkAggSingleFlatCounted\ p\ s\ rank).snd\ =\ 2\ *\ p.n\ +\ p.headers.size\ +\ p.entries.size}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.solver\_flat\ (p\ :\ Flat)\ (h\ :\ p.Layout)\ (wf\ :\ p.decode.WF)\ :\\
\ \ checkAggSingleFlatCounted\ p\ (solveAggCertifying\ p.decode).fst\\
\ \ \ \ \ \ (solveAggCertifying\ p.decode).snd\ =\\
\ \ \ \ (true,{}\ 2\ *\ p.n\ +\ p.headers.size\ +\ p.entries.size)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.signed\_shift\ (p\ q\ :\ Body)\ (x\ y\ :\ AtomSet)\ (t\ :\ Int)\ :\\
\ \ t\ \ensuremath{\leq}\ \ensuremath{\uparrow}(weight\ x\ p)\ -{}\ \ensuremath{\uparrow}(weight\ y\ q)\ \ensuremath{\leftrightarrow}\ (t\ +\ \ensuremath{\uparrow}(mass\ q)).toNat\ \ensuremath{\leq}\ weight\ x\ p\ +\ weight\ (negated\ y)\ q}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.normalToAgg\_cert\_iff\ (Q\ :\ GroundProgram)\ (t\ f\ :\ AtomSet)\\
\ \ (k\ :\ Nat\ \ensuremath{\to}\ Nat)\ :\ AggSingleRankCert\ (normalToAgg\ Q)\ t\ f\ k\ \ensuremath{\leftrightarrow}\ SingleRankCert\ Q\ t\ f\ k}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.normalToAgg\_model\ \{Q\ :\ GroundProgram\}\ (hq\ :\ InRange\ Q)\ :\\
\ \ (\ensuremath{\forall}\ (p\ :\ Pair),{}\ \ensuremath{\Phi}\ (aggStep\ (normalToAgg\ Q))\ p\ =\ \ensuremath{\Phi}\ (fun\ x\ y\ =\textgreater{}\ reductTp\ Q\ y\ x)\ p)\ \ensuremath{\land}\\
\ \ \ \ aggWfsT\ (normalToAgg\ Q)\ =\ wfsT\ Q\ \ensuremath{\land}\ aggWfsF\ (normalToAgg\ Q)\ =\ wfsF\ Q}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\medskip\noindent{\bfseries Result~\ref{res:aft}: approximation}\par\nobreak\vskip 2pt\hrule height .4pt\nobreak\vskip 3pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.BilatticeAft.finite\_bilattice\ (n\ :\ Nat)\ :\\
\ \ Complete\ (Precision\ incl)\ \ensuremath{\land}\\
\ \ \ \ Complete\ (Truth\ incl)\ \ensuremath{\land}\\
\ \ \ \ \ \ \ensuremath{\forall}\ (p\ q\ :\ Tw\ (Sets\ n)),{}\\
\ \ \ \ \ \ \ \ \ensuremath{\tau}\ (\ensuremath{\tau}\ p)\ =\ p\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ (Precision\ incl\ p\ q\ \ensuremath{\to}\ Precision\ incl\ (\ensuremath{\tau}\ p)\ (\ensuremath{\tau}\ q))\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ (Truth\ incl\ p\ q\ \ensuremath{\to}\ Truth\ incl\ (\ensuremath{\tau}\ q)\ (\ensuremath{\tau}\ p))\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ (Consistent\ incl\ p\ \ensuremath{\to}\ Consistent\ incl\ (\ensuremath{\tau}\ p))}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.BilatticeAft. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.BilatticeAft.fundamental\ \{n\ :\ Nat\}\ \{f\ :\ BilatticeAft.Step\}\ (h\ :\ Mixed\ n\ f)\ :\\
\ \ have\ t\ :=\ lfp\ n\ (\ensuremath{\Gamma}\ n\ f\ \ensuremath{\circ}\ \ensuremath{\Gamma}\ n\ f);\\
\ \ have\ p\ :=\ (t,{}\ \ensuremath{\Gamma}\ n\ f\ t);\\
\ \ LeastPair\ n\ (D\ n\ f)\ p\ \ensuremath{\land}\\
\ \ \ \ LeastPair\ n\ (W\ n\ f)\ p\ \ensuremath{\land}\\
\ \ \ \ \ \ stage\ n\ f\ (n\ +\ 1)\ =\ p\ \ensuremath{\land}\ LeastFix\ (\ensuremath{\Gamma}\ n\ f\ \ensuremath{\circ}\ \ensuremath{\Gamma}\ n\ f)\ t\ \ensuremath{\land}\ Consistent\ SubSet\ p}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.BilatticeAft. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.BilatticeAft.lax\_change\_of\_base\ \{n\ :\ Nat\}\ \{f\ :\ BilatticeAft.Step\}\ \{m\ :\ Nat\}\\
\ \ \{g\ :\ BilatticeAft.Step\}\ (a\ :\ Mixed\ n\ f)\ (b\ :\ Mixed\ m\ g)\ (k\ :\ Op)\\
\ \ (mono\ :\ \ensuremath{\forall}\ \{x\ y\ :\ AtomSet\},{}\ SubSet\ x\ y\ \ensuremath{\to}\ SubSet\ (k\ x)\ (k\ y))\ (z\ :\ k\ empty\ =\ empty)\\
\ \ (cell\ :\ \ensuremath{\forall}\ (p\ :\ Pair),{}\ BilatticeAft.Prec\ (\ensuremath{\Phi}\ g\ (onPair\ k\ p))\ (onPair\ k\ (\ensuremath{\Phi}\ f\ p)))\ :\\
\ \ onPair\ k\ (BilatticeAft.model\ n\ f)\ =\ BilatticeAft.model\ m\ g}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.BilatticeAft. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\medskip\noindent{\bfseries Result~\ref{res:quorum}: quorums}\par\nobreak\vskip 2pt\hrule height .4pt\nobreak\vskip 3pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.Quorum.exists\_equivalent\ (t\ :\ Nat)\ :\\
\ \ \ensuremath{\exists}\ Q,{}\ Quorum.EquivalentDNF\ t\ Q}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.Quorum.exponential\_separation\ \{Q\ :\ GroundProgram\}\ \{t\ :\ Nat\}\\
\ \ (e\ :\ Quorum.EquivalentDNF\ t\ Q)\ :\\
\ \ (Quorum.quorum\ t).rules.length\ =\ 1\ \ensuremath{\land}\\
\ \ \ \ AggregateSingleRank.literalCount\ (Quorum.quorum\ t).rules\ =\ 2\ *\ t\ \ensuremath{\land}\\
\ \ \ \ \ \ 2\ \textasciicircum{}\ t\ \ensuremath{\leq}\ Quorum.Nat.choose\ (2\ *\ t)\ t\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ Quorum.Nat.choose\ (2\ *\ t)\ t\ \ensuremath{\leq}\ Q.rules.length\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ensuremath{\forall}\ (s\ :\ Array\ WfsVal)\ (r\ :\ Array\ Nat),{}\\
\ \ \ \ \ \ \ \ \ \ \ \ s.size\ =\ 2\ *\ t\ +\ 1\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ r.size\ =\ 2\ *\ t\ +\ 1\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ (checkAggSingleCounted\ (Quorum.quorum\ t)\ s\ r).snd\ =\ 2\ *\ (2\ *\ t\ +\ 1)\ +\ 1\ +\ 2\ *\ t}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\medskip\noindent{\bfseries Result~\ref{res:normal}: normal programs}\par\nobreak\vskip 2pt\hrule height .4pt\nobreak\vskip 3pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsSingleRank.wfsSingleRank\_iff\ \{P\ :\ GroundProgram\}\ (hr\ :\ InRange\ P)\\
\ \ (t\ f\ :\ AtomSet)\ :\\
\ \ (\ensuremath{\exists}\ rank,{}\ SingleRankCert\ P\ t\ f\ rank)\ \ensuremath{\leftrightarrow}\ SameSet\ t\ (wfsT\ P)\ \ensuremath{\land}\ SameSet\ f\ (wfsF\ P)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsSingleProof. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsSingleRank.wfsSingleRank\_gamma\_iff\ \{P\ :\ GroundProgram\}\ (hr\ :\ InRange\ P)\\
\ \ (t\ f\ :\ AtomSet)\ :\\
\ \ (\ensuremath{\exists}\ rank,{}\ SingleRankCert\ P\ t\ f\ rank)\ \ensuremath{\leftrightarrow}\\
\ \ \ \ SameSet\ t\ (gamma\ P\ (gamma\ P\ t))\ \ensuremath{\land}\\
\ \ \ \ \ \ (\ensuremath{\forall}\ (u\ :\ AtomSet),{}\ SubSet\ (gamma\ P\ (gamma\ P\ u))\ u\ \ensuremath{\to}\ SubSet\ t\ u)\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ SameSet\ f\ (complGamma\ P\ t)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsSingleProof. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsSingleRank.factChain\_tight\ \{n\ :\ Nat\}\ (hn\ :\ 0\ \textless{}\ n)\ :\\
\ \ (\ensuremath{\exists}\ t\ f\ rank,{}\ SingleRankCert\ (factChain\ n)\ t\ f\ rank)\ \ensuremath{\land}\\
\ \ \ \ \ensuremath{\forall}\ (t\ f\ :\ AtomSet)\ (rank\ :\ Nat\ \ensuremath{\to}\ Nat),{}\\
\ \ \ \ \ \ SingleRankCert\ (factChain\ n)\ t\ f\ rank\ \ensuremath{\to}\ \ensuremath{\forall}\ (i\ :\ Nat),{}\ i\ \textless{}\ n\ \ensuremath{\to}\ t\ i\ =\ true\ \ensuremath{\land}\ rank\ i\ =\ i}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsSingleExamples. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsSingleRank.singleSccChain\_stronglyConnected\ (k\ a\ b\ :\ Nat)\\
\ \ (ha\ :\ a\ \textless{}\ (singleSccChain\ k).numAtoms)\ (hb\ :\ b\ \textless{}\ (singleSccChain\ k).numAtoms)\ :\\
\ \ Depends\ (singleSccChain\ k)\ a\ b}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsSccChain. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsSingleRank.singleSccChain\_rounds\ (k\ :\ Nat)\ :\\
\ \ Rounds\ (singleSccChain\ k)\ ((k\ +\ 1)\ /\ 2\ +\ 1)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsSccChain. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsSingleRank.singleSccChain\_tight\ (k\ :\ Nat)\ :\\
\ \ (\ensuremath{\exists}\ t\ f\ rank,{}\ SingleRankCert\ (singleSccChain\ k)\ t\ f\ rank)\ \ensuremath{\land}\\
\ \ \ \ \ensuremath{\forall}\ (t\ f\ :\ AtomSet)\ (rank\ :\ Nat\ \ensuremath{\to}\ Nat),{}\\
\ \ \ \ \ \ SingleRankCert\ (singleSccChain\ k)\ t\ f\ rank\ \ensuremath{\to}\ \ensuremath{\forall}\ (i\ :\ Nat),{}\ i\ \ensuremath{\leq}\ k\ \ensuremath{\to}\ rank\ i\ =\ i}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsSccChain. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsSingleRank.solveAndCertify\_complete\ \{P\ :\ FlatProgram\}\ (wf\ :\ P.WF)\ :\\
\ \ \ensuremath{\exists}\ v\ k,{}\ solveAndCertify\ P\ =\ some\ (v,{}\ k)\ \ensuremath{\land}\ checkSingleFlat\ P\ v\ k\ =\ true}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsSolver. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsSingleRank.solveAndCertify\_sound\ \{P\ :\ FlatProgram\}\ \{v\ :\ Values\}\ \{k\ :\ Levels\}\\
\ \ (h\ :\ solveAndCertify\ P\ =\ some\ (v,{}\ k))\ :\\
\ \ checkSingleFlat\ P\ v\ k\ =\ true\ \ensuremath{\land}\\
\ \ \ \ SameSet\ (flatT\ v)\ (wfsT\ P.toGround)\ \ensuremath{\land}\ SameSet\ (flatF\ v)\ (wfsF\ P.toGround)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsSolver. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsAlternating.CSR.checkGame\_exact\ (G\ :\ WinMoveGame)\ (v\ :\ Values)\ :\\
\ \ (\ensuremath{\exists}\ k,{}\ CSR.checkGame\ G\ v\ k\ =\ true)\ \ensuremath{\leftrightarrow}\\
\ \ \ \ CSR.WF\ G\ \ensuremath{\land}\ CSR.Labels\ G\ v\ \ensuremath{\land}\ CSR.GameModel\ G\ (flatT\ v)\ (flatF\ v)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsAlternating. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsAlternating.CSR.checkArg\_exact\ (G\ :\ ArgFramework)\ (v\ :\ Values)\ :\\
\ \ (\ensuremath{\exists}\ k,{}\ CSR.checkArg\ G\ v\ k\ =\ true)\ \ensuremath{\leftrightarrow}\\
\ \ \ \ CSR.WF\ G\ \ensuremath{\land}\ CSR.Labels\ G\ v\ \ensuremath{\land}\ CSR.Grounded\ G\ (flatT\ v)\ (flatF\ v)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsAlternating. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\medskip\noindent{\bfseries Result~\ref{res:paths}: shortest paths}\par\nobreak\vskip 2pt\hrule height .4pt\nobreak\vskip 3pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.Tropical.tropical\_exact\ \{G\ :\ Tropical.Graph\}\ (wf\ :\ G.WF)\\
\ \ (d\ :\ Tropical.Dist)\ :\\
\ \ ((\ensuremath{\exists}\ r,{}\ Tropical.Cert\ G\ d\ r)\ \ensuremath{\leftrightarrow}\ Tropical.Shortest\ G\ d)\ \ensuremath{\land}\\
\ \ \ \ (Tropical.Shortest\ G\ d\ \ensuremath{\leftrightarrow}\ Tropical.LeastBellman\ G\ d)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.Tropical.checkTropical\_spec\ (G\ :\ Tropical.Graph)\\
\ \ (d\ :\ Tropical.Dist)\ (r\ :\ Nat\ \ensuremath{\to}\ Nat)\ :\\
\ \ ((Tropical.checkTropical\ G\ d\ r).fst\ =\ true\ \ensuremath{\leftrightarrow}\ Tropical.Cert\ G\ d\ r)\ \ensuremath{\land}\\
\ \ \ \ (Tropical.checkTropical\ G\ d\ r).snd\ =\ G.n\ +\ Tropical.edgeCount\ G}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.Tropical.quantitative\_tie\_breaking\ \{G\ :\ Tropical.Graph\}\\
\ \ (wf\ :\ G.WF)\ (d\ :\ Tropical.Dist)\ :\\
\ \ ((\ensuremath{\exists}\ r,{}\ (Tropical.checkTropical\ G\ d\ r).fst\ =\ true)\ \ensuremath{\leftrightarrow}\\
\ \ \ \ \ \ Tropical.Shortest\ G\ d\ \ensuremath{\land}\ Tropical.LeastBellman\ G\ d)\ \ensuremath{\land}\\
\ \ \ \ \ensuremath{\forall}\ (r\ :\ Nat\ \ensuremath{\to}\ Nat),{}\ (Tropical.checkTropical\ G\ d\ r).snd\ =\ G.n\ +\ Tropical.edgeCount\ G}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\medskip\noindent{\bfseries Result~\ref{res:table}: table certificates}\par\nobreak\vskip 2pt\hrule height .4pt\nobreak\vskip 3pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsLoglinearJoin.checkTableLoglinear\_iff\ (P\ :\ Schema)\ (db\ :\ List\ Fact)\\
\ \ (A\ :\ Array\ Fact)\ (status\ :\ Array\ WfsVal)\ :\\
\ \ (\ensuremath{\exists}\ ranks,{}\ checkTableLoglinear\ P\ db\ A\ status\ ranks\ =\ true)\ \ensuremath{\leftrightarrow}\\
\ \ \ \ WF\ P\ db\ \ensuremath{\land}\\
\ \ \ \ \ \ Ordered\ A.toList\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ (\ensuremath{\forall}\ (f\ :\ Fact),{}\ f\ \ensuremath{\in}\ A.toList\ \ensuremath{\to}\ typed\ P\ f)\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ WfsNonGround.Closed\ P\ db\ A.toList\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ status.size\ =\ A.size\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ensuremath{\forall}\ (N\ :\ Nat),{}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ Covers\ P\ db\ A.toList\ N\ \ensuremath{\to}\ reportedWfs\ A\ status\ =\ WfsNonGround.model\ P\ db\ N}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsLoglinearJoin. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsLoglinearJoin.checkTableLoglinear\_steps\_le\ (P\ :\ Schema)\ (db\ :\ List\ Fact)\\
\ \ (A\ :\ Array\ Fact)\ (status\ :\ Array\ WfsVal)\ (ranks\ :\ Array\ Nat)\ :\\
\ \ have\ res\ :=\ checkTableLoglinearCounted\ P\ db\ A\ status\ ranks;\\
\ \ res.steps\ \ensuremath{\leq}\\
\ \ \ \ 2\ *\\
\ \ \ \ \ \ \ \ (P.clauses.length\ +\ db.length\ +\ A.size\ +\ res.joinCandidates\ +\ res.activeRules\ +\\
\ \ \ \ \ \ \ \ \ \ res.activeLits)\ *\\
\ \ \ \ \ \ (A.size.log2\ +\ 3)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsLoglinearJoin. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsLoglinearJoin.mem\_joinSortedCounted\_iff\ \{A\ :\ Array\ Fact\}\ (ho\ :\ Ordered\ A.toList)\\
\ \ (bs\ :\ List\ Atom)\ (s\ :\ Env)\ (e\ :\ Nat\ \ensuremath{\to}\ Nat)\ :\\
\ \ (\ensuremath{\exists}\ u,{}\ u\ \ensuremath{\in}\ (joinSortedCounted\ A\ bs\ s).envs\ \ensuremath{\land}\ WfsNonGround.Fits\ u\ e)\ \ensuremath{\leftrightarrow}\\
\ \ \ \ WfsNonGround.Fits\ s\ e\ \ensuremath{\land}\ \ensuremath{\forall}\ (b\ :\ Atom),{}\ b\ \ensuremath{\in}\ bs\ \ensuremath{\to}\ ground\ b\ e\ \ensuremath{\in}\ A.toList}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsLoglinearJoin. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsLoglinearJoin.joinSortedCounted\_comparisons\_le\ (A\ :\ Array\ Fact)\ (bs\ :\ List\ Atom)\\
\ \ (s\ :\ Env)\ :\\
\ \ have\ res\ :=\ joinSortedCounted\ A\ bs\ s;\\
\ \ res.comparisons\ \ensuremath{\leq}\ 2\ *\ (A.size.log2\ +\ 1)\ +\ res.candidates\ *\ (2\ *\ A.size.log2\ +\ 3)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsLoglinearJoin. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsNonGround.solver\_complete\ \{P\ :\ Schema\}\ \{db\ :\ List\ Fact\}\ (wf\ :\ WF\ P\ db)\ :\\
\ \ \ensuremath{\exists}\ ans,{}\\
\ \ \ \ solveNonGroundAndCertify\ P\ db\ =\ some\ ans\ \ensuremath{\land}\\
\ \ \ \ \ \ checkNonGroundSingle\ P\ db\ ans.table\ ans.vals\ ans.ranks\ =\ true\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ Least\ P\ db\ ans.table.toList}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsNonGround. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsNonGround.solver\_sound\ \{P\ :\ Schema\}\ \{db\ :\ List\ Fact\}\ \{ans\ :\ Answer\}\\
\ \ (h\ :\ solveNonGroundAndCertify\ P\ db\ =\ some\ ans)\ :\\
\ \ checkNonGroundSingle\ P\ db\ ans.table\ ans.vals\ ans.ranks\ =\ true\ \ensuremath{\land}\\
\ \ \ \ Least\ P\ db\ ans.table.toList\ \ensuremath{\land}\\
\ \ \ \ \ \ \ensuremath{\forall}\ (N\ :\ Nat),{}\\
\ \ \ \ \ \ \ \ (\ensuremath{\forall}\ (x\ :\ Nat),{}\ x\ \ensuremath{\in}\ constants\ P\ db\ \ensuremath{\to}\ x\ \textless{}\ N)\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ reported\ ans.table\ ans.vals\ =\ WfsNonGround.model\ P\ db\ N}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsNonGround. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\medskip\noindent{\bfseries Result~\ref{res:guarded}: guarded tables}\par\nobreak\vskip 2pt\hrule height .4pt\nobreak\vskip 3pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsLoglinearJoin.guardedTableCert\_exact\ \{P\ :\ Schema\}\ \{db\ :\ List\ Fact\}\ \{N\ :\ Nat\}\\
\ \ (wf\ :\ WF\ P\ db)\ (hc\ :\ \ensuremath{\forall}\ (x\ :\ Nat),{}\ x\ \ensuremath{\in}\ constants\ P\ db\ \ensuremath{\to}\ x\ \textless{}\ N)\ (s\ :\ Fact\ \ensuremath{\to}\ Bool\ \ensuremath{\times}\ Bool)\ :\\
\ \ (\ensuremath{\exists}\ A\ t\ f\ k\ g,{}\\
\ \ \ \ \ \ GuardedTableCert\ P\ db\ A\ t\ f\ k\ g\ \ensuremath{\land}\ Covers\ P\ db\ A.toList\ N\ \ensuremath{\land}\ reportedSet\ A\ t\ f\ =\ s)\ \ensuremath{\leftrightarrow}\\
\ \ \ \ s\ =\ WfsNonGround.model\ P\ db\ N}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsLoglinearJoin. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsLoglinearJoin.guardedTableCert\_sound\ \{P\ :\ Schema\}\ \{db\ :\ List\ Fact\}\\
\ \ \{A\ :\ Array\ Fact\}\ \{t\ f\ :\ AtomSet\}\ \{k\ :\ Nat\ \ensuremath{\to}\ Nat\}\ \{g\ N\ :\ Nat\}\\
\ \ (cert\ :\ GuardedTableCert\ P\ db\ A\ t\ f\ k\ g)\ (hcov\ :\ Covers\ P\ db\ A.toList\ N)\ :\\
\ \ A.toList\ \ensuremath{\subseteq}\ herbrand\ P\ N\ \ensuremath{\land}\\
\ \ \ \ reportedSet\ A\ t\ f\ =\ WfsNonGround.model\ P\ db\ N\ \ensuremath{\land}\\
\ \ \ \ \ \ \ensuremath{\forall}\ (x\ :\ Fact),{}\\
\ \ \ \ \ \ \ \ x\ \ensuremath{\in}\ herbrand\ P\ N\ \ensuremath{\to}\ \ensuremath{\neg}x\ \ensuremath{\in}\ A.toList\ \ensuremath{\to}\ WfsNonGround.model\ P\ db\ N\ x\ =\ (false,{}\ true)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsLoglinearJoin. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsLoglinearJoin.sparse\_complement\_separation\ (N\ :\ Nat)\ (hN\ :\ 1\ \ensuremath{\leq}\ N)\ :\\
\ \ (accessDb\ N).length\ =\ 3\ *\ N\ -{}\ 1\ \ensuremath{\land}\\
\ \ \ \ (sparseAccessTable\ N).size\ =\ 4\ *\ N\ -{}\ 1\ \ensuremath{\land}\\
\ \ \ \ \ \ (\ensuremath{\forall}\ (B\ :\ List\ Fact),{}\\
\ \ \ \ \ \ \ \ \ \ B.Nodup\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ WfsNonGround.Closed\ accessSchema\ (accessDb\ N)\ B\ \ensuremath{\to}\ N\ *\ N\ +\ 3\ *\ N\ -{}\ 1\ \ensuremath{\leq}\ B.length)\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ensuremath{\exists}\ t\ f\ k,{}\\
\ \ \ \ \ \ \ \ \ \ GuardedTableCert\ accessSchema\ (accessDb\ N)\ (sparseAccessTable\ N)\ t\ f\ k\ 1\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ensuremath{\forall}\ (M\ :\ Nat),{}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ N\ \ensuremath{\leq}\ M\ \ensuremath{\to}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ reportedSet\ (sparseAccessTable\ N)\ t\ f\ =\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ WfsNonGround.model\ accessSchema\ (accessDb\ N)\ M}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsLoglinearJoin. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\medskip\noindent{\bfseries Result~\ref{res:circuit}: constraint systems}\par\nobreak\vskip 2pt\hrule height .4pt\nobreak\vskip 3pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ParityCartesianCircuit.circuit\_exact\ \{G\ :\ ParityGame\}\ (wf\ :\ G.WF)\\
\ \ (fit\ :\ ParityCartesianCircuit.Fits\ G)\ (pub\ :\ List\ Word)\ :\\
\ \ (\ensuremath{\exists}\ w,{}\ (emitParitySinglePermCircuit\ G).Sat\ pub\ w)\ \ensuremath{\leftrightarrow}\ pub\ =\ parityWinPubIo\ G}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ParityCartesianCircuit. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ParityCartesianCircuit.witness\_sat\ \{G\ :\ ParityGame\}\ \{C\ :\ SinglePermCert\}\\
\ \ \{T\ :\ Spine\ G\ C\}\ (fit\ :\ ParityCartesianCircuit.Fits\ G)\ (h\ :\ checkParitySinglePerm\ G\ C\ =\ true)\\
\ \ (t\ :\ CartesianSpine.check\ T\ =\ true)\ :\\
\ \ (emitParitySinglePermCircuit\ G).Sat\ (publicBits\ G\ C)\ (witness\ G\ C\ T)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ParityCartesianCircuit. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ParityCartesianCircuit.circuit\_counts\ \{G\ :\ ParityGame\}\ (wf\ :\ G.WF)\ :\\
\ \ have\ c\ :=\ emitParitySinglePermCircuit\ G;\\
\ \ have\ n\ :=\ G.numVerts;\\
\ \ have\ m\ :=\ G.dst.size;\\
\ \ c.pubIoWords.length\ =\ n\ \ensuremath{\land}\\
\ \ \ \ c.numWords\ =\ 11\ *\ cap\ n\ +\ 46\ +\ 213\ *\ n\ +\ 89\ *\ m\ \ensuremath{\land}\\
\ \ \ \ \ \ c.allAndRows.length\ =\ 43\ +\ 199\ *\ n\ +\ 87\ *\ m\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ c.allShoutReads.length\ =\ 4\ +\ 14\ *\ n\ +\ 2\ *\ m\ \ensuremath{\land}\ c.mulRows\ =\ []\ \ensuremath{\land}\ c.shoutTables.length\ =\ 11}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ParityCartesianCircuit. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ParityCartesianCircuit.circuit\_linear\ \{G\ :\ ParityGame\}\ (wf\ :\ G.WF)\ :\\
\ \ (emitParitySinglePermCircuit\ G).numWords\ \ensuremath{\leq}\ 68\ +\ 235\ *\ G.numVerts\ +\ 89\ *\ G.dst.size}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ParityCartesianCircuit. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ParityCartesianCircuit.circuit\_wf\ (G\ :\ ParityGame)\ :\\
\ \ (emitParitySinglePermCircuit\ G).WF}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ParityCartesianCircuit. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ModalMuParityBridge.modal\_circuit\_evalModal\_exact\ \{K\ :\ KripkeFrame\}\ (hK\ :\ K.WF)\\
\ \ \{\ensuremath{\varphi}\ :\ ModalFormula\}\ (h\ensuremath{\varphi}\ :\ ModalFormula.WF\ K\ \ensuremath{\varphi}\ =\ true)\\
\ \ (hfit\ :\ ParityCartesianCircuit.Fits\ (evalParityGame\ K\ \ensuremath{\varphi}))\ \{pub\ :\ List\ Word\}\ \{wit\ :\ Trace\}\\
\ \ (hsat\ :\ (emitParitySinglePermCircuit\ (evalParityGame\ K\ \ensuremath{\varphi})).Sat\ pub\ wit)\ \{w\ :\ Nat\}\\
\ \ (hw\ :\ w\ \textless{}\ K.numWorlds)\ :\ pub[w]?\ =\ some\ (bit\ !evalModal\ K\ emptyVarEnv\ \ensuremath{\varphi}\ w)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ModalMuParityBridge. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsSingleRank.emitWfsSingleRankCircuit\_sat\_iff\ \{P\ :\ GroundProgram\}\ (wf\ :\ P.WF)\\
\ \ (hm\ :\ P.rules.length\ \textless{}\ 2\ \textasciicircum{}\ 32)\ (pub\ :\ List\ (BitVec\ 64))\ :\\
\ \ (\ensuremath{\exists}\ w,{}\ (emitWfsSingleRankCircuit\ P).Sat\ pub\ w)\ \ensuremath{\leftrightarrow}\ pub\ =\ wfsPubIo\ P}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsSingleRank.emitWfsSingleRankCircuit\_rank\_iff\ \{P\ :\ GroundProgram\}\ (wf\ :\ P.WF)\\
\ \ (hm\ :\ P.rules.length\ \textless{}\ 2\ \textasciicircum{}\ 32)\ (s\ :\ Array\ WfsVal)\ (k\ :\ Array\ Nat)\ (hs\ :\ s.size\ =\ P.numAtoms)\\
\ \ (hk\ :\ k.size\ =\ P.numAtoms)\ :\\
\ \ (\ensuremath{\exists}\ w,{}\\
\ \ \ \ \ \ (emitWfsSingleRankCircuit\ P).Sat\ (statusWords\ s)\ w\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ensuremath{\forall}\ (a\ :\ Nat),{}\ a\ \textless{}\ P.numAtoms\ \ensuremath{\to}\ (w\ (atomSigma\ a)).toNat\ =\ k.getD\ a\ 0)\ \ensuremath{\leftrightarrow}\\
\ \ \ \ checkSingle\ P\ s\ k\ =\ true}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsSingleRank.emitWfsSingleRankCircuit\_size\ (P\ :\ GroundProgram)\ :\\
\ \ have\ c\ :=\ emitWfsSingleRankCircuit\ P;\\
\ \ c.numWords\ =\\
\ \ \ \ \ \ 10\ *\ P.numAtoms\ +\ ruleArenaLen\ P\ +\ 2\ *\ P.rules.length\ +\ 7\ *\ positiveLiterals\ P\ +\\
\ \ \ \ \ \ \ \ 5\ *\ negativeLiterals\ P\ \ensuremath{\land}\\
\ \ \ \ c.allAndRows.length\ =\\
\ \ \ \ \ \ \ \ 11\ *\ P.numAtoms\ +\ 6\ *\ P.rules.length\ +\ 11\ *\ positiveLiterals\ P\ +\\
\ \ \ \ \ \ \ \ \ \ \ \ 8\ *\ negativeLiterals\ P\ +\\
\ \ \ \ \ \ \ \ \ \ (ruleArenaLen\ P\ -{}\ P.rules.length)\ \ensuremath{\land}\\
\ \ \ \ \ \ c.mulRows\ =\ []\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ c.allShoutReads.length\ =\ 2\ *\ P.numAtoms\ \ensuremath{\land}\ c.pubIoWords.length\ =\ 2\ *\ P.numAtoms}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsSingleSize. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsSingleRank.ruleArenaLen\_least\ (P\ :\ GroundProgram)\ (hm\ :\ P.rules.length\ \textless{}\ 2\ \textasciicircum{}\ 32)\ :\\
\ \ max\ P.rules.length\ 2\ \ensuremath{\leq}\ ruleArenaLen\ P\ \ensuremath{\land}\\
\ \ \ \ \ensuremath{\forall}\ (j\ :\ Nat),{}\ max\ P.rules.length\ 2\ \ensuremath{\leq}\ 2\ \textasciicircum{}\ j\ \ensuremath{\to}\ ruleArenaLen\ P\ \ensuremath{\leq}\ 2\ \textasciicircum{}\ j}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsSingleSize. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\medskip\noindent{\bfseries Result~\ref{res:necessary}: necessity of the conditions}\par\nobreak\vskip 2pt\hrule height .4pt\nobreak\vskip 3pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ParitySinglePerm.missing\_interval\ :\\
\ \ have\ G\ :=\\
\ \ \ \ \{\ numVerts\ :=\ 2,{}\ owner\ :=\ \#[false,{}\ false],{}\ prio\ :=\ \#[3,{}\ 2],{}\ rowOff\ :=\ \#[0,{}\ 1,{}\ 2],{}\\
\ \ \ \ \ \ dst\ :=\ \#[1,{}\ 0]\ \};\\
\ \ have\ C\ :=\ \{\ win\ :=\ \#[false,{}\ false],{}\ choice\ :=\ \#[1,{}\ 0],{}\ rank\ :=\ \#[0,{}\ 1]\ \};\\
\ \ G.WF\ \ensuremath{\land}\\
\ \ \ \ Sized\ G\ C\ \ensuremath{\land}\\
\ \ \ \ \ \ (\ensuremath{\forall}\ (v\ :\ Nat),{}\ v\ \ensuremath{\in}\ G.verts\ \ensuremath{\to}\ Local\ G\ C\ (inverse\ G\ C)\ \#[0,{}\ 0]\ 2\ v)\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ ParitySinglePerm.Step\ G\ C\ false\ 0\ 1\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ ParitySinglePerm.Step\ G\ C\ false\ 1\ 0\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ side\ (max\ (G.pr\ 0)\ (G.pr\ 1))\ =\ true\ \ensuremath{\land}\ checkParitySinglePerm\ G\ C\ =\ false}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ParitySinglePerm. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ParitySinglePerm.wrong\_apex\ :\\
\ \ have\ G\ :=\ \{\ numVerts\ :=\ 1,{}\ owner\ :=\ \#[false],{}\ prio\ :=\ \#[1],{}\ rowOff\ :=\ \#[0,{}\ 1],{}\ dst\ :=\ \#[0]\ \};\\
\ \ have\ C\ :=\ \{\ win\ :=\ \#[false],{}\ choice\ :=\ \#[0],{}\ rank\ :=\ \#[0]\ \};\\
\ \ C.move\ 0\ \ensuremath{\in}\ G.adj\ 0\ \ensuremath{\land}\ val\ (bounds\ G\ C)\ 0\ =\ 0\ \ensuremath{\land}\ checkParitySinglePerm\ G\ C\ =\ false}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ParitySinglePerm. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.CartesianOpenFixDecompile.weak\_right\_crossing\ :\\
\ \ have\ A\ :=\ \#[4,{}\ 4];\\
\ \ have\ H\ :=\ \{\ n\ :=\ 2,{}\ pr\ :=\ val\ A,{}\ adj\ :=\ fun\ i\ =\textgreater{}\ if\ i\ =\ 1\ then\ [0]\ else\ []\ \};\\
\ \ checkRank\ H\ \#[0,{}\ 1]\ =\ true\ \ensuremath{\land}\\
\ \ \ \ val\ A\ 1\ =\ val\ A\ 0\ \ensuremath{\land}\\
\ \ \ \ \ \ (\ensuremath{\forall}\ (k\ :\ Nat),{}\ k\ \ensuremath{\leq}\ 1\ \ensuremath{\to}\ val\ A\ k\ \ensuremath{\leq}\ val\ A\ 0)\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ensuremath{\neg}Dominates\ A\ 0\ 1\ 0\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ argMax\ A\ 0\ 1\ =\ 1\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ 0\ \ensuremath{\in}\ H.adj\ 1\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ val\ (monotoneLeftBound\ A)\ 1\ =\ 0\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ \ensuremath{\neg}\ensuremath{\forall}\ (u\ :\ Nat),{}\ 0\ \textless{}\ u\ \ensuremath{\to}\ u\ \ensuremath{\leq}\ 1\ \ensuremath{\to}\ \ensuremath{\forall}\ (v\ :\ Nat),{}\ v\ \ensuremath{\in}\ H.adj\ u\ \ensuremath{\to}\ 0\ \textless{}\ v}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.CartesianOpenFixDecompile. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.OpenFixDoubleCat.odd\_trace\_refutation\ :\\
\ \ (\ensuremath{\exists}\ W\ \ensuremath{\sigma}\ rank,{}\ W\ (Node.inp\ \ensuremath{\langle}0,{}\ \ensuremath{\cdots}\ensuremath{\rangle})\ =\ true\ \ensuremath{\land}\ OpenParityCert\ exOddWireBody\ W\ \ensuremath{\sigma}\ rank)\ \ensuremath{\land}\\
\ \ \ \ \ensuremath{\neg}\ensuremath{\exists}\ W\ \ensuremath{\sigma}\ rank,{}\ W\ (Node.mid\ \ensuremath{\langle}0,{}\ \ensuremath{\cdots}\ensuremath{\rangle})\ =\ true\ \ensuremath{\land}\ OpenParityCert\ tracedOddLoop\ W\ \ensuremath{\sigma}\ rank}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.OpenFixDoubleCat. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ModalMuParityBridge.non\_wf\_frame\_diverges\ :\\
\ \ have\ \ensuremath{\varphi}\ :=\ ModalFormula.dia\ 0\ (ModalFormula.bot.or\ ModalFormula.top);\\
\ \ \ensuremath{\neg}ModalMuParityBridge.overflowFrame2.WF\ \ensuremath{\land}\\
\ \ \ \ ModalFormula.WF\ ModalMuParityBridge.overflowFrame2\ \ensuremath{\varphi}\ =\ true\ \ensuremath{\land}\\
\ \ \ \ \ \ evalModal\ ModalMuParityBridge.overflowFrame2\ emptyVarEnv\ \ensuremath{\varphi}\ 0\ =\ false\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ GameModels\ ModalMuParityBridge.overflowFrame2\ \ensuremath{\varphi}\ 0}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ModalMuParityBridge. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.ModalMuParityBridge.unclosed\_neg\_diverges\ :\\
\ \ have\ \ensuremath{\varphi}\ :=\ ModalFormula.mu\ 0\ (ModalFormula.var\ 0).neg;\\
\ \ ModalMuParityBridge.oneWorldFrame.WF\ \ensuremath{\land}\\
\ \ \ \ ModalFormula.WF\ ModalMuParityBridge.oneWorldFrame\ \ensuremath{\varphi}\ =\ false\ \ensuremath{\land}\\
\ \ \ \ \ \ evalModal\ ModalMuParityBridge.oneWorldFrame\ emptyVarEnv\ \ensuremath{\varphi}\ 0\ =\ true\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ \ensuremath{\neg}GameModels\ ModalMuParityBridge.oneWorldFrame\ \ensuremath{\varphi}\ 0}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.ModalMuParityBridge. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.Boundaries.true\_descent\_strict\ :\\
\ \ Boundaries.test\ Boundaries.Variation.tieTrue\ Boundaries.positiveLoop\ \#[WfsVal.trueVal]\ \#[0]\ =\\
\ \ \ \ \ \ true\ \ensuremath{\land}\\
\ \ \ \ checkAggSingle\ Boundaries.positiveLoop\ \#[WfsVal.trueVal]\ \#[0]\ =\ false\ \ensuremath{\land}\\
\ \ \ \ \ \ aggWfsF\ Boundaries.positiveLoop\ 0\ =\ true}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.Boundaries.positive\_block\_needs\_ties\ :\\
\ \ Boundaries.test\ Boundaries.Variation.strictPositiveBlock\ Boundaries.positiveLoop\\
\ \ \ \ \ \ \ \ \#[WfsVal.falseVal]\ \#[0]\ =\\
\ \ \ \ \ \ false\ \ensuremath{\land}\\
\ \ \ \ checkAggSingle\ Boundaries.positiveLoop\ \#[WfsVal.falseVal]\ \#[0]\ =\ true}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.Boundaries.undefined\_descent\_strict\ :\\
\ \ Boundaries.test\ Boundaries.Variation.omitUndefined\ Boundaries.positiveLoop\ \#[WfsVal.undefVal]\\
\ \ \ \ \ \ \ \ \#[0]\ =\\
\ \ \ \ \ \ true\ \ensuremath{\land}\\
\ \ \ \ Boundaries.test\ Boundaries.Variation.tieUndefined\ Boundaries.positiveLoop\ \#[WfsVal.undefVal]\\
\ \ \ \ \ \ \ \ \ \ \#[0]\ =\\
\ \ \ \ \ \ \ \ true\ \ensuremath{\land}\\
\ \ \ \ \ \ checkAggSingle\ Boundaries.positiveLoop\ \#[WfsVal.undefVal]\ \#[0]\ =\ false}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.Boundaries.negative\_cycle\_ties\ :\\
\ \ Boundaries.test\ Boundaries.Variation.tieBothNegative\ Boundaries.negPair\\
\ \ \ \ \ \ \ \ \#[WfsVal.trueVal,{}\ WfsVal.falseVal]\ \#[0,{}\ 0]\ =\\
\ \ \ \ \ \ true\ \ensuremath{\land}\\
\ \ \ \ checkAggSingle\ Boundaries.negPair\ \#[WfsVal.trueVal,{}\ WfsVal.falseVal]\ \#[0,{}\ 0]\ =\ false\ \ensuremath{\land}\\
\ \ \ \ \ \ checkAggSingle\ Boundaries.negPair\ \#[WfsVal.undefVal,{}\ WfsVal.undefVal]\ \#[0,{}\ 0]\ =\ true}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.Boundaries.closure\_required\ :\\
\ \ have\ p\ :=\ \{\ numAtoms\ :=\ 1,{}\ rules\ :=\ [\{\ head\ :=\ 0,{}\ pos\ :=\ [],{}\ neg\ :=\ [],{}\ threshold\ :=\ 0\ \}]\ \};\\
\ \ Boundaries.test\ Boundaries.Variation.omitClosure\ p\ \#[WfsVal.undefVal]\ \#[0]\ =\ true\ \ensuremath{\land}\\
\ \ \ \ checkAggSingle\ p\ \#[WfsVal.undefVal]\ \#[0]\ =\ false\ \ensuremath{\land}\ aggWfsT\ p\ 0\ =\ true}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.AggregateSingleRank.Tropical.zero\_cycle\_spurious\ (b\ :\ Nat)\ :\\
\ \ b\ \textless{}\ 5\ \ensuremath{\to}\\
\ \ \ \ Tropical.Bellman\ Tropical.zeroCycle\ (Tropical.guess\ b)\ \ensuremath{\land}\\
\ \ \ \ \ \ \ensuremath{\neg}Tropical.Shortest\ Tropical.zeroCycle\ (Tropical.guess\ b)\ \ensuremath{\land}\\
\ \ \ \ \ \ \ \ (Tropical.checkTropical\ Tropical.zeroCycle\ (Tropical.guess\ 5)\ fun\ i\ =\textgreater{}\\
\ \ \ \ \ \ \ \ \ \ \ \ if\ i\ =\ 0\ then\ 1\ else\ 0)\ =\\
\ \ \ \ \ \ \ \ \ \ (true,{}\ 4)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.AggregateSingleRank. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.WfsLoglinearJoin.unguarded\_omission\_unsound\ :\\
\ \ have\ A\ :=\ \#[(0,{}\ [])];\\
\ \ have\ t\ :=\ fun\ i\ =\textgreater{}\ decide\ (i\ =\ 0);\\
\ \ have\ f\ :=\ fun\ x\ =\textgreater{}\ false;\\
\ \ (SingleRankCert\ (guardedActiveProgram\ negCycleSchema\ []\ A.toList)\ t\ f\ fun\ x\ =\textgreater{}\ 0)\ \ensuremath{\land}\\
\ \ \ \ \ensuremath{\neg}GuardedClosed\ negCycleSchema\ []\ A.toList\ t\ (fun\ x\ =\textgreater{}\ 0)\ 0\ \ensuremath{\land}\\
\ \ \ \ \ \ reportedSet\ A\ t\ f\ (0,{}\ [])\ \ensuremath{\neq}\ WfsNonGround.model\ negCycleSchema\ []\ 0\ (0,{}\ [])}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.WfsLoglinearJoin. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\medskip\noindent{\bfseries Result~\ref{res:example}: the example}\par\nobreak\vskip 2pt\hrule height .4pt\nobreak\vskip 3pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.FixpointWorked.game\_rows\ :\ game.WF\ \ensuremath{\land}\ List.map\ game.adj\ (List.range\ 6)\ =\ moves}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.FixpointWorked. Axioms: none.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.FixpointWorked.game\_accepted\ :\\
\ \ checkParitySinglePermCounted\ game\ answer\ =\ (true,{}\ 43)\ \ensuremath{\land}\\
\ \ \ \ monotoneLeftBound\ (priorities\ game\ answer)\ =\ \#[0,{}\ 0,{}\ 2,{}\ 0,{}\ 4,{}\ 5]}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.FixpointWorked. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.FixpointWorked.game\_refused\ :\\
\ \ checkParitySinglePerm\ game\\
\ \ \ \ \ \ (have\ \_\_src\ :=\ answer;\\
\ \ \ \ \ \ \{\ win\ :=\ \_\_src.win,{}\ choice\ :=\ \_\_src.choice,{}\ rank\ :=\ \#[1,{}\ 0,{}\ 2,{}\ 3,{}\ 4,{}\ 5]\ \})\ =\\
\ \ \ \ false}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.FixpointWorked. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.FixpointWorked.game\_term\ :\\
\ \ shuntingYardParse\ \#[1,{}\ 2,{}\ 1,{}\ 4]\ kept\ =\\
\ \ \ \ (((((TracedFixTerm.empty.nuTrace\ 1\ []\ [1]).seq\ TracedFixTerm.empty).nuTrace\ 2\ [0]\ [2]).seq\\
\ \ \ \ \ \ \ \ \ \ \ \ \ \ ((TracedFixTerm.empty.nuTrace\ 1\ []\ [3]).seq\ TracedFixTerm.empty)).nuTrace\\
\ \ \ \ \ \ \ \ \ \ 4\ [0]\ []).seq\\
\ \ \ \ \ \ TracedFixTerm.empty}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.FixpointWorked. Axioms: Classical.choice, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.FixpointWorked.game\_term\_regions\ :\\
\ \ List.map\ (regionGraph\ game\ answer\ false).adj\ (List.range\ 4)\ =\ [[1],{}\ [0,{}\ 2],{}\ [3],{}\ [0]]\ \ensuremath{\land}\\
\ \ \ \ (parse\ \#[1,{}\ 2,{}\ 1,{}\ 4]\ kept\ 4).snd\ +\ List.length\ (parse\ \#[1,{}\ 2,{}\ 1,{}\ 4]\ kept\ 4).fst\ =\ 8}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.FixpointWorked. Axioms: Classical.choice, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.FixpointWorked.frame\_value\ :\\
\ \ ModalFormula.WF\ frame\ recurring\ =\ true\ \ensuremath{\land}\\
\ \ \ \ List.map\ (evalModal\ frame\ emptyVarEnv\ recurring)\ (List.range\ 6)\ =\\
\ \ \ \ \ \ [true,{}\ true,{}\ true,{}\ true,{}\ true,{}\ false]}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.FixpointWorked. Axioms: Classical.choice, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.FixpointWorked.rules\_accepted\ :\\
\ \ checkAggSingleCounted\ rules\ values\ \#[5,{}\ 5,{}\ 2,{}\ 5,{}\ 2,{}\ 0,{}\ 4,{}\ 0]\ =\ (true,{}\ 39)}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.FixpointWorked. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.FixpointWorked.rules\_solved\ :\\
\ \ aggStatus\ rules\ =\ values\ \ensuremath{\land}\ aggRanks\ rules\ =\ \#[5,{}\ 5,{}\ 2,{}\ 5,{}\ 2,{}\ 0,{}\ 4,{}\ 0]}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.FixpointWorked. Axioms: Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\par\noindent\begin{minipage}[t]{\linewidth}\raggedright{\fontsize{7.8}{9.1}\selectfont\ttfamily Dsig.Logic.FixpointWorked.table\_accepted\ :\\
\ \ checkTableLoglinear\ schema\ facts\ table\\
\ \ \ \ \ \ \ \ (Array.replicate\ 8\ WfsVal.trueVal\ ++\\
\ \ \ \ \ \ \ \ \ \ \#[WfsVal.undefVal,{}\ WfsVal.undefVal,{}\ WfsVal.trueVal,{}\ WfsVal.undefVal,{}\ WfsVal.trueVal])\\
\ \ \ \ \ \ \ \ (Array.replicate\ 8\ 0\ ++\ \#[2,{}\ 2,{}\ 1,{}\ 2,{}\ 1])\ =\\
\ \ \ \ \ \ true\ \ensuremath{\land}\\
\ \ \ \ table.size\ =\ 13}\par{\fontsize{7}{8.2}\selectfont\itshape Dsig.Logic.FixpointWorked. Axioms: Classical.choice, Quot.sound, propext.}\end{minipage}\par\vskip 4pt
\endgroup

\section{Measurements}\label{app:measure}

The run is \tl{\NRunId}, and the digest of the measured binary is\\ \tl{\NBinaryDigest}. The archive has the samples, the measured program and the script that ran it. Before timing an input, the program checks that its certificate is accepted and that an altered one is refused, and for the fairness formula with 64 worlds it compares all worlds with the fixpoint semantics.
Table~\ref{tab:all} lists all medians, with the least and the greatest of the nine batches. The methods \tl{solve\_whole}, \tl{solve\_scc} and \tl{solve\_certify} iterate over the whole program, by components, and with ranks. \tl{openfix\_paste\_2way} composes two rank arrays of total length $n$ by the verified function. \tl{argmax\_tree\_quad} builds the term by searching for each maximum.

\begingroup\small
\begin{longtable}{@{}lrlrrr@{}}
\caption{All measurements, in microseconds.}\label{tab:all}\\
\toprule
Input & $n$ or $N$ & Method & median & least & greatest \\
\midrule
\endfirsthead
\toprule
Input & $n$ or $N$ & Method & median & least & greatest \\
\midrule
\endhead
\bottomrule
\endfoot
\TabAllRows
\end{longtable}
\endgroup

\end{document}